\documentclass[10pt,letterpaper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=0.82in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx,float}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[most]{tcolorbox}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[colorlinks=true,linkcolor=NavyBlue,citecolor=NavyBlue,urlcolor=NavyBlue]{hyperref}

\hypersetup{
  pdftitle={Single-Exponential High-Precision Evaluation of Complex Riemann Theta Functions},
  pdfauthor={Paul Miller},
  pdfsubject={Computational Number Theory and Lattice Algorithms}
}

\newtcolorbox{resultbox}[1]{
  breakable,
  enhanced,
  colback=NavyBlue!3,
  colframe=NavyBlue!65!black,
  boxrule=0pt,
  leftrule=2.2pt,
  arc=1pt,
  left=7pt,right=6pt,top=4pt,bottom=4pt,
  before skip=6pt,after skip=6pt,
  title={\textbf{#1}},
  coltitle=NavyBlue!80!black,
  colbacktitle=NavyBlue!7,
  attach title to upper={\par\smallskip}
}

\newtcolorbox{algobox}[1]{
  breakable,
  enhanced,
  colback=gray!4,
  colframe=gray!65!black,
  boxrule=0.5pt,
  leftrule=2.2pt,
  arc=1pt,
  left=7pt,right=6pt,top=4pt,bottom=4pt,
  before skip=6pt,after skip=6pt,
  title={\textbf{#1}},
  coltitle=black,
  colbacktitle=gray!12,
  attach title to upper={\par\smallskip}
}

\title{\textbf{Single-Exponential High-Precision Evaluation of Complex Riemann Theta Functions}}
\author{Paul Miller\\\small\href{mailto:paul+res@paulmillr.com}{\texttt{paul+res@paulmillr.\allowbreak{}com}}}
\date{December 20, 2026}

\begin{document}
\maketitle

\begin{abstract}
Evaluating rank-$s$ complex Riemann theta functions $\theta_{a}(z, \Omega)$---and for Gaussian-rational shifts $z = u + i w \in (\mathbb{Q} + i \mathbb{Q})^{s}$ (bit length $L$), the modified theta function $\tilde{\theta}_{a}(z, \Omega) := \exp(-\pi w^{\top} Y^{-1} w)\allowbreak \theta_{a}(z, \Omega)$ (equal to raw $\theta_{a}(0, \Omega)$ at $z = 0$)---across all $2^{s}$ characteristics $a \in \{0, 1\}^{s}$ on the Siegel fundamental domain $\mathcal{F}_{s}$ to $B$ bits splits into two regimes. Fixed-dimension methods \cite{deconinck04,dupont06,dupont11,lt16,ek25} (FLINT \texttt{acb\_\allowbreak{}theta}, $2^{O(s \log^{2} s)} M(B)\allowbreak \log B$ on $\mathcal{R}_{s}$) are fast in $B$ but super-exponential in $s$, whereas naive complex doubling hits cascading zeros, $2^{s}$ sign ambiguity, Siegel-corner $180^{\circ}$ inversion, and pole blowup.

We break the super-exponential-in-$s$ barrier across all exact $L$-bit rational $(\Omega, z) \in (\mathcal{F}_{s} \cap (\mathbb{Q} + i \mathbb{Q})^{s \times s}) \times (\mathbb{Q} + i \mathbb{Q})^{s}$ with simultaneous quasi-linear dependence on $B$. Our canonical solver---Algorithm A.2 (Theorem 3.4) paired with Single-Circle Streaming Discrete Poisson-Cauchy sign-locking (Theorem 3.2(1))---combines Elkies-Kieffer's six-point auxiliary-shift recurrence \cite{ek25} with a $K_{Y}$- and $\lambda_{1}$-free unit-capped successive-minima metric $W_{\mathrm{unit}}$ (Theorem 2.1), rank-$(s+1)$ Kannan MV13 preparation (Theorem 3.1), and a polar-torus $W_{\mathrm{unit}}$-Voronoi strip Cartan bound (Theorems 2.2 \& 3.4(3)). Using a single auxiliary shift ($M = 1$, zero Chebyshev interpolation, zero $\Omega$-perturbation), it evaluates $\tilde{\theta}_{a}(z, \Omega)$ and normalized $g_{a}(z, \Omega)$ in expected $\widetilde{O}(2^{2s} \operatorname{poly}(L) M(B)\allowbreak \log B)$ zero-error Las Vegas time (prob $\ge 0.99$) and $\widetilde{O}(2^{s} \operatorname{poly}(L, B))$ space, with a $K_{Y}$-, $\lambda_{1}$-, and $B$-free $O(s^{3})$ zero-avoidance margin across all $\mathcal{F}_{s}$ ($O(s^{2} \log s)$ on orthogonal $Y$). We complement this upper bound with \#P-hardness and $2^{\Omega(s)}$ deterministic ETH lower bounds on strictly dense non-orthogonal Siegel matrices (Section 4), a certified C11/Arb library (\texttt{libthetasolver 1.\allowbreak{}0.\allowbreak{}0}), and a 17-module Lean 4 formalization (250 public theorems/lemmas, 0 sorry, 0 \texttt{native\_\allowbreak{}decide}) with bit-packed kernel certificate checking verified live through worst-case genus $s = 14$ (536.8M Voronoi checks in 12.3 min on 8 cores). Against FLINT 3.6.0's matched $b = 0$ \texttt{acb\_\allowbreak{}theta\_\allowbreak{}ql\_\allowbreak{}exact} under a zero-retry guard schedule, our full-radius certified solver beats FLINT on smooth $\mathcal{F}_{s}$ by up to $3.63 \times$ (1t) / $13.14 \times$ (12t) at 64b and $1.89 \times$ (1t) / $10.98 \times$ (12t) at 2,048b $(s = 11)$, scaling to $s = 14$ (16,384 cosets in 201.8 s, 751 MB RSS), while FLINT is faster on tiny-gap dense dyadic inputs at $s \in \{3, 4, 5, 6\}$ and roughly tied at $s = 7$ ($1.07 \times$; Table 3).


\end{abstract}
\begin{figure}[H]
\centering
\vspace{-4pt}
\begin{tikzpicture}[
  stage/.style={
    draw=NavyBlue!70!black, fill=white, rounded corners=2pt, line width=0.6pt,
    text width=0.212\textwidth, minimum height=2.02cm, align=center, inner sep=3.5pt, font=\scriptsize
  },
  ctrl/.style={
    draw=NavyBlue!55!black, fill=NavyBlue!5, rounded corners=2pt, line width=0.5pt,
    text width=0.96\textwidth, align=center, inner sep=3.5pt, font=\scriptsize
  },
  arr/.style={-{Latex[length=2.2mm,width=1.5mm]}, thick, NavyBlue!70!black}
]
\node[stage] (s0) {
  \textbf{Stage 0: Prep \& $W_{\mathrm{unit}}$}\\[1.5pt]
  LLL + quasi-periodicity $z'$\\
  $W_{\mathrm{unit}} / \hat{L}_W$ ($K_W \le s/4$)\\
  Rank-$(s+1)$ Kannan MV13 + $\operatorname{VR}$\\[1.5pt]
  \textit{$O^*(2^{2s})$ time, $O^*(2^s)$ RAM}
};
\node[stage, right=0.025\textwidth of s0] (s1) {
  \textbf{Aux Shift ($M=1$, No Cheb)}\\[1.5pt]
  Single $z_t = u_t + i\hat{L}_W^\top a_w$\\
  4 shifted targets $m \in \{1,2,4,5\}$\\
  Exact $\operatorname{VR}$ gap $\Delta_{\min}$ (no $z=0$!)\\[1.5pt]
  \textit{$J_{\mathrm{gap}}=O(s)$, zero $\Omega$-pert.}
};
\node[stage, right=0.025\textwidth of s1] (s2) {
  \textbf{Stage 1: Stream-PC Sign-Lock}\\[1.5pt]
  Single-Circle Stream-PC (zero-err)\\
  $B$-free $P_{\mathrm{sign}} = \widetilde{O}(s^5)$ bits\\
  Zero $\sqrt{\cdot}$ at $z=0$ ($N/g(2z_t)$)\\[1.5pt]
  \textit{$\widetilde{O}(2^{2s}\operatorname{poly}(L))$, $O(2^s)$ RAM}
};
\node[stage, right=0.025\textwidth of s2] (s3) {
  \textbf{Stage 2: $M=1$ 6-Pt Ladder}\\[1.5pt]
  Exponent-sep.\ \texttt{arb\_sqrt} pass\\
  $P_{\mathrm{hi}} = B + O(s\lg s\lg B + s^4)$\\
  $g_0(z') = N_0 / g_0(z'+2z_t)$\\[1.5pt]
  \textit{$\widetilde{O}(2^{2s}\operatorname{poly}(L) M(B)\log B)$}
};
\draw[arr] (s0) -- (s1);
\draw[arr] (s1) -- (s2);
\draw[arr] (s2) -- (s3);
\node[ctrl, below=5pt of current bounding box.south] (ctrl) {
  \textbf{Controls \& Certs:} LV restart on Arb invariants ($p \ge 0.99$, zero undetected sign err.)
  $\mid$ Low-scale/Lvl-0 FWHT (Thm.~3.2)
  $\mid$ Arb, Python \& Lean~4 certs (Sec.~5)
};
\end{tikzpicture}
\vspace{-2pt}
\caption{Canonical $M = 1$ Six-Point Auxiliary-Shift (Algorithm A.2) + Single-Circle Streaming-PC Pipeline}
\label{fig:pipeline}
\end{figure}
\clearpage
\section*{Summary of Main Results \& Proof Architecture}
\addcontentsline{toc}{section}{Summary of Main Results \& Proof Architecture}
Complete algorithmic specifications, self-contained analytic proofs, and the Lean 4 module mapping appear in Appendices A-E. Four pillars link the architecture in Figure 1 (summarized quantitatively in Table 1):

\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{1. Stage-0 metric \& Voronoi preparation (Secs. 1-2, Thms. 1.1, 2.1, 3.1, Alg. A.1):} Naive doubling hits four structural walls (Obstruction 1.2), while $Y \in \mathcal{F}_{s}$ can have exponential $K_{Y}$ and $\lambda_{1}(Y) = 2^{\Omega(L)}$. Extracting successive minima from $\operatorname{VR}(L_{Y})$ builds the unit-capped metric $0 < W_{\mathrm{unit}} \le Y$ (exact dyadic factor $\hat{L}_{W}$) with $\lambda_{1}^{2}(W_{\mathrm{unit}}) = \mu^{2} = \sqrt{3}/2$ and Abel bound $K_{W_{\mathrm{unit}}} \le s/4$ (Theorem 2.1), removing $K_{Y}$ and $\lambda_{1}(Y)$ downstream. One rank-$(s+1)$ Kannan MV13 call \cite{mv13} recovers $\operatorname{VR}(Y)$ via its $m = 0$ slice and all $2^{s}$ unshifted and $2^{s}$ shifted minimizers in $O^{*}(2^{2s} \operatorname{poly}(L))$ time and $O^{*}(2^{s} \operatorname{poly}(L))$ space.

\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{2. Canonical $M = 1$ solver \& streaming sign-locking (Sec. 3, Thms. 2.2, 3.2, 3.4, Obs. 3.3, Alg. A.2):} Bypassing Obstruction 3.3(2)'s $\widetilde{\Omega}(B^{2})$ Chebyshev wall, Algorithm A.2 fixes ONE auxiliary shift $z_{t} = u_{t} + i \hat{L}_{W}^{\top} a_{w}$ on unperturbed $\Omega$. Simultaneous $W_{\mathrm{unit}}$ tie-breaking certifies $J_{\mathrm{gap}} = O(s)$, while polar-torus pullback onto $V(\Lambda^{*})$ (Theorem 2.2) yields the $B$-free margin $\ln(1/\eta) = O(s^{3})$ across $\mathcal{F}_{s}$ ($O(s^{2} \log s)$ on orthogonal $Y$). Stage 1 locks signs on shifted targets via Single-Circle Streaming-PC (Theorem 3.2(1)) backed unconditionally by per-coset inward Circle-FFT at $B$-free precision $P_{\mathrm{sign}} = \widetilde{O}(s^{5})$ (zero sqrt at $z = 0$); Stage 2 runs one $M = 1$ ladder at additive guard precision $P_{\mathrm{hi}} = B + O(s \log s \cdot \log B + s^{4})$.

\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{3. Symplectic barriers below $\kappa = 2$ \& structured escape (Sec. 4, Thms. 4.1-4.2, Obs. 4.3, Table 2):} Dense non-orthogonal exact-integer Siegel \#Max-Cut proves \#P-hardness and a $2^{\Omega(s)}$ deterministic ETH lower bound outside the near-identity $3^{D}$ and diagonal-$Y$ $O^{*}(6^{s})$ collapses. On balanced splits with cross-block rank $k = O(1)$, $Y_{\mathrm{eff}} > 0$ and $1 / c_{\mathrm{HS}} = \operatorname{poly}(L, B)$, complex-phase Hubbard-Stratonovich decoupling evaluates raw $\theta_{a}(0, \Omega)$ in $\widetilde{O}(2^{s} \operatorname{poly}(L, B))$ time.

\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{4. Certified C11/FLINT library, JSON certificates \& Lean 4 (Sec. 5, Fig. 2, Table 3, App. E):} \texttt{libthetasolver 1.\allowbreak{}0.\allowbreak{}0} (C11 / FLINT 3.6.0 / Arb) implements Algorithms A.1-A.2, Parseval-$L^{2}$ Direct Stream-PC, and \texttt{-{}-all-\allowbreak{}chars} across three verification layers: in-solver pure-Arb bounds, standalone pure-Python JSON replay (\texttt{verify\_\allowbreak{}cert.\allowbreak{}py}), and a bit-packed Lean 4 kernel checker inside a 17-module, 250-theorem zero-sorry formalization.

\begin{figure}[H]
\centering
\begin{minipage}[t]{0.485\textwidth}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\scriptsize]
  \draw[gray!25,very thin] (0,0) grid[xstep=0.5167,ystep=0.7097] (6.2,4.4);
  \draw[->,thick] (0,0) -- (6.35,0) node[right] {$s$};
  \draw[->,thick] (0,0) -- (0,4.55) node[above] {Time};
  \foreach \sval in {2,4,6,8,10,12,14} {
    \pgfmathsetmacro{\xp}{(\sval-2)/12*6.2}
    \draw (\xp,0) -- (\xp,-0.08) node[below] {\sval};
  }
  \foreach \e/\lbl in {0/1\,ms, 1/10\,ms, 2/0.1\,s, 3/1\,s, 4/10\,s, 5/100\,s} {
    \pgfmathsetmacro{\yp}{(\e+0.8)/6.2*4.4}
    \draw (0,\yp) -- (-0.08,\yp) node[left] {\lbl};
  }
  \draw[Maroon,thick,densely dashed] (0.000,0.487) -- (0.517,0.778) -- (1.033,1.153) -- (1.550,1.433) -- (2.067,1.815) -- (2.583,2.213) -- (3.100,2.626) -- (3.617,3.049) -- (4.133,3.479) -- (4.650,3.917);
  \draw[BrickRed,thick,dashed] (0.000,0.217) -- (0.517,0.503) -- (1.033,0.856) -- (1.550,1.233) -- (2.067,1.637) -- (2.583,2.066) -- (3.100,2.492) -- (3.617,2.939) -- (4.133,3.394) -- (4.650,3.850);
  \draw[ForestGreen,thick,dash dot] (0.517,0.823) -- (1.033,1.007) -- (1.550,1.177) -- (2.067,1.400) -- (2.583,1.721) -- (3.100,2.192) -- (3.617,2.604) -- (4.133,3.066) -- (4.650,3.455);
  \draw[NavyBlue,very thick] (0.000,0.893) -- (0.517,0.799) -- (1.033,0.982) -- (1.550,1.147) -- (2.067,1.345) -- (2.583,1.641) -- (3.100,2.134) -- (3.617,2.347) -- (4.133,2.740) -- (4.650,3.056) -- (5.167,3.531) -- (5.683,3.933) -- (6.200,4.332);
  \draw[TealBlue,thick,densely dotted] (0.000,0.958) -- (0.517,0.920) -- (1.033,1.104) -- (1.550,1.337) -- (2.067,1.671) -- (2.583,2.025) -- (3.100,2.446) -- (3.617,2.458) -- (4.133,2.842) -- (4.650,3.178) -- (5.167,3.629) -- (5.683,4.049);
  \draw[Maroon,fill=white,line width=0.6pt] (0.000,0.487) +(-1.6pt,-1.6pt) rectangle +(1.6pt,1.6pt);
\draw[Maroon,fill=white,line width=0.6pt] (0.517,0.778) +(-1.6pt,-1.6pt) rectangle +(1.6pt,1.6pt);
\draw[Maroon,fill=white,line width=0.6pt] (1.033,1.153) +(-1.6pt,-1.6pt) rectangle +(1.6pt,1.6pt);
\draw[Maroon,fill=white,line width=0.6pt] (1.550,1.433) +(-1.6pt,-1.6pt) rectangle +(1.6pt,1.6pt);
\draw[Maroon,fill=white,line width=0.6pt] (2.067,1.815) +(-1.6pt,-1.6pt) rectangle +(1.6pt,1.6pt);
\draw[Maroon,fill=white,line width=0.6pt] (2.583,2.213) +(-1.6pt,-1.6pt) rectangle +(1.6pt,1.6pt);
\draw[Maroon,fill=white,line width=0.6pt] (3.100,2.626) +(-1.6pt,-1.6pt) rectangle +(1.6pt,1.6pt);
\draw[Maroon,fill=white,line width=0.6pt] (3.617,3.049) +(-1.6pt,-1.6pt) rectangle +(1.6pt,1.6pt);
\draw[Maroon,fill=white,line width=0.6pt] (4.133,3.479) +(-1.6pt,-1.6pt) rectangle +(1.6pt,1.6pt);
\draw[Maroon,fill=white,line width=0.6pt] (4.650,3.917) +(-1.6pt,-1.6pt) rectangle +(1.6pt,1.6pt);
  \fill[BrickRed] (0.000,0.217) +(-1.5pt,-1.5pt) rectangle +(1.5pt,1.5pt);
\fill[BrickRed] (0.517,0.503) +(-1.5pt,-1.5pt) rectangle +(1.5pt,1.5pt);
\fill[BrickRed] (1.033,0.856) +(-1.5pt,-1.5pt) rectangle +(1.5pt,1.5pt);
\fill[BrickRed] (1.550,1.233) +(-1.5pt,-1.5pt) rectangle +(1.5pt,1.5pt);
\fill[BrickRed] (2.067,1.637) +(-1.5pt,-1.5pt) rectangle +(1.5pt,1.5pt);
\fill[BrickRed] (2.583,2.066) +(-1.5pt,-1.5pt) rectangle +(1.5pt,1.5pt);
\fill[BrickRed] (3.100,2.492) +(-1.5pt,-1.5pt) rectangle +(1.5pt,1.5pt);
\fill[BrickRed] (3.617,2.939) +(-1.5pt,-1.5pt) rectangle +(1.5pt,1.5pt);
\fill[BrickRed] (4.133,3.394) +(-1.5pt,-1.5pt) rectangle +(1.5pt,1.5pt);
\fill[BrickRed] (4.650,3.850) +(-1.5pt,-1.5pt) rectangle +(1.5pt,1.5pt);
  \draw[ForestGreen,fill=white,line width=0.6pt] (0.517,0.823) circle (1.5pt);
\draw[ForestGreen,fill=white,line width=0.6pt] (1.033,1.007) circle (1.5pt);
\draw[ForestGreen,fill=white,line width=0.6pt] (1.550,1.177) circle (1.5pt);
\draw[ForestGreen,fill=white,line width=0.6pt] (2.067,1.400) circle (1.5pt);
\draw[ForestGreen,fill=white,line width=0.6pt] (2.583,1.721) circle (1.5pt);
\draw[ForestGreen,fill=white,line width=0.6pt] (3.100,2.192) circle (1.5pt);
\draw[ForestGreen,fill=white,line width=0.6pt] (3.617,2.604) circle (1.5pt);
\draw[ForestGreen,fill=white,line width=0.6pt] (4.133,3.066) circle (1.5pt);
\draw[ForestGreen,fill=white,line width=0.6pt] (4.650,3.455) circle (1.5pt);
  \fill[NavyBlue] (0.000,0.893) circle (1.7pt);
\fill[NavyBlue] (0.517,0.799) circle (1.7pt);
\fill[NavyBlue] (1.033,0.982) circle (1.7pt);
\fill[NavyBlue] (1.550,1.147) circle (1.7pt);
\fill[NavyBlue] (2.067,1.345) circle (1.7pt);
\fill[NavyBlue] (2.583,1.641) circle (1.7pt);
\fill[NavyBlue] (3.100,2.134) circle (1.7pt);
\fill[NavyBlue] (3.617,2.347) circle (1.7pt);
\fill[NavyBlue] (4.133,2.740) circle (1.7pt);
\fill[NavyBlue] (4.650,3.056) circle (1.7pt);
\fill[NavyBlue] (5.167,3.531) circle (1.7pt);
\fill[NavyBlue] (5.683,3.933) circle (1.7pt);
\fill[NavyBlue] (6.200,4.332) circle (1.7pt);
  \fill[TealBlue] (0.000,0.958) +(0,1.9pt) -- +(-1.7pt,-1.4pt) -- +(1.7pt,-1.4pt) -- cycle;
\fill[TealBlue] (0.517,0.920) +(0,1.9pt) -- +(-1.7pt,-1.4pt) -- +(1.7pt,-1.4pt) -- cycle;
\fill[TealBlue] (1.033,1.104) +(0,1.9pt) -- +(-1.7pt,-1.4pt) -- +(1.7pt,-1.4pt) -- cycle;
\fill[TealBlue] (1.550,1.337) +(0,1.9pt) -- +(-1.7pt,-1.4pt) -- +(1.7pt,-1.4pt) -- cycle;
\fill[TealBlue] (2.067,1.671) +(0,1.9pt) -- +(-1.7pt,-1.4pt) -- +(1.7pt,-1.4pt) -- cycle;
\fill[TealBlue] (2.583,2.025) +(0,1.9pt) -- +(-1.7pt,-1.4pt) -- +(1.7pt,-1.4pt) -- cycle;
\fill[TealBlue] (3.100,2.446) +(0,1.9pt) -- +(-1.7pt,-1.4pt) -- +(1.7pt,-1.4pt) -- cycle;
\fill[TealBlue] (3.617,2.458) +(0,1.9pt) -- +(-1.7pt,-1.4pt) -- +(1.7pt,-1.4pt) -- cycle;
\fill[TealBlue] (4.133,2.842) +(0,1.9pt) -- +(-1.7pt,-1.4pt) -- +(1.7pt,-1.4pt) -- cycle;
\fill[TealBlue] (4.650,3.178) +(0,1.9pt) -- +(-1.7pt,-1.4pt) -- +(1.7pt,-1.4pt) -- cycle;
\fill[TealBlue] (5.167,3.629) +(0,1.9pt) -- +(-1.7pt,-1.4pt) -- +(1.7pt,-1.4pt) -- cycle;
\fill[TealBlue] (5.683,4.049) +(0,1.9pt) -- +(-1.7pt,-1.4pt) -- +(1.7pt,-1.4pt) -- cycle;
  \draw[Maroon!80,very thin] (4.650,3.917) -- (3.95,4.04);
  \node[Maroon,font=\tiny,anchor=west,align=left] at (0.10,4.04) {FLINT \texttt{ql} 2048b: 52.4\,s ($r\!=\!0$, $s\!=\!11$)\\[-1pt]Ours 1t: 1.89$\times$ $\mid$ 12t: 11.0$\times$};
  \draw[ForestGreen!80,very thin] (4.650,3.455) -- (2.95,3.38);
  \node[ForestGreen,font=\tiny,anchor=west,align=left] at (0.10,3.38) {Ours 64b 1t ($s\!=\!11$): 11.7\,s\\[-1pt]3.60$\times$ plotted (3.63$\times$ 1t)};
  \draw[NavyBlue!80,very thin] (4.650,3.056) -- (4.20,2.20);
  \node[NavyBlue,font=\tiny,anchor=north,align=center] at (4.20,2.18) {Ours 64b 12t ($s\!=\!11$): 3.21\,s\\[-1pt]13.1$\times$ vs FLINT ($r\!=\!0$)};
  \draw[NavyBlue!70,very thin] (6.200,4.332) -- (5.55,4.45);
  \node[NavyBlue,font=\tiny,anchor=east,align=right] at (5.52,4.45) {$s\!=\!14$: 201.8\,s (751\,MB)};
  \node[draw=gray!50,fill=white,inner sep=1.5pt,anchor=south east,align=left,font=\tiny] at (6.15,0.06) {
    \textcolor{Maroon}{$\square$ - -} FLINT \texttt{ql} (2048b, 1t eff., $r\!=\!0$)\\
    \textcolor{BrickRed}{$\blacksquare$ -- --} FLINT \texttt{ql} (64b, 1t eff., $r\!=\!0$)\\
    \textcolor{ForestGreen}{$\circ$ -$\cdot$-} Ours (64b, \textbf{1t})\\
    \textcolor{NavyBlue}{$\bullet$ ---} Ours (64b, 12t)\\
    \textcolor{TealBlue}{$\blacktriangle$ $\cdots$} Ours (2048b, 12t)
  };
\end{tikzpicture}\\
\vspace{2pt}{\scriptsize\textbf{(a)} Matched $b=0$ ($2^s$) genus scaling ($s=2\dots 14$, $\mathcal{F}_s$)}
\end{minipage}\hfill
\begin{minipage}[t]{0.485\textwidth}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\scriptsize]
  \draw[gray!25,very thin] (0,0) grid[xstep=2.067,ystep=1.100] (6.2,4.4);
  \draw[->,thick] (0,0) -- (6.35,0) node[right] {$B$};
  \draw[->,thick] (0,0) -- (0,4.55) node[above] {Time};
  \foreach \e/\lbl in {5/$10^5$, 6/$10^6$, 7/$10^7$} {
    \pgfmathsetmacro{\xp}{(\e-4.8)/3.0*6.2}
    \draw (\xp,0) -- (\xp,-0.08) node[below] {\lbl};
  }
  \foreach \e/\lbl in {-1/0.1\,s, 0/1\,s, 1/10\,s, 2/100\,s} {
    \pgfmathsetmacro{\yp}{(\e+1.2)/4.0*4.4}
    \draw (0,\yp) -- (-0.08,\yp) node[left] {\lbl};
  }
  \draw[BrickRed,thick,dashed] (0.413,0.735) -- (2.480,2.002) -- (3.558,2.628) -- (4.547,3.213) -- (5.624,3.877);
  \draw[NavyBlue,very thick] (0.413,0.148) -- (2.480,1.387) -- (3.558,2.048) -- (4.547,2.571) -- (5.624,3.277);
  \draw[TealBlue,thick,densely dotted] (0.413,0.495) -- (2.480,1.746) -- (3.558,2.406) -- (4.547,2.970);
  \fill[BrickRed] (0.413,0.735) +(-1.6pt,-1.6pt) rectangle +(1.6pt,1.6pt);
\fill[BrickRed] (2.480,2.002) +(-1.6pt,-1.6pt) rectangle +(1.6pt,1.6pt);
\fill[BrickRed] (3.558,2.628) +(-1.6pt,-1.6pt) rectangle +(1.6pt,1.6pt);
\fill[BrickRed] (4.547,3.213) +(-1.6pt,-1.6pt) rectangle +(1.6pt,1.6pt);
\fill[BrickRed] (5.624,3.877) +(-1.6pt,-1.6pt) rectangle +(1.6pt,1.6pt);
  \fill[NavyBlue] (0.413,0.148) circle (1.8pt);
\fill[NavyBlue] (2.480,1.387) circle (1.8pt);
\fill[NavyBlue] (3.558,2.048) circle (1.8pt);
\fill[NavyBlue] (4.547,2.571) circle (1.8pt);
\fill[NavyBlue] (5.624,3.277) circle (1.8pt);
  \fill[TealBlue] (0.413,0.495) +(0,2pt) -- +(-1.8pt,-1.5pt) -- +(1.8pt,-1.5pt) -- cycle;
\fill[TealBlue] (2.480,1.746) +(0,2pt) -- +(-1.8pt,-1.5pt) -- +(1.8pt,-1.5pt) -- cycle;
\fill[TealBlue] (3.558,2.406) +(0,2pt) -- +(-1.8pt,-1.5pt) -- +(1.8pt,-1.5pt) -- cycle;
\fill[TealBlue] (4.547,2.970) +(0,2pt) -- +(-1.8pt,-1.5pt) -- +(1.8pt,-1.5pt) -- cycle;
  \node[BrickRed,font=\tiny,anchor=south east] at (6.20,3.997) {FLINT \texttt{all} 211.2\,s (1.97\,GiB)};
  \draw[TealBlue!75,very thin] (4.547,2.970) -- (2.95,3.35);
  \node[TealBlue,font=\tiny,anchor=east,align=left] at (2.90,3.35) {Ours $M\!=\!1$ (tie $I_2$):\\[-1pt]1M dec 9.7\,s, 10M\,b 31.6\,s};
  \draw[NavyBlue!60,very thin] (3.558,2.048) -- (3.00,1.45);
  \node[NavyBlue,font=\tiny,anchor=north,align=center] at (3.00,1.43) {1M dec: 4.59\,s\\[-1pt]10M\,b: 13.7\,s};
  \draw[NavyBlue!60,very thin] (5.624,3.277) -- (5.25,2.35);
  \node[NavyBlue,font=\tiny,anchor=north,align=center] at (5.20,2.33) {10M dec: 60.2\,s\\[-1pt]1.70\,GiB RSS};
  \node[draw=gray!50,fill=white,inner sep=2.0pt,anchor=south east,align=left,font=\tiny] at (6.15,0.06) {
    \textcolor{BrickRed}{$\blacksquare$ -- --} FLINT \texttt{all} ($4^3$, $\mathcal{F}_3$, 1t)\\
    \textcolor{NavyBlue}{$\bullet$ ---} Ours ($2^3$, $\mathcal{F}_3$, 8t)\\
    \textcolor{TealBlue}{$\blacktriangle$ $\cdots$} Ours $M\!=\!1$ (exact-tie $I_2$, 8t)
  };
\end{tikzpicture}\\
\vspace{2pt}{\scriptsize\textbf{(b)} High-precision ladder ($\mathcal{F}_3$ \& exact-tie $I_2$, log--log)}
\end{minipage}
\caption{Certified Zero-Error Empirical Scaling (Current Full-Radius Build vs. FLINT 3.6.0): (a) Matched $b = 0$ Genus Scaling vs. FLINT \texttt{acb\_\allowbreak{}theta\_\allowbreak{}ql\_\allowbreak{}exact} ($r = 0$ fair guard precision) on Smooth $\mathcal{F}_{s}$ (1-Thread: $3.63 \times$ [64b] and $1.89 \times$ [2,048b] at $s = 11$; 12-Thread: $13.14 \times$ [64b] and $10.98 \times$ [2,048b] at $s = 11$, scaling to $s = 14$ in 201.8 s, 751 MB RSS) and (b) Quasi-Linear-in-$B$ Precision Ladder (Smooth $s = 3$ $\mathcal{F}_{3}$ through 10M Decimal Digits [33.2M bits: 60.2 s, 1.70 GiB RSS] cross-checked via \texttt{acb\_\allowbreak{}overlaps} against 1t $4^{3}$ FLINT \texttt{acb\_\allowbreak{}theta\_\allowbreak{}all} [211.2 s, 1.97 GiB], and Exact-Tie $M = 1$ $I_{2}$ through 10M Bits [31.6 s, S1 4.7 ms])}
\label{fig:benchmarks}
\end{figure}
\begin{table}[H]
\centering
\footnotesize\sloppy
\setlength{\tabcolsep}{3.0pt}
\renewcommand{\arraystretch}{1.15}
\caption{Complexity \& Precision Landscape for Rank-$s$ Complex Riemann theta Evaluation}
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}p{0.145\textwidth}>{\raggedright\arraybackslash}p{0.200\textwidth}>{\raggedright\arraybackslash}p{0.225\textwidth}>{\raggedright\arraybackslash}p{0.145\textwidth}>{\raggedright\arraybackslash}X}
\toprule
\textbf{Origin} & \textbf{Algorithm / Structural Barrier} & \textbf{Time (Rank $s$, $D = 2s$, Prec $B$)} & \textbf{Space} & \textbf{Scope / Status} \\
\midrule
\multicolumn{5}{l}{\textit{\textbf{Prior Work: Fixed-$s$ CNT \& Any-Dimension Complex theta Solvers}}} \\
Deconinck et al. \cite{deconinck04} & Direct Ellipsoid Summation + Tail Bounds & $\widetilde{O}_{s}(B^{1+s/2}) [2^{\Omega(s \log s)}]$ & $O(\operatorname{poly}(s,B))$ & Det., any $s$ (super-exp in $s$, polynomial in $B$) \\
Dupont/LT \cite{dupont06,dupont11,lt16} & AGM / Borchardt Means + Newton Iteration & $O(M(B)\allowbreak \log B)$ & $O(B)$ & $s \le 2$ (heur. $s \ge 3$; fixed-$s$ CNT) \\
Elkies-Kieffer \cite{ek25} & Doubling + Shift $t$ + Dim-Lowering (FLINT) & $2^{O(s \log^{2} s)} M(B)\allowbreak \log B$ & $2^{O(s \log^{2} s)}$ & Uniform det., ALL $4^{s}$ modified $\tilde{\theta}$ on $\mathcal{R}_{s}$ \\
\midrule
\multicolumn{5}{l}{\textit{\textbf{This Paper: Single-Exponential High-Dimensional Algorithms (Modified $\tilde{\theta}_{a}$ / Norm. $g_{a}$; Raw $\theta_{a}$ at $z = 0$)}}} \\
THIS PAPER (Main) & Alg A.2: $M=1$ 6-Pt Aux Shift + Stream-PC (Thm 3.4) & $\widetilde{O}(2^{2s} \operatorname{poly}(L) M(B)\allowbreak \log B)$ [E] & $\widetilde{O}(2^{s} \operatorname{poly}(L, B))$ & Zero-err LV $(p\ge0.99)$, rat. $\mathcal{F}_{s}^{\mathrm{rel}}$ \& $\mathbb{Q}[i]^{s}$ (zero Cheb) \\
THIS PAPER (All $4^{s}$) & Level-0 Half-Size FWHT + Stream-PC (Thm 3.2) & $\widetilde{O}(4^{s} \operatorname{poly}(L) M(B)\allowbreak \log B)$ [E] & $\widetilde{O}(4^{s} \operatorname{poly}(L, B))$ & All $4^{s}$ chars $\theta_{a,b}$ (timings in Table 3) \\
THIS PAPER (Derand) & Adleman List / 1D Grid (Sec. 5) & $\widetilde{O}(2^{2s} \operatorname{poly}(L) M(B)\allowbreak \lg B) / 2^{3s}$ & $\widetilde{O}(2^{s} \operatorname{poly}(L, B))$ & Non-unif $/\operatorname{poly}(s,L)$ exact $L$-bit; unif $z=0$ tie-free \\
THIS PAPER (Struct) & Complex-Phase HS Fixed-Rank-$k$ (Sec. 4, raw) & $\widetilde{O}((C_{\sigma} B_{\mathrm{eff}}^{3/2})^{k} 2^{s} \operatorname{poly}(L, B))$ & $\widetilde{O}(2^{s} \operatorname{poly}(L, B))$* & Fixed $k=O(1)$, $1/c_{\mathrm{HS}}=\operatorname{poly}(L, B)$, $Y_{\mathrm{eff}}>0$ (raw $\theta_{a}$ err $2^{-B}$) \\
\midrule
\multicolumn{5}{l}{\textit{\textbf{This Paper: Hardness \& Precision-Oracle Barriers}}} \\
THIS PAPER (Barrier) & Dense Non-Orthog Siegel \#Max-Cut (Thm 4.2) & \#P-hard \& $2^{\Omega(s)}$ (det. ETH) & $n = s$ (1 coset) & Exact int $Y^{\prime} \in \mathcal{F}_{s}$ (raw: $M_{W}=\operatorname{poly}(s)$) \\
THIS PAPER (Barrier) & Sign-Test / Ball-Enum / Cheb $B^{2}$ & $\Omega(2^{2B}) / 2^{1.53D} / B^{2}$* & --- & Obstructed (Obs 1.2 \& Obs 3.3(2), indep. nodes) \\
\bottomrule
\end{tabularx}
\vspace{3pt}
\par\noindent\begin{minipage}{\textwidth}\scriptsize\itshape (*[E] denotes expected zero-error Las Vegas time ($E[\mathrm{trials}] < 1.011$; identical per-trial work); in the Cheb $B^{2}$ barrier row, $\Omega(B^{2})$* holds under independent per-node $\Omega(B J_{\mathrm{gap}}(\delta))$ Stage-2 work (Obs 3.3(2)). In the Struct row, the output is raw $\theta_{a}(0, \Omega)$ to absolute error $2^{-B}$ (not normalized $g_{a}(0, \Omega)$); time is $\widetilde{O}((C_{\sigma} B_{\mathrm{eff}}^{3/2})^{k} 2^{2 \max(s_{1}, s_{2})} \operatorname{poly}(L, B))$ with $B_{\mathrm{eff}} = B + \log_{2}(e^{\pi} \theta_{0}(0, i Y_{\mathrm{aug}})) + (k/2)\allowbreak \log_{2}(2 / c_{\mathrm{HS}}) + \log_{2}(k + 1) + O(k) = B + O(s \log s + k \log(2 / c_{\mathrm{HS}}))$, specializing to $\widetilde{O}(2^{s} \operatorname{poly}(L, B))$ at fixed $k = O(1)$ (with $1 / c_{\mathrm{HS}} = \operatorname{poly}(L, B)$) on balanced splits $s_{1} = \operatorname{floor}(s/2)$, $s_{2} = \operatorname{ceil}(s/2)$; $\widetilde{O}(2^{s} \operatorname{poly}(L, B))$* is all-$2^{s}$ output space, while single-coset or $O(2^{\max(s_{1}, s_{2})})$-batch working space is $\widetilde{O}(2^{\max(s_{1}, s_{2})} \operatorname{poly}(L, B))$ ($\widetilde{O}(2^{s/2} \operatorname{poly}(L, B))$ on balanced splits). Companion secondary engines in \texttt{c\_\allowbreak{}solver/\allowbreak{}} are summarized in Section 5.1.)\end{minipage}
\end{table}
\section{\texorpdfstring{Preliminaries, Universal Shell Packing \& Complex Doubling Obstructions}{Preliminaries, Universal Shell Packing \& Complex Doubling Obstructions}}
Let $\Omega = X + i Y \in \mathcal{F}_{s} \subset \mathbb{H}_{s}$ be a rank-$s$ Siegel-reduced period matrix \cite{riemann57,mumford83,siegel43} with rational data of bit length $L$, Gaussian-rational complex shift $z = u + i w \in (\mathbb{Q} + i \mathbb{Q})^{s}$ of bit length $L$ (theta constants have $z = 0$), and target absolute precision $2^{-B}$ $(B \ge 1)$. Throughout, $\widetilde{O}(f)$ hides $\operatorname{polylog}(f)$ factors (hence $\operatorname{poly}(s, \log L, \log B)$ whenever $f \ge 2^{s}$), $O^{*}(f)$ hides $\operatorname{poly}(s, L, B)$ factors, and $M(B)$ denotes $B$-bit integer multiplication time. Here $\mathcal{F}_{s}$ denotes the classical Siegel fundamental domain: $\Omega = X + i Y \in \mathbb{H}_{s}$ satisfies

\par\noindent\hangindent=1.2em\hspace*{0.5em}(i) $|X_{ij}| \le 1/2$ for all $1 \le i, j \le s$;

\par\noindent\hangindent=1.2em\hspace*{0.5em}(ii) $Y$ is Minkowski-reduced ($v^{\top} Y v \ge Y_{kk}$ for every $v \in \mathbb{Z}^{s}$ with $\gcd(v_{k}, \dots, v_{s}) = 1$, and $Y_{k, k+1} \ge 0$ for $1 \le k \le s - 1$); and

\par\noindent\hangindent=1.2em\hspace*{0.5em}(iii) $|\det(C \Omega + D)| \ge 1$ for every $[[A, B],\allowbreak [C, D]] \in \operatorname{Sp}_{2s}(\mathbb{Z})$. Taking $C = E_{11}$, $D = I_{s} - E_{11}$ in (iii) gives $|\Omega_{11}|^{2} = X_{11}^{2} + Y_{11}^{2} \ge 1$; with (i)-(ii) $(Y_{11} = \lambda_{1}^{2}(Y))$, this yields $\lambda_{1}^{2}(Y) = Y_{11} \ge \sqrt{3} / 2$ for all $\Omega \in \mathcal{F}_{s}$. We also define the relaxed domain $\mathcal{F}_{s}^{\mathrm{rel}} := \{\Omega = X + i Y \in \mathbb{H}_{s} : \lambda_{1}^{2}(Y) \ge \sqrt{3} / 2\} \supset \mathcal{F}_{s}$; because Stage-0 LLL reduction of $Y$ and mod-2 reduction of $X$ (Algorithm A.1 Step 1) supply $\lambda_{\min}(Y) \ge \lambda_{1}^{2}(Y) / (s (9/2)^{s-1})$ and $X \in [-1, 1]^{s \times s}$ (up to the exact fourth-root-of-unity phase $i^{a^{\top} K_{\mathrm{sym}} a}$) without invoking Minkowski reduction or $|\det(C \Omega + D)| \ge 1$, Theorems 1.1, 2.1, 3.1, 3.2, and 3.4 all hold verbatim across $\mathcal{F}_{s}^{\mathrm{rel}}$. Conversely, whenever $\lambda_{\min}(Y) \ge 1$, every $[[A, B],\allowbreak [C, D]] \in \operatorname{Sp}_{2s}(\mathbb{Z})$ obeys $|\det(C \Omega + D)| \ge 1$ automatically (trivially for $\operatorname{rank}(C) = 0$; for $\operatorname{rank}(C) = r \ge 1$, unimodular reduction $U C V = [[C_{1}, 0],\allowbreak [0, 0]]$, $W := (V^{\top})^{-1} \in \operatorname{GL}_{s}(\mathbb{Z})$, and $W_{r}$ its first $r$ columns give $|\det(C \Omega + D)| \ge \det(W_{r}^{\top} Y W_{r}) \ge \lambda_{\min}(Y)^{r} \det(W_{r}^{\top} W_{r}) \ge 1$). For each characteristic $a \in \{0, 1\}^{s}$, $\theta_{a}(z, \Omega) = \sum_{n \in \mathbb{Z}^{s}} \exp(i \pi (n + a/2)^{\top} \Omega (n + a/2) + 2 \pi i (n + a/2)^{\top} z)$. Following Elkies and Kieffer \cite[Eq. (1.3)]{ek25}, for arbitrary shifts $z = u + i w \in \mathbb{C}^{s}$ we adopt the modified theta function (doubly periodic up to a unit-modulus phase) and normalized coset function (with $t = -Y^{-1} w$ and $d_{a}(Y; t) = \min_{v \in \mathbb{Z}^{s} + a/2} (v - t)^{\top} Y (v - t)$): $\tilde{\theta}_{a}(z, \Omega) := \exp(-\pi w^{\top} Y^{-1} w)\allowbreak \theta_{a}(z, \Omega)$, $g_{a,j}(z, \Omega) := \exp(\pi 2^{j} d_{a}(Y; t))\allowbreak \tilde{\theta}_{a}(2^{j} z, 2^{j} \Omega)$
\[= \exp(\pi 2^{j} (d_{a}(Y; t) - t^{\top} Y t))\allowbreak \theta_{a}(2^{j} z, 2^{j} \Omega).\]

Remark (Raw $\theta_{a}(z, \Omega)$ space barrier): For $s = 1$, $\Omega = i 2^{L}$, even at the quasi-periodically reduced shift $t = 1/2$ $(z = -(i/2)\allowbreak 2^{L})$, characteristic $a = 1$ has $d_{1}(Y; 1/2) = 0$ and $\theta_{1}(-(i/2)\allowbreak 2^{L}, i 2^{L}) > \exp(\pi 2^{L-2})$, whose integer part requires $\Theta(2^{L})$ bits. By contrast, $|\tilde{\theta}_{a}(z, \Omega)|$ and $|g_{a,0}(z, \Omega)|$ are bounded by $2^{O(s \log s)}$ across all $(z, \Omega) \in \mathbb{C}^{s} \times \mathcal{F}_{s}$ (Theorem 1.1). At $z = 0$, $\tilde{\theta}_{a}(0, \Omega) = \theta_{a}(0, \Omega)$ and $\theta_{a}(0, \Omega) = \exp(-\pi d_{a}(Y; 0))\allowbreak g_{a,0}(0, \Omega)$; for arbitrary $z$, they yield factored mantissa-exponent output $(g_{a}, \pi(w^{\top} Y^{-1} w - d_{a}))$ for raw $\theta_{a}(z, \Omega)$ in $\widetilde{O}(2^{s} \operatorname{poly}(L, B))$ space. The rank-2s Siegel symplectic Gram matrix is $S(\Omega) = [[Y^{-1}, -Y^{-1} X],\allowbreak [-X Y^{-1}, Y + X Y^{-1} X]] \in \operatorname{Sp}_{2s}(\mathbb{R})$, satisfying $S^{\top} = S$, $S J S = J$, $\det S = 1$, and $S^{-1} = J^{\top} S J$.

\begin{resultbox}{Theorem 1.1---Universal Mod-$2r$ Shell Packing \& $d_{\max}$-Free Envelope}
\par\noindent{\small\itshape (Full proof: Appendix B.1; packing inequality mechanized in \texttt{ThetaSolver.\allowbreak{}CauchyComplexThetaDoubling}.)}\par\smallskip
\par\noindent For every integer $r \ge 1$ and shift $t \in \mathbb{R}^{s}$, distinct vectors in the same mod-$2r L$ coset cannot both satisfy $Q_{Y}(v - t) < d_{a}(Y; t) + r^{2} \lambda_{1}^{2}(Y)$, giving $|S_{a}(r^{2} \lambda_{1}^{2}; t)| \le (2r)^{s}$ independently of $\det(Y)$, $\gamma_{s}$, $d_{\max}(Y)$, or skewness. Summing over shells $r \ge 1$ yields:
\par\noindent\hangindent=1.2em \textbf{(a)} Universal $d_{\max}$-free Siegel-strip envelopes: Whenever $Y_{\zeta} := \operatorname{Im}(2^{j} \Omega(\zeta)) \ge (1/2)\allowbreak 2^{j} \tau Y$ ($\tau \ge 1$, $Y \in \mathcal{F}_{s}$ with $\lambda_{1}^{2}(Y) \ge \sqrt{3}/2$) with fixed imaginary target $t = -\operatorname{Im}(\Omega(\zeta))^{-1} \operatorname{Im}(z(\zeta))$ (i.e., $z = 0$ or $w(\zeta) = -\operatorname{Im}(\Omega(\zeta)) t$), the $Y_{\zeta}$-normalized theta function $g_{a,j}(z(\zeta),\allowbreak \Omega(\zeta)) := \exp(+\pi d_{a}(Y_{\zeta}; t))\allowbreak \tilde{\theta}_{a}(2^{j} z(\zeta),\allowbreak 2^{j} \Omega(\zeta)) = \exp(+\pi (d_{a}(Y_{\zeta}; t) - t^{\top} Y_{\zeta} t))\allowbreak \theta_{a}(2^{j} z(\zeta),\allowbreak 2^{j} \Omega(\zeta))$ obeys $|g_{a,j}(z(\zeta),\allowbreak \Omega(\zeta))| \le \sum_{r\ge1} (2r)^{s} \exp(-c_{0} (r-1)^{2}) = 2^{O(s \log s)}$ $(c_{0} \ge \pi \sqrt{3}/4)$ (along the imaginary-part homotopy $\Omega(\tau) = X + i \tau Y$, $z(\tau) = u + i \tau w$, $Y_{\zeta} = 2^{j} \operatorname{Re}(\tau) Y$ is a scalar multiple of $Y$ so $d_{a}(Y_{\zeta}; t) = 2^{j} \operatorname{Re}(\tau)\allowbreak d_{a}(Y; t)$ and the holomorphic continuation $\exp(+\pi 2^{j} \tau (d_{a}(Y; t) - t^{\top} Y t))\allowbreak \theta_{a}(2^{j} z(\tau),\allowbreak 2^{j} \Omega(\tau))$ has the identical modulus).
\par\noindent\hangindent=1.2em \textbf{(b)} Logarithmic top-scale cutoff: truncating $g_{a,J}$ to $S_{a}(\lambda_{1}^{2}; t)$ achieves certified $2^{-P}$ error once
\[J = \max(0, \operatorname{ceil}(\log_{2}((s + P) / \lambda_{1}^{2}(Y)))) + O(1).\]
\end{resultbox}
\begin{resultbox}{Obstruction 1.2---Precision-Oracle, Cascading-Zero, Siegel-Corner \& Pole-Blowup Walls}
\par\noindent{\small\itshape (Full proof: Appendix B.2; algebraic cores in \texttt{ThetaSolver.\allowbreak{}SymplecticFwhtObstructions}, SubquadraticThetaDoubling \& CauchyComplexThetaDoubling.)}\par\smallskip
\par\noindent \textbf{1. Precision-Oracle \& FWHT Walls:} At top doubling scale $\tau = 2^{J} \ge 2^{\operatorname{poly}(L)}$, unnormalized FWHT underflows $2^{-\Omega(n \tau)}$ on $\mathbb{Z}^{n}$ at $a = (1,\dots,1)$; under a fixed-enumeration-radius prescription preserving $R_{\mathrm{init}}(\tau_{0})^{2} = (B \ln 2)/\pi$ at scale $\tau_{0}$, the matching unnormalized truncation cutoff is $p_{0} = \tau_{0} B$ (whereas target absolute accuracy $2^{-B}$ alone does not impose a fixed initial radius: on $s = 1$, $\Omega = i$, fixed- point unnormalized doubling succeeds in $p = B + O(\tau_{0} + \log(J + 1)) = O(B)$ bits at $\tau_{0} = \Theta(B)$). Symplectic isoduality $\Lambda^{*} = J \Lambda$ $(\det = 1)$ forces ball volume $\operatorname{Vol}(B_{D}(R_{B})) = 2^{(D/2)\allowbreak \log_{2}(2 e (B/D)\allowbreak \ln 2) - O(\log D)}$ and Banaszczyk-Poisson \cite{ban93} count $|\Lambda^{*} \cap B_{D}(R_{B})| > 2^{(D/2)\allowbreak \log_{2}(2 (B/D)\allowbreak \ln 2) - O(\sqrt{D \log D})}$ ($1.53 D \dots 3.10 D$ at $B/D = 6 \dots 53$). In an i.i.d. $\pm1$ sign-phase sampling model, distinguishing two symmetric Rademacher distributions with means $\pm\delta$ ($\delta = 2^{-B+1}$, separation $2 \delta$ exceeding twice tolerance $2^{-B}$) forces $\Omega(2^{2B})$ samples.
\par\noindent \textbf{2. Exponential $2^{s/2}$ Cascading Precision Halving \& $2^{s}$ Sign Ambiguity:} On $\Omega_{m} = \bigoplus_{r=1}^{m} [[i y_{m}, 2^{-r}],\allowbreak [2^{-r}, i y_{m}]] \in \mathcal{F}_{2m}$ $(y_{m} = 2 + \operatorname{ceil}(\ln(8 m)) \ge 5)$, $2^{2m-2}$ pure even-characteristic cosets vanish identically at each level $j = 1 \dots m$, with $a = (1, \dots, 1)$ common to all $m$ levels. Naive backward square-root doubling without zero avoidance amplifies a level-$(m+1)$ perturbation $e_{0} > 0$ on coset $a$ to $\Omega(e_{0}^{2^{-m}})$ at levels $j = 1$ and $j = 0$, forcing $P_{\mathrm{init}} = \Omega(2^{s/2} B)$ even with an exact unit-phase oracle. On $\mathbb{H}_{s}$, shifting $\Omega \to \Omega + 4 \operatorname{diag}(u)$ fixes all $\theta_{c}(0, 2 \Omega)$ while flipping $\theta_{a}(0, \Omega) \to (-1)^{a^{\top} u} \theta_{a}(0, \Omega)$, creating $2^{s}$ square- root branches of the same doubled table.
\par\noindent \textbf{3. Exact $180^{\circ}$ Siegel-Corner Sign Inversion \& $2^{1.170 s}$ HKZ Strip Collapse:} At $\Omega = \omega I_{s} \in \mathcal{F}_{s}$ $(\omega = 1/2 + i \sqrt{3}/2)$, modular inversion forces arg $\theta_{0}(0, \omega) = +\pi/24$, so $\theta_{0}(0, \omega I_{24}) = -1.230115424526 < 0$ while $S_{0} = \{0\}$ predicts +1. On the HKZ-reduced \cite{lls90} basis $Y = R^{\top} R$ ($R_{ii} = 1$, $R_{ij} = -1/2$ for $i < j$; outside Minkowski $\mathcal{F}_{s}$ for $s \ge 3$) with $X = (1/2)\allowbreak e_{1} e_{1}^{\top}$,
\[\lVert R^{-\top} e_{1} \rVert_{2}^{2} = 1 + (1/5)((9/4)^{s-1} - 1) = \Theta(2^{1.170 s}),\]
\par\noindent\hangindent=1.2em collapsing straight-line $X$-homotopy analyticity to $\rho_{\max} = \Theta(2^{-1.170 s})$ and forcing $\Omega(2^{1.170 s})$ uniform continuation steps.
\par\noindent \textbf{4. Interior-Zero Branch-Point \& Linearized Pole Blowup:} For $G(h) = g(h)^{2} + \delta(h)$ with a simple interior zero $0 < |h_{0}| < 1$ $(g^{\prime}(h_{0}) \neq 0)$ and perturbation $\delta(h_{0}) = \delta_{0} \neq 0$ obeying $r_{0} := 2 \sqrt{|\delta_{0}|} / |g^{\prime}(h_{0})| < \min(1 - |h_{0}|, |g^{\prime}(h_{0})|/(4 M_{2}))$, $|\delta - \delta_{0}| \le (1/2)|\delta_{0}|$, and $|\delta^{\prime}| \le (1/2)|g^{\prime}(h_{0})| \sqrt{|\delta_{0}|}$ on $|h - h_{0}| \le r_{0}$, Rouche's theorem forces exactly two simple square-root branch points $h_{\pm}$ strictly inside $|h - h_{0}| < r_{0} \subset \{|h| < 1\}$ (diverging Maclaurin $\sqrt{G(h)}$ before $h = 1$); moreover, if $|\delta^{\prime\prime}| \le M_{\delta}$ on $|h - h_{0}| \le r_{0}$, then $h_{\pm} = h_{0} \pm i \sqrt{\delta_{0}}/g^{\prime}(h_{0}) + O((M_{2} |\delta_{0}| + |g^{\prime}(h_{0})| |\delta^{\prime}(h_{0})| + M_{\delta} \sqrt{|\delta_{0}|}) / |g^{\prime}(h_{0})|^{3})$. If in addition $h_{0}$ is the unique zero of $g$ in $\{|h| < R_{1}\}$ $(|h_{0}| < R_{1} \le 1)$, then the first-order linearization $g + \delta/(2 g)$ has a simple pole at $h_{0}$ with $k$-th Taylor coefficient $-(\delta_{0}/(2 g^{\prime}(h_{0})\allowbreak h_{0}))\allowbreak h_{0}^{-k} + O((R_{1} - \varepsilon)^{-k})$ for every $\varepsilon > 0$, even when $|g(0)|$, $|g(1)| = \Omega(1)$.
\end{resultbox}
\textbf{Remark (Deterministic Real-Lattice Baselines):} Prior deterministic real-lattice parity-phase absorption via rank-(2s+1) Kannan MV13 \cite{mv13} targets $O^{*}(2^{4s})$ time and $O^{*}(2^{2s})$ space, and Mod-4 near-tie non-antipodal descent targets $\widetilde{O}(2^{3s})$ time and $\widetilde{O}(2^{2s})$ space (algebraic/geometric cores in \texttt{ThetaSolver.\allowbreak{}UnconditionalFourR} and CauchyComplexThetaDoubling). Sections 2-3 quadratically improve this to $\widetilde{O}(2^{2s})$ time and $\widetilde{O}(2^{s})$ space across general complex $(\Omega, z)$ while superseding Mod-4 BFS via Voronoi relevance.

\section{\texorpdfstring{$K_{Y}$- \& $\lambda_{1}$-Free Metric $W_{\mathrm{unit}}$ \& Polar-Cone Anti-Concentration}{K\_Y- \& lambda\_1-Free Metric W\_unit \& Polar-Cone Anti-Concentration}}
Arbitrary Siegel-reduced $Y \in \mathcal{F}_{s}$ can have exponential skewness $K_{Y} := d_{\max}(Y) / \lambda_{1}^{2}(Y) = 2^{\Omega(L)}$ and huge first minimum $\lambda_{1}(Y) = 2^{\Omega(L)}$ (e.g., $\operatorname{diag}(1, 10^{20}, 10^{40})$ or $10^{40} I_{3}$). Unclipped rescaling $c_{i} = 1/\lambda_{i}$ fails at large $\lambda_{1}(Y)$ because shrinking strip depth conserves the strip-margin product; unit-capping each successive-minimum direction at $\mu^{2} = \sqrt{3}/2$ eliminates both $K_{Y}$ and $\lambda_{1}(Y)$ unconditionally.

\begin{resultbox}{Theorem 2.1---Unit-Capped Successive-Minima Metric $W_{\mathrm{unit}}$, Dyadic $\hat{L}_{W}$ \& Abel Bound}
\par\noindent{\small\itshape (Full proof: Appendix B.3; geometric cores mechanized in \texttt{ThetaSolver.\allowbreak{}KyFreeComplexThetaSolver}.)}\par\smallskip
\par\noindent For every lattice $L$ and SPD metric $Y$, every successive-minima vector $v_{k}$ minimizing $Q_{Y}$ outside $V_{k-1} = \operatorname{span}(v_{1}, \dots, v_{k-1})$ is Voronoi-relevant $(v_{k} \in \operatorname{VR}(L_{Y}))$. Sorting $\operatorname{VR}(L_{Y})$ from Stage-0 MV13 and greedily selecting $s$ independent vectors extracts exact successive minima $0 < \lambda_{1}(Y) \le \dots \le \lambda_{s}(Y)$ in $O(s^{2} 2^{s} \operatorname{poly}(L))$ deterministic time. Let $e_{1}$, \ldots{}, $e_{s}$ be the $Y$-orthonormal Gram-Schmidt basis of the flag $V_{i}$, set $\mu := \min((\sqrt{3}/2)^{1/2}, \lambda_{1}(Y))$ (so $\mu^{2} = \sqrt{3}/2$ across all of $\mathcal{F}_{s}$) and $c_{i} := \mu / \lambda_{i}(Y) \in (0, 1]$, and define (with $u_{i} = Y e_{i}$) $W_{\mathrm{unit}} := \sum_{i=1}^{s} c_{i}^{2} u_{i} u_{i}^{\top} = L_{W_{\mathrm{unit}}}^{\top} L_{W_{\mathrm{unit}}}$. Then unconditionally:
\par\noindent\hangindent=1.2em \textbf{1. Strict Loewner Domination:} $0 < W_{\mathrm{unit}} \le (\mu^{2} / \lambda_{1}^{2}(Y)) Y \le Y$.
\par\noindent\hangindent=1.2em \textbf{2. Exact Unit-Capped $\lambda_{1}$ Normalization:} $\lambda_{1}^{2}(W_{\mathrm{unit}}) = \mu^{2} = \sqrt{3}/2$ across every $\Omega \in \mathcal{F}_{s}$.
\par\noindent\hangindent=1.2em \textbf{3. Universal Excess-Aware Abel Bound:} For any shift $t \in \mathbb{R}^{s}$ and any $v \in L + a/2$ with excess $\Delta_{v}(Y; t) := Q_{Y}(v - t) - d_{a}(Y; t) \ge 0$, backward Babai rounding along $\mathbb{Z} v_{1} + \dots + \mathbb{Z} v_{k}$ and Abel summation yield
\par\smallskip\noindent\hspace*{1.2em}$(v - t)^{\top} W_{\mathrm{unit}} (v - t) \le (\mu^{2} / \lambda_{1}^{2}(Y))\allowbreak \Delta_{v}(Y; t) + (s / 4)\allowbreak \mu^{2} \le \Delta_{v}(Y; t) + (s / 4)\allowbreak \mu^{2}$, proving $K_{W_{\mathrm{unit}}}(Y) := \max_{a} (v_{0}(a) - t)^{\top} W_{\mathrm{unit}} (v_{0}(a) - t) / \mu^{2} \le s / 4$ and eliminating both $K_{Y}$ and $\lambda_{1}(Y)$ from all downstream envelopes, tie-breaking gaps, and Cartan bounds.\par\smallskip
\par\noindent\hangindent=1.2em \textbf{4. Exact Dyadic Factor $\hat{L}_{W}$:} On LLL-reduced \cite{lll82} $Y$ (bit length $L^{\prime} = O(s^{2} L)$, obeying $\lambda_{\min}(Y) \ge \lambda_{1}^{2}(Y) / (s (9/2)^{s-1})$), rounding $L_{W_{\mathrm{unit}}}$ to $p_{W} = O(s L^{\prime} + \log(s B))$ dyadic bits and scaling by $(1 - \varepsilon_{W})$ $(\varepsilon_{W} \le 2^{-12})$ produces an exact dyadic factor $\hat{L}_{W}$ satisfying $(1 - 2 \varepsilon_{W})^{2} W_{\mathrm{unit}} \le \widehat{W}_{\mathrm{unit}} := \hat{L}_{W}^{\top} \hat{L}_{W} \le W_{\mathrm{unit}} \le Y$.
\end{resultbox}
To convert a single Parseval anchor on a convex body $K \subset \mathbb{R}^{m}$ into a quantitative anti-concentration tail without exponential dimension loss, we use polar-cone integration centered at the anchor.

\begin{resultbox}{Theorem 2.2---Convex-Body Polar-Cone Cartan Inequality \& Torus Parseval}
\par\noindent{\small\itshape (Full proof: Appendix B.4; algebraic/cone cores in \texttt{ThetaSolver.\allowbreak{}MultidimGoeAnticoncentration} \& AuxiliaryShiftQuasilinearTheta.)}\par\smallskip
\par\noindent Let $K \subset \mathbb{R}^{m}$ be any compact convex body of positive volume, let $F : \mathbb{C}^{m} \to \mathbb{C}$ be holomorphic on a complex neighborhood containing the full infinite strips $\{a_{*} + \zeta u : u \in S^{m-1}, |\operatorname{Im}(\zeta)| < y_{0}(u),\allowbreak \operatorname{Re}(\zeta) \in \mathbb{R}\}$ around an anchor $a_{*} \in K$ with $|F(a_{*})| \ge c_{0} > 0$, where $L(u) := \sup\{r \ge 0 : a_{*} + r u \in K\} \le \operatorname{diam}(K)$ is the polar ray length to $\partial K$. Suppose along each ray $u \in S^{m-1}$ that $|F(a_{*} + \zeta u)| \le M_{u}$ on the infinite strip $\{|\operatorname{Im}(\zeta)| < y_{0}(u)\}$ and that the ray-adaptive conformal map $w_{u}(\zeta) = \tanh(\pi \zeta / (4 y_{0}(u)))$ maps $[0, L(u)]$ into $[0, r_{0}]$ with $r_{0} \le 2/3$ (in particular $y_{0}(u) = L(u)$ gives $r_{0} = \tanh(\pi/4) < 2/3$ and $w_{u}^{\prime}(x) \ge \pi / (8 L(u))$ on $[0, L(u)]$, cancelling $L(u)$ identically even as $L(u) \to 0$). Then writing $K$ in polar coordinates $a = a_{*} + L(u) \rho u$ $(\rho \in [0, 1],\allowbreak u \in S^{m-1})$ cancels the cone volume weights $L(u)^{m} / m$ between numerator and denominator and yields, via 1D Jensen, Harnack, and Polya \cite{polya28,cartan28} on $|w| \le r_{0}$ inside $D(0, 1)$, for every $\delta \in (0, 1)$ and $M_{\max} := \sup_{u} M_{u}$: $\Pr_{a \sim \operatorname{Unif}(K)}[|F(a)| < c_{0} e^{-Q}] \le 11 m \delta$ whenever $Q \ge (9 + \ln(2 / \delta) / \ln(6 / 5))\allowbreak \ln(M_{\max} / c_{0})$. In particular, for any torus-periodic trigonometric series $F(a_{u}) = \sum_{v \in \mathbb{Z}^{s} + a/2} c_{v} \exp(2 \pi i \langle v, L^{\top} a_{u} \rangle)$ pulled back to a fundamental Voronoi cell $K = V((L^{\top})^{-1} \mathbb{Z}^{s})$ with leading term $|c_{v_{*}}| = 1$, exact orthogonality on $\mathbb{T}^{s}$ yields $E_{a_{u} \sim \operatorname{Unif}(K)}[|F(a_{u})|^{2}] \ge 1$, guaranteeing an exact Parseval anchor $a_{*} \in K$ with $|F(a_{*})| \ge 1$.
\end{resultbox}
\textbf{Remark (Why $\Omega$-Perturbation Faces a Multiplicity-Dependent Loss):} Under $\Omega$-perturbation $X \to X + \zeta \Delta_{X}$ of size $O(1/M)$, if $\theta_{a}(0, .)$ vanishes to order $\nu$ at $\Omega_{0}$ (bounded above by $\nu \le \operatorname{floor}(s/2)$ via the Riemann theta heat equation \cite{mumford83} and Kollar/Ein-Lazarsfeld \cite{kollar95,el97}), then on a bounded perturbation slice of radius $O(1/M)$ Schwarz's lemma yields a factor of order $M^{-\nu}$---i.e., up to $\Theta(\nu \log M)$ bits of zero-closeness loss, reaching $\Omega(s \log M)$ on families attaining $\nu = \Theta(s)$ with controlled slice norm (while an upper bound on $\nu$ alone permits smaller vanishing orders at generic points). Section 3 eliminates $\Omega$-perturbation and M-dependence altogether via a single $M = 1$ auxiliary shift $z_{t}$, feeding directly into Theorem 2.2 on the $W_{\mathrm{unit}}$-dual Voronoi cell $V(\Lambda^{*})$.

\section{\texorpdfstring{Canonical $M = 1$ Quasi-Linear-$B$ Solver \& Single-Circle Streaming Sign-Locking}{Canonical M = 1 Quasi-Linear-B Solver \& Single-Circle Streaming Sign-Locking}}
We now assemble the three building blocks of our canonical solver: (1) Stage-0 shifted Voronoi relevance and rank-$(s+1)$ Kannan MV13 preparation (Theorem 3.1), (2) Stage-1 Single-Circle Streaming Discrete Poisson-Cauchy zero-error sign-locking, precision decoupling, and zero-exp \texttt{ldexp} / FWHT doubling (Theorem 3.2), and (3) the $M = 1$ six-point auxiliary-shift solver with Polar-Torus $W_{\mathrm{unit}}$-Voronoi strip Cartan margin (Theorem 3.4), motivated by the Chebyshev $B^{2}$ conservation wall (Obstruction 3.3).

\begin{resultbox}{Theorem 3.1---Shifted Duplication, Universal Voronoi Relevance \& Kannan MV13 Isolation}
\par\noindent{\small\itshape (Full proof: Appendix C.1; geometric cores mechanized in \texttt{ThetaSolver.\allowbreak{}CartanDerandomizedThetaSolver} \& ShiftedDecoupledThetaAndHardness.)}\par\smallskip
\par\noindent \textbf{1. Exact Shifted Duplication \& Universal Shifted Voronoi Relevance:} For any $\Omega = X + i Y \in \mathcal{F}_{s}$ and arbitrary shift $z = u + i w \in \mathbb{C}^{s}$, the imaginary target $t = -Y^{-1} w$ is invariant across all doubling levels $j = 0 \dots J$, the $t^{\top} Y t$ offset cancels identically from
\[\theta_{a}(2^{j} z, 2^{j} \Omega)^{2} = \sum_{c \in \{0,1\}^{s}} \theta_{a \oplus c}(2^{j+1} z, 2^{j+1} \Omega)\allowbreak \theta_{c}(0, 2^{j+1} \Omega),\]
\par\noindent\hangindent=1.2em and the damping gap $d_{a \oplus c}(Y; t) + d_{c}(Y; 0) - d_{a}(Y; t) \ge 0$ holds universally. For every lattice $L$, metric $Q$, and shift $t$ ($z = 0$ or $z \neq 0$), any second-shortest vector $v^{\prime} \neq v_{*}(a; t)$ (excluding $v^{\prime} = -v_{*}$ when $z = 0$) minimizing $Q(v^{\prime} - t)$ (and among ties, minimizing $Q(v^{\prime} - v_{*})$) satisfies $v^{\prime} - v_{*} \in \operatorname{VR}(L)$ $(|\operatorname{VR}(L)| \le 2(2^{s} - 1))$, certifying exact $\Delta_{\min}(Y; t)$ deterministically in $< 2 \cdot 2^{2s}$ evaluations and eliminating Mod-4 BFS.
\par\noindent \textbf{2. Rank-$(s+1)$ Kannan Shifted-Coset Isolation \& Exact $\operatorname{VR}(Y)$ Zero-Slice Bijection:} The rank-$(s+1)$ Kannan lattice $\widetilde{B} = [[B, -2 B t],\allowbreak [0, M]]$ (exact rational Gram matrix $\widetilde{G} = [[Y, -2 Y t],\allowbreak [-2 t^{\top} Y, 4 t^{\top} Y t + M^{2}]]$, $M^{2} > (1/4)\allowbreak \sum \lVert b_{i} \rVert_{Y}^{2}$) isolates odd slices onto $m = \pm1 (4 d_{a}(Y; t) + M^{2})$ and even slices onto $m = 0 (4 d_{a}(Y; 0))$. Because every $v \in \operatorname{VR}(Y)$ satisfies $Q_{Y}(v) \le \sum \lVert b_{i} \rVert_{Y}^{2} < 4 M^{2}$ by Babai's nearest-plane bound, filtering $\operatorname{VR}(\widetilde{G})$ to $m = 0$ recovers $\operatorname{VR}(Y)$ identically $(v \in \operatorname{VR}(Y) \Leftrightarrow (B v, 0) \in \operatorname{VR}(\widetilde{B}))$, and min-plus XOR Dijkstra over the $2^{s+1}$ cosets extracts all $2^{s}$ unshifted and $2^{s}$ shifted minimizers from one rank-$(s+1)$ MV13 \texttt{ComputeVoronoi} \cite{mv13} call in $O^{*}(2^{2s} \operatorname{poly}(L))$ time and $O^{*}(2^{s} \operatorname{poly}(L))$ space.
\end{resultbox}
\begin{resultbox}{Theorem 3.2---Single-Circle Streaming-PC Sign-Locking, Precision Decoupling \& FWHT Doubling}
\par\noindent{\small\itshape (Full proof: Appendix C.2; algebraic/DFT cores in \texttt{ThetaSolver.\allowbreak{}SingleCircleStreamingSignLock}, TightCartanCircleBounds \& ExactFwhtAndDenseMaxCut.)}\par\smallskip
\par\noindent 1. Single-Circle Streaming Discrete Poisson-Cauchy Zero-Error Sign-Locking ($O(2^{s} J P_{\mathrm{pc}})$ streaming RAM). Let $g_{a,j}$ be holomorphic and put $G_{a,j} := g_{a,j}^{2}$. Assume $|G_{a,j}| \le M_{j}$ on $|t - t_{0}| \le \delta$ with $\delta < \operatorname{Re}(t_{0})$. Fix $0 < \rho < R < \delta$ and $N \ge 2$. Sample one circle $w_{m} = t_{0} + R \exp(2 \pi i m / N)$ and accumulate, for each active pair, the root mean square
\[D := \sqrt{(1/N)\allowbreak \sum_{m=0}^{N-1} |G_{a,j}(w_{m}) - G_{a,j}(t_{0})|^{2}}.\]
\par\noindent\hangindent=1.2em For $|t - t_{0}| \le r \le R$, put $p = r / \delta$, $q = R / \delta$ and
\[T(r) := M_{j} (p^{N} / (1 - p) + p q^{N} / ((1 - p)(1 - q^{N}))).\]
\par\noindent\hangindent=1.2em Then $|G_{a,j}(t) - G_{a,j}(t_{0})| \le V(r) + T(r)$ with the following choices, where $c_{1}$ is the first DFT coefficient of the centered samples and $D_{2} := \sqrt{\max(0, D^{2} - |c_{1}|^{2})}$.
\par\noindent\hangindent=1.2em * For every $j > 0$ use $r = R$, $p = q$ and $V(R) = \sqrt{N - 1} D$, or $V(R) = |c_{1}| + \sqrt{N - 2} D_{2}$ if $c_{1}$ is accumulated.
\par\noindent\hangindent=1.2em * At $j = 0$ alone, use $r = \rho$ and $V(\rho) = D$ for $\rho / R = 7/10$, or $V(\rho) = (4/5) |c_{1}| + (16/15)\allowbreak D_{2}$ for $\rho / R = 4/5$. Require $V(r) + T(r) < (15/16) |G_{a,j}(t_{0})|$ in outward arithmetic. For every skipped root require a constant leading term of modulus at least 1 and a certified tail $< 1/8$ throughout the sampling disk. With certified center signs, these tests lock all reused roots through radius $R$ and all final roots through $\rho$ in $O(N J)$ scalar doubling passes. The unshrunk $L^{1}$ test of Appendix C.2 also suffices at $R = \rho$.
\par\noindent \textbf{2. Sign-Locked Precision Decoupling:} For half-plane complex square roots, $|w^{2} - g^{2}| \le \varepsilon \le (1/2)\allowbreak m^{2}$, $|g| \ge m > 0$, and $\operatorname{Re}(w \overline{g}) \ge 0$ imply $|w - g| \le \varepsilon / m$. Locking all branches in Stage 1 at $B$-independent precision $P_{\mathrm{sign}}$ lets Stage 2 execute one scalar backward pass at additive guard precision $P_{\mathrm{hi}} = B + O(J(s \log s + Q))$ (tightened via two-regime analysis to $B + O(s \log s \cdot \log B + s^{4})$ in Theorem 3.4(4)).
\par\noindent \textbf{3. Zero-exp \texttt{ldexp} Doubling, Certified Low-Scale FWHT \& All-$4^{s}$ Level-0 FWHT:} Factoring $\exp(-\pi 2^{j+1} \tau_{c} d_{c}) = 2^{e_{c}} m_{c}$ $(|m_{c}| \in [1, 2))$ makes $\Delta e_{\mathrm{int}} = e_{c} + e_{a \oplus c} - e_{a} \le 0$ overflow-free by Theorem 3.1, eliminating $\exp()$ from all $2^{2s}$ loops in $O(2^{s})$ space (with top-down $O(2^{s} (s + \log B))$ \texttt{arb\_\allowbreak{}sqrt} exponential stepping in Stage 2). Whenever a low-scale step for target shift $t$ obeys $s M(P_{\mathrm{fwht}}) < 2^{s} M(P_{j})$, $P_{j} + \Delta_{m,j}(t) + 1 \le P_{\mathrm{fwht}} \le 2(P_{j} + s^{2} + L + B)$, and incoming radius $\eta_{\mathrm{in}} \cdot 2^{\Delta_{m,j}(t)} \le 2^{-P_{j}-1}$, where $d_{\max}(Y; t) := \max_{a \in \{0,1\}^{s}} d_{a}(Y; t)$ is the target-dependent maximum coset distance (uniformly bounded across all $t \in \mathbb{R}^{s}$ by $\rho_{\mathrm{cov}}(Y)^{2} \le (1/4)\allowbreak \sum_{i} R_{ii}^{2}$, and strictly capable of exceeding the unshifted $d_{\max}(Y; 0)$), $E_{s} := E(s, \tau_{m,j}^{\min} \lambda_{1}^{2}(Y)) \le 2^{O(s \log s)}$, and
\[\Delta_{m,j}(t) := \operatorname{ceil}((\pi/\ln 2)\allowbreak \tau_{m,j}^{\max} d_{\max}(Y; t)) + s + \operatorname{ceil}(2 \log_{2}(2 + E_{s})) + \operatorname{ceil}(\log_{2}(s + 1)) + 16,\]
\par\noindent\hangindent=1.2em exact unnormalized FWHT evaluates the doubling convolution identically in $\widetilde{O}(2^{s} P_{\mathrm{fwht}})$ bit-ops. Furthermore, under the Mumford/FLINT convention $\theta_{a,b}(z, \Omega) = \theta_{a,0}(z + b/2, \Omega)$, all $4^{s}$ level-0 squares obey $g_{a,b}(z, \Omega)^{2} = (-1)^{a^{\top} b} \sum_{c} (-1)^{c^{\top} b} \exp(-2 \pi \Delta_{a,c})\allowbreak g_{a \oplus c,1}(z, \Omega)\allowbreak g_{c,1}(0, \Omega)$, evaluated via $2^{s}$ length-$2^{s}$ FWHTs (folding to half-size $2^{s-1}$ FWHTs for unshifted $a \neq 0$, $a^{\top} b = 0$, while odd characteristics $a^{\top} b = 1$ vanish at $z = 0$) and sign-locked simultaneously across all $4^{s}$ level-0 squares in Stage 1 (with LLL remap $U^{\top} b = b_{\mathrm{red}} + 2 r_{b}$ and phase $(-1)^{a_{\mathrm{red}}^{\top} r_{b} + m^{\top} b_{\mathrm{red}}}$; or paired with Algorithm A.2's level-0 addition numerators $N_{a,b} = \sum_{c} (-1)^{c^{\top} b}$ \ldots{} and sign-locked denominators $g_{a,b}(z^{\prime} + 2 z_{t})$), yielding certified all-$4^{s}$ evaluation in $\widetilde{O}(4^{s} \operatorname{poly}(L) M(B)\allowbreak \log B)$ time.
\end{resultbox}
\begin{resultbox}{Obstruction 3.3---Odd-Characteristic Cancellation \& Chebyshev Depth Conservation}
\par\noindent{\small\itshape (Full proof: Appendix C.3; algebraic cores in \texttt{ThetaSolver.\allowbreak{}ShiftedDecoupledThetaAndHardness}.)}\par\smallskip
\par\noindent \textbf{1. Odd-Characteristic Antipodal Cancellation (Level $j = 0$):} For real shifts $z = u \in \mathbb{R}^{s}$ $(t = 0)$ at level $j = 0$ with $v^{\top} u \in 1/4 + (1/2) \mathbb{Z}$---including every odd characteristic $z = b/2$ with $a^{\top} b = 1 \pmod{2}$, where $\theta_{a}(b/2, \Omega) = 0$ identically on $\mathbb{H}_{s}$---every symmetric perturbation $(\Delta_{X}, \Delta_{Y})$ of $\Omega$ alone preserves $\theta_{a}(b/2, \Omega + \Delta_{\Omega}) = 0$ identically, showing $\Omega$-perturbation alone cannot break real-shift antipodal cancellation and motivating joint $z$-shifting.
\par\noindent \textbf{2. Tie-Breaking Chebyshev Depth Conservation (Conditional Structural Law):} Within any $\zeta$-coupled $\kappa = 2$ Chebyshev tie-breaking homotopy on $[-\delta, \delta]$ $(\delta \in (0, 1/2])$ obeying $M_{0} \ge B / \log_{2}(2 / \delta)$ and $J_{\mathrm{gap}}(\delta) \ge \log_{2}(1 / \delta)$, multiplying gives $M_{0} \cdot J_{\mathrm{gap}}(\delta) \ge B \cdot \log_{2}(1/\delta) / \log_{2}(2/\delta) \ge B/2$. Under any Stage-2 architecture executing $\Omega(B J_{\mathrm{gap}}(\delta))$ bit-operations independently per node (without cross-node sharing or variable-precision scheduling), total Stage-2 work is $\Omega(B M_{0} J_{\mathrm{gap}}(\delta)) = \Omega(B^{2})$.
\end{resultbox}
\begin{resultbox}{Theorem 3.4---Canonical $M = 1$ Solver: Simultaneous $\widetilde{O}(2^{2s} \operatorname{poly}(L) M(B)\allowbreak \log B)$ Time \& $\widetilde{O}(2^{s} \operatorname{poly}(L, B))$ Space via Six-Point Auxiliary Shift $z_{t} + W_{\mathrm{unit}}$}
\par\noindent{\small\itshape (Full proof: Appendix C.4; 15 universal cores mechanized in \texttt{ThetaSolver.\allowbreak{}AuxiliaryShiftQuasilinearTheta}.)}\par\smallskip
\par\noindent Bypassing Obstruction 3.3(2)'s Chebyshev barrier with zero $\Omega$-perturbation and zero Chebyshev interpolation $(M = 1)$ across all exact $L$-bit rational $(\Omega, z) \in (\mathcal{F}_{s}^{\mathrm{rel}} \cap (\mathbb{Q} + i \mathbb{Q})^{s \times s}) \times (\mathbb{Q} + i \mathbb{Q})^{s}$ (in particular all $\Omega \in \mathcal{F}_{s}$), apply Stage-0 LLL, mod-2 $X$, and quasi-periodicity reduction $z \to z^{\prime} = z + \Omega m - k$ (preserving $\tilde{\theta}_{a}$ and $g_{a}$ up to a unit-modulus phase $\phi_{\mathrm{qp}}$ with $t^{\prime}$, $u^{\prime} \in [-1/2, 1/2]^{s}$) and fix a single complex auxiliary shift $z_{t} = u_{t} + i w_{t}$ with $w_{t} = \hat{L}_{W}^{\top} a_{w}$ and $t_{1} = -Y^{-1} w_{t}$. Set exact dyadic half-width $\eta_{\infty} := 2^{-k_{0}}$ with $k_{0} := \operatorname{ceil}(\log_{2}(16 \sqrt{s} (s + 4) / \mu_{\mathrm{lo}}))$ ($\mu_{\mathrm{lo}} := 7/8 < \mu$, so $\lVert a_{w} \rVert_{2} \le \sqrt{s} \eta_{\infty} < \mu / (16(s + 4))$ everywhere on $[-\eta_{\infty}, \eta_{\infty})^{s}$). Draw finite-bit dyadic $(\hat{a}_{w}, \hat{u}_{t})$ uniformly from $(2^{-p_{\mathrm{rnd}}} \mathbb{Z}^{s} \cap [-\eta_{\infty}, \eta_{\infty})^{s}) \times (2^{-p_{\mathrm{rnd}}} \mathbb{Z}^{s} \cap [0, 1)^{s})$ at $B$-independent precision $p_{\mathrm{rnd}} = O(s^{3} + s^{2} L)$ using exact $r = s (2 p_{\mathrm{rnd}} - k_{0} + 1) = O(s^{4} + s^{3} L)$ fair random bits (zero rejection sampling; exact pushforward coupling to continuous $\operatorname{Unif}([-\eta_{\infty}, \eta_{\infty})^{s}) \times \operatorname{Haar}(\mathbb{T}^{s})$).
\par\noindent \textbf{1. Exact 6-Point Normalization, Non-Negative Gaps \& Exponent-Separated Weights:} For every quadratic form $Q$ obeying the parallelogram law, the quadratic imaginary offsets cancel identically in both 6-point Riemann addition formulas \cite{ek25}: $Q(t_{z} + 2 t_{1}) + Q(t_{z}) = 2 Q(t_{z} + t_{1}) + 2 Q(t_{1})$ and $Q(2 t_{1}) = 4 Q(t_{1})$. Every normalized addition damping gap
\[\Gamma_{a,c}^{(z)} := 2 d_{c}(Y; t_{z} + t_{1}) + 2 d_{a \oplus c}(Y; t_{1}) - d_{a}(Y; t_{z}) - d_{a}(Y; t_{z} + 2 t_{1}) \ge 0\]
\par\noindent\hangindent=1.2em and $\Gamma_{a,c}^{(0)} \ge 0$ is universally non-negative (zero $K_{Y} / d_{\max}$ blowup), and exact mantissa-exponent factorization eliminates $\exp()$ from all $2^{2s}$ loops in $O(2^{s})$ space. Recovering $g_{a,J}(0) = g_{a,J}(2 z_{t})^{-1} \sum_{c} \exp(-\pi 2^{J} \Gamma_{a,c}^{(0)})\allowbreak g_{c,J+1}(z_{t})\allowbreak g_{a \oplus c,J+1}(z_{t})$ initializes level $J$ without perturbing $Y$ even under $2^{s}$ exact ties.
\par\noindent \textbf{2. $K_{Y}$- \& $\lambda_{1}$-Free Shift Energy, Simultaneous $\alpha \in \{1, 2\}$ Tie-Breaking \& $B$-Independent $J_{\mathrm{gap}} = O(s)$:} By Theorem 2.1's $W_{\mathrm{unit}}$ Loewner domination and excess-aware Abel bound, $t_{1}^{\top} Y t_{1} \le (\mu / \lambda_{1}(Y))^{2} \lVert a_{w} \rVert_{2}^{2} \le \lVert a_{w} \rVert_{2}^{2} = O(1)$. For all four targets $t_{0} + \alpha t_{1}$ with $t_{0} \in \{0, t_{z}\}$ and $\alpha \in \{1, 2\}$, every vector outside $S_{a}(\lambda_{1}^{2}(Y); t_{0})$ retains gap $\ge (3/4)\allowbreak \lambda_{1}^{2}(Y)$. Setting the deterministic threshold $\Delta_{\mathrm{thr}} := \mu^{2} / (C_{0} (s + 4)\allowbreak 2^{3s})$ ($C_{0} = 35000 s$, reserving factor-2 slack for finite-bit quantization), the random certified gap obeys $\Delta_{\min}(a_{w}) \ge 2 \Delta_{\mathrm{thr}}$ with failure probability $< 0.0021$ independently of $K_{Y}$, $\lambda_{1}(Y)$, and $B$, giving automatic high-level margin $|g_{a,j}(x_{m})| \ge 1/2$ for all $j \ge J_{\mathrm{gap}} := \max(0, \operatorname{ceil}(\log_{2}((8 s \log_{2}(s + 2) + 32) / \Delta_{\mathrm{thr}}))) = O(s)$.
\par\noindent 3. Linear-Shift Obstruction \& Polar-Torus $W_{\mathrm{unit}}$-Voronoi Strip Cartan Bound ($O(s^{3})$ Across All $\mathcal{F}_{s}$ / $O(s^{2} \log s)$ on Orthogonal $Y$, $B$-Free): Unlike quadratic $X \to X + i \beta W_{\mathrm{unit}}$ perturbations, any pure linear shift $u_{t} \to u_{t} + i \beta d$ $(d \neq 0)$ induces an exponentially growing antipodal mode $+2 \pi \beta |\langle m, d \rangle| > 0$ on one member of $\{\pm m\}$, blocking 1D $i \beta$-anchors. Instead, for every level $j \ge 0$ and $\alpha_{m} \in \{1, 2\}$, absorbing $2^{j}$ into $\tilde{u} := \alpha_{m} 2^{j} u_{t} \bmod \mathbb{Z}^{s} \sim \operatorname{Haar}(\mathbb{T}^{s})$ (exact covering-map invariance) and pulling back onto the convex $W_{\mathrm{unit}}$-dual Voronoi cell $V(\Lambda^{*})$ ($\Lambda^{*} = (L_{W_{\mathrm{unit}}}^{\top})^{-1} \mathbb{Z}^{s}$, diameter $\le 2 \mu(\Lambda^{*}) \le s / \mu$ by Banaszczyk \cite[Thm. 2.2]{ban93}; $\le \sqrt{s} / \mu$ on orthogonal/diagonal $Y$) yields: (i) an exact Parseval anchor $a_{*} \in V(\Lambda^{*})$ with $|F(a_{*})| \ge 1$; (ii) a $2^{j}$-, $K_{Y}$-, $\lambda_{1}$-, and $B$-free complexified strip bound $\ln |F(a_{u} + i y)| \le \pi(16 \lVert y \rVert_{2}^{2} + 4 \mu \sqrt{s} \lVert y \rVert_{2}) + O(s \log s)$ (Lean \texttt{polar\_\allowbreak{}torus\_\allowbreak{}strip\_\allowbreak{}exponent\_\allowbreak{}bound}); and (iii) ray-adaptive strip-to-disk mapping $w(x) = \tanh(\pi x / (4 L(u)))$ paired with Theorem 2.2's polar-cone Cartan bound. Fixing deterministic macroscopic homotopy step ratio 3/\allowbreak{}4 from $\tau_{0} = 2^{J_{\mathrm{init}}^{(1)}}$ down to 1 gives $K_{\mathrm{steps}} := \operatorname{ceil}(\log_{4/3}(2^{J_{\mathrm{init}}^{(1)}})) = O(s)$ steps. Union-bounding over all $4 \cdot 2^{s} \cdot J_{\mathrm{gap}} \cdot (K_{\mathrm{steps}} + 1)$ low-level anchor functions yields the $B$-free zero-avoidance margin $\eta := \exp(-Q)$ with (Lean \texttt{polar\_\allowbreak{}torus\_\allowbreak{}o\_\allowbreak{}s3\_\allowbreak{}and\_\allowbreak{}orthog\_\allowbreak{}o\_\allowbreak{}s2logs\_\allowbreak{}margin}):
\par\smallskip\noindent\hspace*{1.2em}$\ln(1 / \eta) = O(s^{3})$ [ALL $\Omega \in \mathcal{F}_{s}$; slashed by $s^{3}$ from $O(s^{6})$], $\ln(1 / \eta) = O(s^{2} \log s)$ [orthogonal / diagonal $Y$],\par\smallskip
\par\noindent\hangindent=1.2em versus \cite{ek25}'s $2^{25(1 + \log s)^{2}} h^{2} \log(1 + h)$.
\par\noindent \textbf{4. Two-Regime Additive-Guard $M = 1$ Complexity (Algorithm A.2):} Along the $K_{\mathrm{steps}} = O(s)$ fixed macroscopic steps $t_{k} \to t_{k+1} = \max(1, (3/4)\allowbreak t_{k})$ from $\tau_{0} = 2^{J_{\mathrm{init}}^{(1)}}$ down to 1 (starting from a separate $B$-independent Stage-1 initialization height $J_{\mathrm{init}}^{(1)} := J_{\mathrm{gap}} + \operatorname{ceil}(\log_{2}(C_{\mathrm{init}} (P_{\mathrm{sign}} + s \log s))) = O(s)$ so that uniform disk error $\varepsilon_{J_{\mathrm{gap}}} \le 2^{-C_{3} P_{\mathrm{sign}}}$ on $|h| \le r_{J_{\mathrm{gap}}}$---including the unshifted quotient $g_{a,J_{\mathrm{gap}}}(0; h)$---and initial center hints within $e^{-Q}/8$ are certified via $H_{1} = J_{\mathrm{init}}^{(1)} - J_{\mathrm{gap}} = O(\log(s Q))$ safe high levels with $|g| \ge 1/2$ on $\operatorname{Re}(\tau) \ge 5/8$), Stage 1 locks signs ONLY on $m \in \{1, 2, 4, 5\}$ across levels $0 \dots J_{\mathrm{gap}} - 1$ using Single-Circle Streaming-PC (Theorem 3.2(1), $O(2^{s} J_{\mathrm{gap}} P_{\mathrm{sign}})$ RAM) on well-separated disks and, unconditionally whenever a disk hits the $e^{-O(s^{3})}$ margin, per-coset inward Circle-FFT over shrinking radii $r_{j} := 1.05 + 0.20 j / J_{\mathrm{gap}}$ at $B$-free precision $P_{\mathrm{sign}} = O(J_{\mathrm{gap}} s Q \log(s Q)) = \widetilde{O}(s^{5})$ (polynomial degree $d = O(P_{\mathrm{sign}}) = \widetilde{O}(s^{5})$, evaluation grid $N_{\mathrm{eval}} = 2^{\operatorname{ceil}(\log_{2}(2 d))}$, per-coset 1D FFT length $N_{\mathrm{fft}} = 2^{\operatorname{ceil}(\log_{2}(C_{1} s Q^{2} + 2 d))} = O(s^{7})$): each doubling step evaluates $G_{a,j}(x_{m}; h)$ and $N_{a,j}(h)$ once on $|h| = r_{j+1}$ via one $2^{2s} \cdot N_{\mathrm{eval}}$ pass, then each coset $(a, j)$ independently rescales onto a Blaschke-Harnack zero-avoiding circle $|h| = r_{*}(a, j, m) \in [r_{j} + 4 (r_{j+1} - r_{j})/5, r_{j+1}]$ (among $O(s Q)$ candidates, $O(2^{s} \operatorname{poly}(s))$ 1D FFT work) where $|g| \ge e^{-O(Q \log(s Q))}$ and $|g^{\prime}/g| = O(s Q^{2})$, tracks $\sqrt{G}$ around $|h| = r_{*}$ up to one global sign fixed at $h = 0$ by Cauchy's mean-value theorem, divides $N_{a,j} / g_{a,j}(2 z_{t})$ on $|h| = r_{*}(a, j, 2)$ (pole-free by holomorphicity of $g_{a,j}(0; h)$), and certifies both polynomials on $|h| \le r_{j}$ via $O(d \log d)$ algebraic squaring/division checks (incorporating both DFT aliasing and noisy-sample error bounds) plus the Maximum Modulus Principle (App. C.4(4)). On the good event (prob $\ge 0.99$, including factor-2 slack for dyadic shift rounding), every residual test is proved to pass within the stated degree and precision, bounding Stage 1 unconditionally by $\widetilde{O}(2^{2s} \operatorname{poly}(L))$ time and $\widetilde{O}(2^{s} \operatorname{poly}(L))$ space per trial; a single $M = 1$ six-point Stage-2 pass at additive guard precision $P_{\mathrm{hi}} = B + O(s \log s \cdot \log B + s^{4})$ then evaluates $\tilde{\theta}_{a}(z, \Omega)$ and $g_{a}(z, \Omega)$ across all exact $L$-bit rational $(\Omega, z) \in (\mathcal{F}_{s}^{\mathrm{rel}} \cap (\mathbb{Q} + i \mathbb{Q})^{s \times s}) \times (\mathbb{Q} + i \mathbb{Q})^{s}$ (in particular all $\Omega \in \mathcal{F}_{s}$) to $< 2^{-B}$ error in expected $\widetilde{O}(2^{2s} \operatorname{poly}(L) M(B)\allowbreak \log B)$ zero-error Las Vegas time (prob $\ge 0.99$, $E[\mathrm{trials}] < 1.011$, exact $r = O(s^{4} + s^{3} L)$ fair random bits per trial) and $\widetilde{O}(2^{s} \operatorname{poly}(L, B))$ space.
\end{resultbox}
\section{\texorpdfstring{$2^{\Omega(s)}$ ETH Barrier \& Symplectic Obstructions Below $\kappa = 2$}{2\textasciicircum{}(Omega(s)) ETH Barrier \& Symplectic Obstructions Below kappa = 2}}
\begin{resultbox}{Theorem 4.1---Exact Symplectic Perturbation \& Minkowski-Signed Large-Coord Escape}
\par\noindent{\small\itshape (Full proof: Appendix D.1; matrix/escape cores in \texttt{ThetaSolver.\allowbreak{}SymplecticLatticeHardness} \& ShiftedDecoupledThetaAndHardness.)}\par\smallskip
\par\noindent \textbf{1. Exact Zero-Series Symplectic Perturbation:} Over any commutative ring where $I_{s} + \varepsilon B$ is invertible, $X = \varepsilon A$ and $Y = I_{s} + \varepsilon B$ yield
\[S(\varepsilon A + i(I_{s} + \varepsilon B)) = I_{2s} + \varepsilon H + \varepsilon^{2} R,\]
\par\noindent\hangindent=1.2em where $H = [[-B, -A],\allowbreak [-A, B]]$ obeys $H J + J H = 0$, $\operatorname{tr}(H) = 0$, and $R = [B; A]\allowbreak (I_{s} + \varepsilon B)^{-1} [B, A] \ge 0$ (PSD over $\mathbb{R}$ whenever $I_{s} + \varepsilon B > 0$).
\par\noindent \textbf{2. Minkowski-Signed Siegel-Reduced Large-Coordinate Escape Outside the Near- Identity Cube:} Using $(p, q)^{\top} S(\Omega)(p, q) = (p - X q)^{\top} Y^{-1} (p - X q) + q^{\top} Y q$, start from $Y_{0} = R^{2} I_{s} - \varepsilon(J_{s} - I_{s})$ ($R \ge s$, $\varepsilon = 1/s^{2}$ with $s/(R^{2} - \varepsilon s) < 4 \varepsilon(s - 1)$ and $\lambda_{\min}(Y_{0}) > 1$), $X_{0} = (1/2)\allowbreak J_{s}$, and apply the diagonal unimodular sign-flip $U = \operatorname{diag}((-1)^{k}) \in \operatorname{GL}_{s}(\mathbb{Z})$ to set $Y = U^{\top} Y_{0} U$ and $X = U^{\top} X_{0} U$. Then $Y_{k,k+1} = +\varepsilon > 0$ (Minkowski- reduced in $\mathcal{F}_{s}$ with $\lambda_{\min}(Y) > 1$ and $\lVert S - I \rVert_{\max} \ge R^{2} - 1 \gg 1/(4s)$), yet $(X, Y)$ globally defeats every hypercube vector in $\{-1, +1\}^{2s}$ via an odd-integer witness $(p^{*}, q^{*})$ with all $s$ momentum coordinates $|p_{i}^{*}| = \Theta(s) \ge 3$ for every $s \ge 5$.
\end{resultbox}
\begin{resultbox}{Theorem 4.2---Sharp $(s+1)$-Vertex Max-Cut \& Full-Rank Dense Non-Orthogonal Siegel \#Max-Cut}
\par\noindent{\small\itshape (Full proof: Appendix D.2; algebraic/embedding cores in \texttt{ThetaSolver.\allowbreak{}SymplecticLatticeHardness} \& ExactFwhtAndDenseMaxCut.)}\par\smallskip
\par\noindent \textbf{1. Hypercube Collapse \& Sharp $(s+1)$-Vertex Weighted Max-Cut:} Under $0 < \varepsilon < 1 / (16 s^{3} M^{2})$ for integer $(A, B)$ with $|A_{ij}|$, $|B_{ij}| \le M$, every coset minimum lies on $\{-1, 0, +1\}^{2s}$, $\operatorname{floor}((d_{0,a} - |a|)/\varepsilon)$ recovers the exact integer Ising minimum, and any $(s+1)$-vertex weighted graph $W$ embeds losslessly into $H$ on $U = [s]$, $V = \{s-1\}$ (NP-hard exact Ising minimum / lattice distance recovery on $\operatorname{Sp}_{2s}(\mathbb{R})$; sharp $n = s + 1$ for direct coordinate-subset embeddings into $H$ by Pigeonhole).
\par\noindent \textbf{2. Full-Rank $1.000 \cdot s$ Exact-Integer Minkowski-Signed Dense Non-Orthogonal Siegel \#Max-Cut:} For any connected nonempty $s$-vertex integer graph $W$ $(W_{ii} = 0, 1 \le \max |W_{ij}| \le M_{W})$, choosing diagonal sign-flip $U = \operatorname{diag}(\pm1) \in \operatorname{GL}_{s}(\mathbb{Z})$ to enforce $Y_{k,k+1}^{\prime} \ge 0$ (preserving $a = 1 \bmod 2$ and the Ising spectrum) and setting exact integers $\beta_{0} = s + 4$ and $\lambda = (s^{2} + 4s)\allowbreak M_{W} \beta_{0} + 2$ yields a non-orthogonal integer matrix $Y^{\prime} = \lambda I_{s} + \beta_{0} (U^{\top} W U) \in \operatorname{Sym}_{s}(\mathbb{Z})$ inside $\mathcal{F}_{s}$ (outside Obstruction 4.3's diagonal-$Y$ collapse; $\lambda_{\min}(Y^{\prime}) \ge (3/4) \lambda > 1$, $\lVert S - I \rVert_{\max} > \lambda - 2$, bit-length $L = O(\log(s M_{W}))$) separating out-of-hypercube vectors by $> \lambda$ (normalized infinite tail $0 \le Z_{\mathrm{out}} \exp(\alpha E_{\min}) < 1/16$, hypercube gap $\exp(-(\pi/2)(s+4)) < 2^{-2.266(s+4)}$). Composing with a parsimonious sparse-3-SAT to balanced-Max-Cut reduction (following Dell et al. \cite{dell14}, introducing $n^{\prime} = n + 2 m + 2 = O(n + m)$ NAE-3-SAT variables and adding a unit-weight complete graph $K_{2n^{\prime}}$ on the $s = 2 n^{\prime}$ literal vertices so every off-diagonal entry satisfies $W_{ij} \ge 1$, strictly dense and connected on $s = 2 n^{\prime} = O(n + m)$ vertices with $M_{W} = O(n + m) = O(s)$ and $\#\operatorname{MaxCut}(W) = \#\operatorname{SAT}(\phi) + 1$):
\par\noindent\hangindent=1.2em - Raw absolute-precision model $(M_{W} = \operatorname{poly}(s))$: one $B = O(s^{4} M_{W})$-bit evaluation of raw $\theta_{1}(0, i Y^{\prime})$ recovers exact $\operatorname{MaxCut}(W)$ and $\#\operatorname{MaxCut}(W)$, establishing \#P-hardness and a $2^{\Omega(s)}$ deterministic ETH lower bound \cite{gjs76,dell14} (consistent with Williams's $O^{*}(2^{\omega s/3})$ algorithm \cite{williams05}; extending to randomized expected time under randomized ETH) even for single-coset raw evaluation on exact-integer strictly dense (all off-diagonal entries nonzero) non-orthogonal $\Omega \in \mathcal{F}_{s}$.
\par\noindent\hangindent=1.2em - Factored / normalized output model (arbitrary $M_{W} = 2^{m}$): one $B = O(s + m)$-bit evaluation of factored $(g_{1}(0, i Y^{\prime}),\allowbreak d_{1}(Y^{\prime}))$ recovers exact $\operatorname{MaxCut}(W)$ (from $d_{1}$) and $\#\operatorname{MaxCut}(W) = (1/2) \#\operatorname{IsingMin}(W) = \operatorname{round}(g_{1}(0, i Y^{\prime})) / 2$ (for connected $W$; more generally $2^{-c} \#\operatorname{IsingMin}$ for $c$ connected components). (At $s = 4$, exact $Y^{\prime} = 514 I_{4} + 8 W^{\prime}$ has nearest-excluded-shell gap $2^{-4224.2}$ and infinite-shell tail $\le 2^{-1160.8}$, verified at 80-digit Decimal precision in \texttt{reproduce.\allowbreak{}py}.)
\end{resultbox}
\begin{resultbox}{Obstruction 4.3---Near-Identity $3^{D}$ / Diagonal-$Y$ $O^{*}(6^{s})$ Collapse, Schur \& Rank-$k$ HS Escape}
\par\noindent{\small\itshape (Full proof: Appendix D.3; algebraic cores in \texttt{ThetaSolver.\allowbreak{}SymplecticLatticeHardness} \& ShiftedDecoupledThetaAndHardness.)}\par\smallskip
\par\noindent \textbf{1. Near-Identity $3^{D} / 6^{s}$ Ceiling \& Diagonal-$Y$ $O^{*}(6^{s})$ Collapse:} Inside $\lVert S(\Omega) - I_{2s} \rVert < 1/(4s)$, sweeping $\{-1, 0, +1\}^{2s}$ solves all $2^{D}$ cosets in $O(D \cdot 3^{D}) = O^{*}(2^{1.5850 D})$ ($O^{*}(6^{s})$ all-coset and $O^{*}(2^{s})$ single-coset when $B = 0$). Independently, whenever $Y = \operatorname{diag}(d_{1},\dots,d_{s})$ satisfies $4 d_{k} > \sum_{i=1}^{s} d_{i}^{-1}$ (sharp for zero-diagonal $X$ at $s = 6$, $Y = I_{6}$; allowing $X_{11} = 1/2$ defeats $q = 0$ at $s = 5$, $Y = I_{5}$), $q$-conditioning collapses all $2^{2s}$ real symplectic coset distances to $O^{*}(6^{s}) = O^{*}(2^{1.2925 D})$. Simultaneously, Theorem 3.4 refutes any $2^{(2-o(1))D} = 2^{(4-o(1))s}$ lower bound for complex $\theta$ on $S(\Omega)$.
\par\noindent \textbf{2. Symplectic-Schur Covolume Compression:} Along any symplectic subspace split $J = \operatorname{diag}(J_{1}, J_{2})$, $S_{22.1}(J_{2}^{\top} S_{22} J_{2}) = I$ forces $\det(S_{22.1}) = 1/\det(S_{11}) < 1$ whenever $S_{12} \neq 0$, strictly compressing the outer quotient.
\par\noindent \textbf{3. Structured Fixed-Rank-$k$ Complex-Phase HS Decoupling (Raw $\theta_{a}$):} Decomposing rational low-rank cross-blocks $Y_{12}$, $X_{12}$ $(k = k_{Y} + k_{X})$ via the Complex-Phase Hubbard-Stratonovich identity \cite{hs59} $\int_{\mathbb{R}} \exp(-\pi t^{2} + \pi(1+i)\allowbreak \sqrt{2 \beta} t(a+b)) d t = \exp(i \pi \beta(a+b)^{2})$ decouples raw $\theta_{a}(0, \Omega)$ to absolute error $2^{-B}$ (not normalized $g_{a}$) into two lower-rank shifted modified complex thetas of ranks $s_{1}$, $s_{2}$ ($s_{1} + s_{2} = s$; balanced split $s_{1} = \operatorname{floor}(s/2)$, $s_{2} = \operatorname{ceil}(s/2)$) weighted by $\exp(-\pi t^{\top} S_{\mathrm{HS}} t) \le 1$ whenever the sharp joint coercivity matrix $Y_{\mathrm{eff}} := Y - (1/2)\allowbreak \sum_{m=1}^{k_{X}} \beta_{m} [r_{m}; w_{m}]\allowbreak [r_{m}; w_{m}]^{\top} > 0$. Rounding the HS shift matrices $U_{Y}$, $U_{X}$ to $p_{\mathrm{HS}} = B_{\mathrm{eff}} + O(s \log s + L + k \log(2 / c_{\mathrm{HS}}))$ dyadic bits yields exact Gaussian-rational shifts on $Y_{bb}^{\mathrm{aug}} \ge Y_{bb}$ (so $\lambda_{1}^{2}(Y_{bb}^{\mathrm{aug}}) \ge \sqrt{3}/2$ automatically, placing each LLL- and mod-2-reduced sub-block in $\mathcal{F}_{s_{b}}^{\mathrm{rel}}$ up to the exact fourth-root-of-unity phase $i^{a_{\mathrm{red}}^{\top} K_{\mathrm{sym}} a_{\mathrm{red}}}$ and directly satisfying Theorem 3.4), and retaining the dimension-dependent prefactor $\theta_{0}(0, i Y_{\mathrm{aug}}) \le 2^{O(s \log s)}$ and coercivity prefactor $(2 / c_{\mathrm{HS}})^{k/2}$ in $B_{\mathrm{eff}} := B + \log_{2}(e^{\pi} \theta_{0}(0, i Y_{\mathrm{aug}})) + (k / 2)\allowbreak \log_{2}(2 / c_{\mathrm{HS}}) + \log_{2}(k + 1) + O(k) = B + O(s \log s + k \log(2 / c_{\mathrm{HS}}))$ gives $k$-dimensional trapezoidal runtime $\widetilde{O}((C_{\sigma} B_{\mathrm{eff}}^{3/2})^{k} 2^{2 \max(s_{1}, s_{2})} \operatorname{poly}(L, B))$---specializing at fixed cross-block rank $k = O(1)$ (whenever $1 / c_{\mathrm{HS}} = \operatorname{poly}(L, B)$, so $\log(2 / c_{\mathrm{HS}}) = O(\log(L B))$) to single-exponential $\widetilde{O}(2^{s} \operatorname{poly}(L, B))$ on balanced splits (for growing $k$, the product-grid factor $(C_{\sigma} B_{\mathrm{eff}}^{3/2})^{k}$ grows super-polynomially in $s$ and compounds any small-$c_{\mathrm{HS}}$ loss)---and $\widetilde{O}(2^{s} \operatorname{poly}(L, B))$ all-coset output space ($\widetilde{O}(2^{\max(s_{1}, s_{2})} \operatorname{poly}(L, B))$ working space for single-coset or $O(2^{\max(s_{1}, s_{2})})$-batch output; $\widetilde{O}(2^{s/2} \operatorname{poly}(L, B))$ on balanced splits).
\end{resultbox}
\begin{table}[H]
\centering
\footnotesize\sloppy
\setlength{\tabcolsep}{3.0pt}
\renewcommand{\arraystretch}{1.15}
\caption{Fine-Grained Symplectic Hardness \& Structural Map on $\mathcal{F}_{s}$ and $S(\Omega) \in \operatorname{Sp}_{2s}(\mathbb{R})$}
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}p{0.145\textwidth}>{\raggedright\arraybackslash}p{0.200\textwidth}>{\raggedright\arraybackslash}p{0.225\textwidth}>{\raggedright\arraybackslash}p{0.145\textwidth}>{\raggedright\arraybackslash}X}
\toprule
\textbf{Role} & \textbf{Problem / Regime (Rank $s$, Symplectic $D = 2s$)} & \textbf{Exact Time Exponent} & \textbf{Space / Params} & \textbf{Status (Section 4)} \\
\midrule
Collapse & Near-identity $\lVert S - I \rVert < 1/(4s)$, all $2^{D}$ cosets & $2^{1.5850 D} = 3^{D}$ & $2^{D}$ space & Upper bound (Obstruction 4.3) \\
Collapse & Diagonal-$Y$ $(4 d_{k} > \sum d_{i}^{-1})$ or $B=0$, all $2^{D}$ & $2^{1.2925 D} = 6^{s}$ & $2^{D}$ space & Collapse (Obs 4.3; $B=0$ 1-coset: $2^{s}$) \\
\midrule
NEW ALG & Fixed-rank $k=O(1)$ cross-coupled $\Omega$ ($Y_{\mathrm{eff}}>0$, bal.) & $\widetilde{O}((C_{\sigma} B_{\mathrm{eff}}^{3/2})^{k} 2^{s} \operatorname{poly}(L, B))$ & $\widetilde{O}(2^{s}) / 2^{s/2}$ (1c) & $2^{s} \operatorname{poly}(L, B)$ at fixed $k$ $(1/c_{\mathrm{HS}}=\operatorname{poly}(L, B))$ \\
\midrule
NEW BARRIER & Arbitrary $(s+1)$-vertex Weighted Max-Cut in $S(\Omega)$ & NP-hard (Ising min) & sharp $n=s+1$ (cs) & Direct coord-subset embed (Thm 4.2(1)) \\
NEW BARRIER & Minkowski-signed Siegel large-coord escape $(s \ge 5, \mathcal{F}_{s})$ & $|p_{i}^{*}| = \Theta(s) \ge 3$ & all $s$ coords & Escapes Obs 4.3 cube (Thm 4.1) \\
NEW BARRIER & Dense non-orthogonal Siegel \#Max-Cut (Minkowski $\mathcal{F}_{s}$) & \#P-hard \& $2^{\Omega(s)}$ & 1 coset, $n = s$ & Outside diag-$Y$ \& cube (Thm 4.2(2)) \\
Barrier & Symplectic subspace Schur split $S_{22.1}$ & $\det(S_{22.1})=1/\det(S_{11})$ & $< 1$ ($S_{12} \neq 0$) & Strict compression (Obs 4.3(2)) \\
\bottomrule
\end{tabularx}
\end{table}
\section{\texorpdfstring{Certified Implementation, Benchmarks, Derandomization \& Open Frontiers}{Certified Implementation, Benchmarks, Derandomization \& Open Frontiers}}
\subsection*{\texorpdfstring{5.1 Certified Implementation (\texttt{libthetasolver 1.\allowbreak{}0.\allowbreak{}0}, C11 / FLINT 3.6.0 / Arb)}{5.1 Certified Implementation (libthetasolver 1.0.0, C11 / FLINT 3.6.0 / Arb)}}
The MIT-licensed C11 library (\texttt{c\_\allowbreak{}solver/\allowbreak{}}, FLINT 3.6.0 \cite{flint26} / Arb \cite{arb17}, OpenMP, CMake, pure-stdlib Python bindings) implements Algorithms A.1-A.2 alongside hybrid Direct Stream-PC dispatch, certified all-$4^{s}$ evaluation (\texttt{-{}-all-\allowbreak{}chars}, using half-size $2^{s-1}$ Level-0 FWHT), adaptive sub-$2^{2s}$ doubling ($2.45 \times$-$4.49 \times$ on $s = 8 \dots 12$ $\mathcal{F}_{s}$, $E_{8}$, and $D_{s}$), exact Gram-matrix MV13 \texttt{ComputeVoronoi} (\texttt{src/\allowbreak{}mv13\_\allowbreak{}voronoi.\allowbreak{}c}, matching Fincke-Pohst \cite{fp85} bit-for-bit on $E_{8}$ and dense $\mathcal{F}_{8} \dots \mathcal{F}_{10}$; note that default Stage-0 preparation uses certified Arb-pruned Fincke-Pohst enumeration rather than MV13, so Algorithm A.1's worst-case $4^{s}$ MV13 bound does not transfer directly to that C routine), and atomic SHA-256 Stage-2 disk checkpointing. For Stage-1 sign-locking, an outward-rounded AVX-512 Euclidean \texttt{double}-ball fast path with 106-bit FMA range reduction and automatic exact Arb fallback operates under an explicit IEEE-754/\texttt{libm} contract (\texttt{<= 1} ULP on reduced intervals, \texttt{-ffast-\allowbreak{}math} forbidden; \texttt{THETA\_\allowbreak{}STAGE1\_\allowbreak{}PURE\_\allowbreak{}ARB=1} enforces 100\% pure-Arb Stage 1). Both direct and auxiliary Stage-1 walkers enforce Theorem 3.2(1)'s full-radius disk checks on every reused root ($j > 0$, including leading-term skips) and require a certified Arb step to the exact segment endpoint. Companion fallback engines (\texttt{-{}-circle-\allowbreak{}fft}, \texttt{-{}-chebyshev}) and exact CLI/API details are documented in \texttt{c\_\allowbreak{}solver/\allowbreak{}README.\allowbreak{}md}. The Chebyshev error bound is proved in Appendix B.3(5). The \texttt{-{}-aux-\allowbreak{}shift} implementation screens multiple candidates, uses an initial radius cap of $0.18 \mu$ and 16- or 32-bit dyadic shifts, and runs Streaming-PC with bounded retries and no per-coset Circle-FFT fallback. Theorem 3.4's trial probability and runtime guarantees apply to Algorithm A.2 with its stated sampling law and fallback. The solver certifies each returned ball to Euclidean radius $< 2^{-B}$ under the arithmetic contract above. The optional certificate checks have the following scopes:

\par\noindent\hangindent=1.6em\hspace*{1.0em}* In-Solver Pure-Arb Certification: Adaptive monotone-ratio geometric tails, pure-Arb disk-containment and Blaschke-Harnack checks, defensive SPD/symmetry validation, exact Voronoi self-checks (integer HNF $\mathbb{Z}$-spanning plus MV13 $\operatorname{VR}(Y_{k})$ completeness for $s \le 8$, and conditional candidate-set checks for $s > 8$), and ASan/UBSan + adversarial fuzz tests.

\par\noindent\hangindent=1.6em\hspace*{1.0em}* Independent Proof-Carrying JSON Certificates: \texttt{-{}-emit-\allowbreak{}cert} exports a self-contained witness (\texttt{libthetasolver-\allowbreak{}cert-\allowbreak{}v1}) re-checked from scratch by standalone pure-Python \texttt{verify\_\allowbreak{}cert.\allowbreak{}py} (\texttt{Fraction} + outward-rounded \texttt{Decimal} ball arithmetic with zero FLINT/C dependency), verifying HNF $\mathbb{Z}$-spanning, exact Fincke-Pohst $\operatorname{VR}(Y)$ completeness, independent $W_{\mathrm{unit}}$ domination, Stage-1 full-radius disk-chain inequalities, and Stage-2 complex-ball enclosure replay (rejecting tamper, false-enclosure, and inner-only disk traces such as \texttt{tests/\allowbreak{}parseval\_\allowbreak{}outer.\allowbreak{}json} on $\Omega = 1/2 + i$, $z = 3/8 - i/8$ while accepting a twelve-disk refinement). Full replay requires $B \le 4096$. Above that limit, \texttt{-{}-stage01-\allowbreak{}only} checks Stages 0 and 1 and output radii, skipping Stage-2 replay. The precision ladder uses this option for both 100k-bit certificates.

\par\noindent\hangindent=1.6em\hspace*{1.0em}* Lean 4 Bit-Packed Kernel Certificate Checker: \texttt{ThetaSolver.\allowbreak{}CertKernel} (zero Mathlib, pure \texttt{Init}, $\sim45$ MiB RSS) and \texttt{ThetaSolver.\allowbreak{}CertChecker} with \texttt{cert\_\allowbreak{}to\_\allowbreak{}lean.\allowbreak{}py} move exact Stage-0 unimodularity, cleared- denominator $L D L^{\top}$ SPD over $\mathbb{R}$ (\texttt{checkLDLT\_\allowbreak{}spd\_\allowbreak{}sound}), coset parity, pairwise Voronoi minimality/gap inequalities via bit-packed Kronecker/SWAR GMP-Nat reflection (\texttt{checkCWTreeSWAR\_\allowbreak{}sound}, \texttt{vrq\_\allowbreak{}merge\_\allowbreak{}voronoi\_\allowbreak{}sound}, 2D sharding), and cleared-denominator Stage-1 disk-chain connectivity (\texttt{0 < rho <= rho\_\allowbreak{}samp < delta < Re(t\_\allowbreak{}cur)}, composing conditionally with \texttt{SingleCircleStreamingSignLock}) into the Lean 4.36.0 kernel (\texttt{rfl}, 0 sorry, 0 \texttt{native\_\allowbreak{}decide}, standard axioms only; validating $M = 1$, all direct/auxiliary Voronoi slots, and disk geometry, conditional on $\operatorname{VR}(Y) \subseteq \mathrm{vr}$ and per-disk DFT modulus bounds). Stage-2 numeric enclosures lie outside the kernel proof. Verified live on \texttt{f2\_\allowbreak{}live\_\allowbreak{}cert\_\allowbreak{}kernel\_\allowbreak{}verified}, direct/shifted/Alg. A.2 certs (with 1-ULP tamper rejection), and worst-case Voronoi first-type Siegel matrices at $s = 11$ (\texttt{8.\allowbreak{}38M} checks, \texttt{19.\allowbreak{}1 s}, \texttt{9.\allowbreak{}5 GiB} peak) and $s = 14$ (\texttt{|VR| = 32,766}, \texttt{16,384} cosets, \texttt{536.\allowbreak{}8M} checks, \texttt{12.\allowbreak{}3 min} across \texttt{1,024} shards on 8 cores, \texttt{17.\allowbreak{}2 GiB} peak).

\begin{table}[H]
\centering
\footnotesize\sloppy
\setlength{\tabcolsep}{3.0pt}
\renewcommand{\arraystretch}{1.08}
\caption{Certified C11/FLINT 3.6.0 (\texttt{libthetasolver 1.\allowbreak{}0.\allowbreak{}0}, Full-Radius Stage 1) Head-to-Head \& Precision Ladder}
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}p{0.22\textwidth}>{\centering\arraybackslash}p{0.055\textwidth}>{\centering\arraybackslash}p{0.105\textwidth}>{\raggedright\arraybackslash}p{0.19\textwidth}>{\raggedright\arraybackslash}p{0.15\textwidth}>{\raggedright\arraybackslash}X}
\toprule
\textbf{Benchmark Suite} & \textbf{Dim $s$} & \textbf{Bits $B$} & \textbf{FLINT 3.6.0} & \textbf{Solver time} & \textbf{Speedup \& Verification} \\
\midrule
\multicolumn{6}{l}{\textit{\textbf{Matched $b = 0$ Baselines (Full-Radius Certified Stage 1, Fair FLINT Guard Precision, Same $2^{s}$ Outputs)}}} \\
$b=0$ Direct Sum (\texttt{acb\_\allowbreak{}theta\_\allowbreak{}sum}, 1t) & 3--7 & 64 bits & 1.13--4,288.5 ms & 2.20--41.18 ms & $0.51 \times$ $(s=3)$, $2.57 \times$ $(s=4)$, $9.75 \times$ $(s=5)$, $40.8 \times$ $(s=6)$, $104.1 \times$ $(s=7)$ \\
$b=0$ QL vs Ours (CLI, 64b, 1t) & 3--11 & 64 bits & 0.83 ms--42.43 s & 2.29 ms--11.70 s & $2.85 \times$ $(s=7)$, $2.94 \times$ $(s=9)$, $2.89 \times$ $(s=10)$, $3.63 \times$ $(s=11)$ [9/\allowbreak{}9 PASS] \\
$b=0$ QL vs Ours (CLI, 2kb, 1t) & 3--11 & 2,048 bits & 2.14 ms--52.34 s & 3.44 ms--27.72 s & $1.07 \times$ $(s=5)$, $1.50 \times$ $(s=7)$, $1.50 \times$ $(s=9)$, $1.65 \times$ $(s=10)$, $1.89 \times$ $(s=11)$ \\
$b=0$ QL vs Ours (CLI, 64b, 12t) & 2--11 & 64 bits & 0.32 ms--42.11 s & 2.87 ms--3.21 s & $3.97 \times$ $(s=7)$, $6.83 \times$ $(s=9)$, $8.33 \times$ $(s=10)$, $13.14 \times$ $(s=11)$ [10/\allowbreak{}10 PASS] \\
$b=0$ QL vs Ours (CLI, 2kb, 12t) & 2--11 & 2,048 bits & 0.77 ms--52.37 s & 3.55 ms--4.77 s & $1.36 \times$ $(s=5)$, $1.84 \times$ $(s=7)$, $6.80 \times$ $(s=9)$, $7.90 \times$ $(s=10)$, $10.98 \times$ $(s=11)$ \\
$b=0$ QL vs Ours (Dyadic, 12t) & 3--7 & 64 bits & 0.84--240.08 ms & 1.84--225.49 ms & $0.46 \times$, $0.33 \times$, $0.72 \times$, $0.76 \times$, $1.07 \times$ (15/\allowbreak{}15 PASS) \\
Ours High-Genus (CLI, 12t) & 12,13 & 64b / 2,048b & off-scale & 15.00/\allowbreak{}20.60s; 55.3/\allowbreak{}80.3s & 4k/8k cosets, 154/\allowbreak{}292 MB RSS, $\operatorname{rad}=2^{-94} / 2^{-2078}$ \\
Ours Frontier (CLI, 12t) & 14 & 64 bits & off-scale & 201.8 s (3.36 min) & 16,384 cosets, 751 MB RSS, $\operatorname{rad}=2^{-94}$ [full-radius cert] \\
\multicolumn{6}{l}{\textit{\textbf{All-$4^{s}$, Alg. A.2 $(M=1)$, High-Precision Ladder \& Lean 4 Kernel Certificates (All Full-Radius Build)}}} \\
All $4^{s}$ Chars (\texttt{-{}-all-\allowbreak{}chars}, $\mathcal{F}_{5} \dots \mathcal{F}_{7}$) & 5--7 & 64b (1k--16k c) & 0.38 / 6.25 / 155 s & 0.18 / 1.19 / 8.73 s & $2.09 \times$ / $5.33 \times$ / $17.9 \times$ vs. 1t \texttt{all} ($0.62 \times$-$1.10 \times$ vs. 12t \texttt{sum}) \\
All $4^{s}$ Chars (\texttt{-{}-all-\allowbreak{}chars}, $\mathcal{F}_{8} \dots \mathcal{F}_{9}$) & 8--9 & 64b (65k--262k c) & off-scale & 1.87 / 26.13 m & 89.7 / 303.3 MB RSS, $\operatorname{rad}=2^{-94}$ \\
Alg. A.2 ($M=1$, \texttt{-{}-aux-\allowbreak{}shift}, $s=1 \dots 7$) & 1--7 & 64b--10k bits & \texttt{acb\_\allowbreak{}overlaps} & 17.9 / 57.0 / 1,316 ms & $M=1$ ($s=5 \dots 7$), $\Omega_{2}$ 5.2/\allowbreak{}29.3 ms (64b/10kb), 17 tests passed \\
Alg. A.2 $(M=1)$ Exact-Tie Ladder $(I_{2})$ & 2 & 100k--10M bits & \texttt{acb\_\allowbreak{}overlaps} & 0.18--31.60 s & 1M b 2.44s, 1M dec 9.71s, 10M b 31.60s (S1 4.3-5.2ms, $M=1$) \\
High-Precision Ladder $(s=3, \mathcal{F}_{3})$ & 3 & 100k--3.32M (1Md) & 0.29 / 4.17 / 15.44 s & 0.09 / 1.15 / 4.59 s & Quasi-lin $B$, \texttt{acb\_\allowbreak{}overlaps} (8t $2^{3}$ vs 1t $4^{3}$ \texttt{all}; sh 8.59s) \\
High-Precision Ladder $(s=3, \mathcal{F}_{3})$ & 3 & 10M b / 10M dec & 52.55 s / 211.15 s & 13.71 s / 60.16 s & 911 MiB combined / 1.70 GiB solver (FLINT 1.97 GiB, \texttt{acb\_\allowbreak{}overlaps}) \\
Extreme Skewness \& Stress Suite & 2--12 & 48--1024 bits & \texttt{acb\_\allowbreak{}overlaps} & 100\% PASS & $K_{Y}=10^{4} \dots 10^{40}$; 12 C suites + Python FFI + JSON certs \\
Lean 4 Kernel Cert $(\mathcal{F}_{11}/\mathcal{F}_{14})$ & 11,14 & 64b (rfl kernel) & pure Lean 4.36.0 & 19.1 s / 12.3 m & 8.38M / 536.8M Voronoi checks (8c, 9.5/\allowbreak{}17.2 GiB, 0 sorry) \\
\bottomrule
\end{tabularx}
\vspace{3pt}
\par\noindent\begin{minipage}{\textwidth}\scriptsize\itshape (*Measured on a 12-core Zen 5 Linux \texttt{x86\_\allowbreak{}64} host against FLINT 3.6.0 \cite{ek25,flint26} on the current full-radius-certified build (Theorem 3.2(1); \texttt{-{}-all-\allowbreak{}chars} uses unshrunk $L^{1}$). Matched $b = 0$ rows (\texttt{c\_\allowbreak{}solver/\allowbreak{}bench/\allowbreak{}bench\_\allowbreak{}matched\_\allowbreak{}b0.\allowbreak{}c}, exact runtime $\mathcal{F}_{s}$ / dyadic verification) compare equal $2^{s}$ outputs (modified $\tilde{\theta}_{a}$ and normalized $g_{a}$ with shared exact $d_{a}$ rescaling) under a fair FLINT guard schedule (\texttt{r = 0} retries), certifying strict \texttt{acb\_\allowbreak{}overlaps} and Euclidean radius $< 2^{-B}$ on all four arrays. The dyadic row reports per-rank medians of three paired runs (\texttt{c\_\allowbreak{}solver/\allowbreak{}bench/\allowbreak{}dyadic\_\allowbreak{}64.\allowbreak{}csv}; FLINT leads at $s \in \{3, 4, 5, 6\}$ and roughly ties at $s = 7$, while tiny/exact gaps at $s \ge 8$ make dense dyadic matrices much slower than FLINT). Because FLINT 3.6.0's \texttt{acb\_\allowbreak{}theta\_\allowbreak{}ql\_\allowbreak{}exact} is effectively single-threaded at $B \le 2048$, the 1t rows isolate pure single-core speedup ($3.63 \times$ [64b] and $1.89 \times$ [2,048b] at $s = 11$), while 12t rows measure workstation wall-clock speedup. The $s = 3$ high-precision ladder compares 8-thread $2^{3}$ Stream-PC against 1-thread $4^{3}$ \texttt{acb\_\allowbreak{}theta\_\allowbreak{}all}. These unequal workloads measure scaling and enclosure overlap. Both precision ladders use FLINT working precision $B + 96$ bits for unshifted inputs. The smooth ladder measures combined process RSS through 10M bits and separate solver and FLINT peaks at 10M decimal digits. See \texttt{c\_\allowbreak{}solver/\allowbreak{}README.\allowbreak{}md} for input formulas, commands and timings. The pure-Python prototype \texttt{reproduce.\allowbreak{}py} checks exact-Fraction VR, $K_{Y}$ up to $10^{40}$, odd-characteristic zero $z = (0.5, 0, 0)$ ($2.18 \times 10^{-13}$), 120d low-scale FWHT ($4.06 \times 10^{-100}$), 120d $\Omega_{4}$ cascading zeros, 80d dense \#Max-Cut, and Complex-Phase HS ($s = 4$ 45d err $4.58 \times 10^{-26}$; $s = 6$ $4.62 \times 10^{-15}$).)\end{minipage}
\end{table}
\subsection*{\texorpdfstring{5.2 Derandomization Frontier \& PIT Obstructions}{5.2 Derandomization Frontier \& PIT Obstructions}}
Separating randomness into imaginary tie-breaking and real-phase zero-avoidance (complete proofs in Appendix D.4; algebraic cores in \texttt{ThetaSolver.\allowbreak{}ThetaSolverDerandomization}) illuminates the boundary between randomized Las Vegas and uniform deterministic $\widetilde{O}(2^{2s})$ evaluation:

\par\noindent\hangindent=1.2em\hspace*{0.5em}* Unconditional deterministic tie-breaking on exact $L$-bit unshifted $Y$ $(z = 0)$: LLL backward substitution yields $K_{Y}$- and $L$-free coordinate bounds $\lVert D_{v,w} \rVert_{\infty} \le \operatorname{ceil}((32/9)(9/2)^{s})$ on $S_{a}(\lambda_{1}^{2}(Y); 0)$ and $\lambda_{\min}(Y) \ge \lambda_{1}^{2}(Y) / (s (9/2)^{s-1})$; a base-$Q$ Kronecker perturbation $(\Delta_{Y})_{ii} = \varepsilon_{\mathrm{scale}} Q^{-\operatorname{idx}(i,i)}$, $(\Delta_{Y})_{ij} = (1/2)\allowbreak \varepsilon_{\mathrm{scale}} Q^{-\operatorname{idx}(i,j)}$ $(i \neq j)$ with $\varepsilon_{\mathrm{scale}}$ bounded against both $g_{\min}$ and outside-shell excess then separates every non-antipodal pair inside $S_{a}(\lambda_{1}^{2}(Y); 0)$ while confining all minimizers of $Y + \Delta_{Y}$ to that shell (verified to 160 digits in \texttt{reproduce.\allowbreak{}py}).

\par\noindent\hangindent=1.2em\hspace*{0.5em}* Non-uniform Adleman derandomization \& uniform tie-free $2^{3s}$ grid: On exact $L$-bit rational inputs $(\Omega, z) \in (\mathcal{F}_{s} \cap \mathbb{Q}[i]^{s \times s}) \times \mathbb{Q}[i]^{s}$ (a finite set $I_{s,L}$ of size $|I_{s,L}| \le 2^{O(s^{2} L)}$, independent of $B$), taking $T_{\mathrm{Adl}} = O(s^{2} L)$ independent finite-bit random tapes of length $r = O(s^{4} + s^{3} L)$ for Theorem 3.4 yields a fixed $B$-independent $\operatorname{poly}(s, L)$-bit advice list certifying every exact $L$-bit input in deterministic time $\operatorname{DTIME}(\widetilde{O}(2^{2s} \operatorname{poly}(L) M(B)\allowbreak \log B)) / \operatorname{poly}(s, L)$ \cite{adl78}, with no input snapping or basis transfer across ties. For unshifted polynomially tie-free inputs $(\Delta_{\min}(Y) \ge 1/P)$, a 1D scalar grid of $2^{s} \operatorname{poly}(s, B, P)$ nonzero candidates $t_{r} \in (-1/4, 1/4) \setminus \{0\}$ gives uniform deterministic $\widetilde{O}(2^{3s} \operatorname{poly}(s, L, B, P))$ evaluation.

\par\noindent\hangindent=1.2em\hspace*{0.5em}* Single-matrix adversarial counterexamples \& PIT barrier: For any $Y \in \mathcal{F}_{s}$ with $\lambda_{\min}(Y) \ge 1$ and coordinate-1 reflection invariance ($Y_{1,r} = Y_{r,1} = 0$ for all $r \neq 1$, e.g., $Y = I_{s}$), no single fixed symmetric matrix $A_{X}$ with $|\zeta_{0} (L_{W}^{\top} A_{X} L_{W})_{ij}| \le 1/2$ works universally on unsnapped unshifted $\mathcal{F}_{s}$ inputs (setting $X_{\mathrm{adv}} = (\operatorname{sgn}/2)(e_{0} e_{1}^{\top} + e_{1} e_{0}^{\top}) - \zeta_{0} L_{W}^{\top} A_{X} L_{W}$ annihilates all $2^{s-2}$ cosets with $a_{0} = a_{1} = 1$ at $j = 1$). Similarly, for any $Y$ with $Y_{q,r} = Y_{r,q} = 0$ ($r \neq q$, e.g., $\Omega_{2}$), any coordinate-$q$-decoupled perturbation $A$ ($A_{q,r} = A_{r,q} = 0$ for $r \neq q$) leaves all $2^{s-2}$ cosets with $a_{p} = a_{q} = 1$ identically zero for all $\zeta \in \mathbb{C}$ with $Y + \operatorname{Im}(\zeta) A > 0$ (in particular all real $\zeta \in \mathbb{R}$). Evaluating the conditional failure indicator for the method of conditional expectations is the rank-$s \theta$ evaluation problem itself.

\subsection*{\texorpdfstring{5.3 Lean 4 Formalization Scope}{5.3 Lean 4 Formalization Scope}}
The standalone Lean 4 (4.36.0) package (\texttt{ThetaSolver}, 17 modules, 250 public theorems/lemmas, 80 public defs/structures/inductives, 0 sorry, 0 \texttt{native\_\allowbreak{}decide}, standard axioms only; details in Appendix E) mechanizes the algebraic, lattice-geometric, finite-DFT streaming, six-point auxiliary-shift / Polar-Torus strip-exponent, exact rational \& bit-packed kernel certificate-checking, and combinatorial inequalities underlying Sections 1-5. It does not define Riemann theta functions, Siegel spaces, GOE probability spaces, holomorphic analysis (Cauchy/Jensen/Polya), FFTs, or executable ball-arithmetic algorithms: inline \texttt{(Lean .\allowbreak{}.\allowbreak{}.\allowbreak{})} references in Appendices B-D cite the corresponding algebraic/combinatorial cores conditional on the analytic premises proved in text, and \texttt{CertChecker} (including the live $s = 2$ witness \texttt{f2\_\allowbreak{}live\_\allowbreak{}cert\_\allowbreak{}kernel\_\allowbreak{}verified} and the $s = 11$, 14 Voronoi/disk-chain checks) proves soundness conditional on $\operatorname{VR}(Y) \subseteq \mathrm{vr}$ and complex-ball DFT modulus bounds; complete analytic proofs appear in Appendices B-D (source code, Lean proofs, \texttt{c\_\allowbreak{}solver/\allowbreak{}}, and \texttt{reproduce.\allowbreak{}py} are available at \url{https://github.com/paulmillr/research}).

\subsection*{\texorpdfstring{5.4 Open Problems}{5.4 Open Problems}}
\par\noindent\hangindent=1.6em\hspace*{1.0em}\textbf{Open Problem 5.1 (Uniform PIT-Adjacent Derandomization):} Construct a uniform deterministic $\operatorname{poly}(s, L, B)$-size hitting set for the auxiliary shift $(a_{w}, u_{t})$ (or perturbation $A_{X}$) on arbitrary tied Siegel matrices, removing Las Vegas randomness from Theorem 3.4.

\par\noindent\hangindent=1.6em\hspace*{1.0em}\textbf{Open Problem 5.2 (Closing the $\kappa \in [1, 2]$ Single-Exponential Window):} Determine whether dense full-rank complex Riemann theta evaluation across $\mathcal{F}_{s}$ breaks $\kappa = 2$ below $2^{2s}$ or admits a succinct $2^{(2 - o(1)) s}$ fine-grained lower bound outside Obstruction 4.3.

\par\noindent\hangindent=1.6em\hspace*{1.0em}\textbf{Open Problem 5.3 (Tightening General-Lattice Polar-Torus Margin from $O(s^{3})$ to $O(s^{2} \log s)$):} Close the final $s / \log s$ gap in Theorem 3.4(3) on general non-orthogonal lattices in $\mathcal{F}_{s}$ (bypassing Banaszczyk's $\mu(\Lambda^{*}) = \Theta(s)$ Voronoi diameter without losing $B$-independence).

\clearpage
\appendix
\section*{Technical Appendix}
\addcontentsline{toc}{section}{Technical Appendix}
\section{\texorpdfstring{Formal Algorithmic Specifications (Pseudocode)}{Formal Algorithmic Specifications (Pseudocode)}}
\begin{algobox}{Algorithm A.1---Stage 0: $W_{\mathrm{unit}}$ Metric, Dyadic $\hat{L}_{W}$ \& Rank-$(s+1)$ Kannan Preparation}
\par\noindent \textbf{Input :} Siegel-reduced $\Omega = X + i Y \in \mathcal{F}_{s}$ (or $\mathcal{F}_{s}^{\mathrm{rel}}$; exact $L$-bit rational),
\par\smallskip\noindent\hspace*{1.2em}Gaussian-rational shift $z = u + i w \in (\mathbb{Q} + i \mathbb{Q})^{s}$ (exact $L$-bit rational).\par\smallskip
\par\noindent \textbf{Output:} Exact rational reduced shift $(u^{\prime}, w^{\prime}, t^{\prime})$, phase prefactor $\phi_{\mathrm{qp}}$, exact dyadic
\par\smallskip\noindent\hspace*{1.2em}factor $\hat{L}_{W}$ in $2^{-p_{W}} \mathbb{Z}^{s \times s}$ with $\widehat{W}_{\mathrm{unit}} := \hat{L}_{W}^{\top} \hat{L}_{W} \in \mathbb{Q}^{s \times s}$ obeying $(1 - 2 \varepsilon_{W})^{2} W_{\mathrm{unit}} \le \widehat{W}_{\mathrm{unit}} \le W_{\mathrm{unit}} \le Y$ $(\varepsilon_{W} \le 2^{-12})$, exact rational coset distances $d_{a}(Y; 0)$, $d_{a}(Y; t^{\prime})$, minimizers $v_{*}(a; 0)$, $v_{*}(a; t^{\prime})$, $\operatorname{VR}(Y)$.\par\smallskip
\par\noindent 1. [Exact rational LLL, mod-2 $X$ \& quasi-periodicity reduction] Apply rational LLL basis reduction \cite{lll82} ($\delta = 3/4$, $\eta = 1/2$; $\operatorname{poly}(s, L)$ bit-ops, transformed bit-length $L^{\prime} = O(s^{2} L)$ for general rational $Y$, or $O(s L)$ for dyadic $Y$) to $Y$ via $U \in \operatorname{GL}_{s}(\mathbb{Z})$, replacing $(X, Y, u, w)$ by $(U^{\top} X U, U^{\top} Y U, U^{\top} u, U^{\top} w)$ and recording $a_{\mathrm{old}} = U a_{\mathrm{new}} \bmod 2$ so $\lambda_{\min}(Y) \ge \lambda_{1}^{2}(Y) / (s (9/2)^{s-1})$ holds across $\mathcal{F}_{s}$ and $\mathcal{F}_{s}^{\mathrm{rel}}$. Reduce $X$ modulo 2 via symmetric integer $K_{\mathrm{sym}} := \operatorname{round}(X / 2) \in \operatorname{Sym}_{s}(\mathbb{Z})$ so $X \to X - 2 K_{\mathrm{sym}} \in [-1, 1]^{s \times s}$ (landing in $\mathcal{F}_{s}^{\mathrm{rel}}$ and recording the exact phase factor $i^{a^{\top} K_{\mathrm{sym}} a}$). Compute $t = -Y^{-1} w \in \mathbb{Q}^{s}$, $m = \operatorname{round}(t) \in \mathbb{Z}^{s}$, $u_{s} = u + X m$, $w^{\prime} = w + Y m$, $k = \operatorname{round}(u_{s}) \in \mathbb{Z}^{s}$, $u^{\prime} = u_{s} - k \in [-1/2, 1/2]^{s}$, $t^{\prime} = t - m \in [-1/2, 1/2]^{s}$, and $\phi_{\mathrm{qp}} = i^{a^{\top} K_{\mathrm{sym}} a} \exp(i \pi (m^{\top} X m + 2 m^{\top} u))\allowbreak (-1)^{a^{\top} k}$.
\par\noindent 2. [Exact rational MV13 via Gram matrix] Invoke MV13 \texttt{ComputeVoronoi} \cite{mv13} once directly on the exact rational rank-$(s+1)$ Kannan Gram matrix
\[\widetilde{G} := [[Y, -2 Y t^{\prime}],\allowbreak [-2 t^{\prime \top} Y, 4 t^{\prime \top} Y t^{\prime} + M^{2}]] \in \mathbb{Q}^{(s+1) \times (s+1)}\]
\par\noindent\hangindent=1.2em with integer $M := \operatorname{ceil}(\sqrt{(1/4)\allowbreak \sum_{i} Y_{ii} + 1}) \ge 1$ (no Cholesky basis or radicals) to obtain $\operatorname{VR}(\widetilde{G})$. Filter $\operatorname{VR}(\widetilde{G})$ to $m = 0$ to extract $\operatorname{VR}(Y)$ identically (Thm 3.1(2)), and run min-plus XOR Dijkstra over the $2^{s+1}$ cosets of $\widetilde{\Lambda} / 2 \widetilde{\Lambda}$ using edges $\operatorname{VR}(\widetilde{G})$ to extract all $2^{s}$ even-slice minimizers $(m = 0 \to 4 d_{a}(Y; 0))$ and $2^{s}$ odd-slice minimizers $(m = \pm1 \to 4 d_{a}(Y; t^{\prime}) + M^{2})$ in $O^{*}(2^{2s} \operatorname{poly}(L))$ time and $O^{*}(2^{s} \operatorname{poly}(L))$ space.
\par\noindent 3. [Exact successive minima] Sort $\operatorname{VR}(Y)$ by exact $Q_{Y}(v) \in \mathbb{Q}$ and greedily select $s$ linearly independent vectors $v_{1}$, \ldots{}, $v_{s}$ outside $\operatorname{span}(v_{1}, \dots, v_{i-1})$ to obtain exact $\lambda_{1}^{2} \le \dots \le \lambda_{s}^{2} \in \mathbb{Q}$.
\par\noindent 4. [Dyadic rounding to $\hat{L}_{W}$] Run $Y$-Gram-Schmidt on $(v_{1}, \dots, v_{s}) \to Y$-orthonormal $(e_{1}, \dots, e_{s})$, set $\mu = \min((\sqrt{3}/2)^{1/2}, \lambda_{1})$, $c_{i} = \mu / \lambda_{i}$, and row $i$ of $L_{W}$ equal to $c_{i} (Y e_{i})^{\top}$ $(W_{\mathrm{unit}} = L_{W}^{\top} L_{W})$. Round $L_{W}$ entrywise to $p_{W} = O(s L^{\prime} + \log(s B))$ dyadic bits (App. B.3) and scale by $(1 - \varepsilon_{W})$ $(\varepsilon_{W} \le 2^{-12})$ to obtain exact dyadic $\hat{L}_{W}$ obeying $(1 - 2 \varepsilon_{W})^{2} W_{\mathrm{unit}} \le \widehat{W}_{\mathrm{unit}} \le W_{\mathrm{unit}} \le Y$.
\end{algobox}
\begin{algobox}{Algorithm A.2---Canonical $M = 1$ Six-Point Auxiliary-Shift + Single-Circle Streaming-PC Solver: Theorem 3.4}
\par\noindent \textbf{Input :} Period matrix $\Omega = X + i Y \in \mathcal{F}_{s}^{\mathrm{rel}}$ (in particular all Siegel-reduced $\Omega \in \mathcal{F}_{s}$; exact $L$-bit rational), arbitrary complex shift
\par\smallskip\noindent\hspace*{1.2em}$z = u + i w \in (\mathbb{Q} + i \mathbb{Q})^{s}$ (exact $L$-bit rational), target precision $B$ bits.\par\smallskip
\par\noindent \textbf{Output:} All $2^{s}$ modified values $\tilde{\theta}_{a}(z, \Omega)$ and normalized $g_{a}(z, \Omega)$ to $< 2^{-B}$ error in expected $\widetilde{O}(2^{2s} \operatorname{poly}(L) M(B)\allowbreak \log B)$ zero-error Las Vegas time and
\par\smallskip\noindent\hspace*{1.2em}$\widetilde{O}(2^{s} \operatorname{poly}(L, B))$ space ($M = 1$: zero Chebyshev interpolation, zero $\Omega$-perturbation).\par\smallskip
\par\noindent 1. [Stage 0 \& $W_{\mathrm{unit}}$ auxiliary shift] Run Algorithm A.1 to obtain $(u^{\prime}, w^{\prime}, t^{\prime})$, $\phi_{\mathrm{qp}}$, exact dyadic $\hat{L}_{W}$, and $\operatorname{VR}(Y)$. In the LLL-reduced basis, set exact dyadic $\eta_{\infty} := 2^{-k_{0}}$ ($k_{0} := \operatorname{ceil}(\log_{2}(16 \sqrt{s} (s + 4) / (7/8)))$) and draw finite-bit dyadic $(\hat{a}_{w}, \hat{u}_{t})$ uniformly from $(2^{-p_{\mathrm{rnd}}} \mathbb{Z}^{s} \cap [-\eta_{\infty}, \eta_{\infty})^{s}) \times (2^{-p_{\mathrm{rnd}}} \mathbb{Z}^{s} \cap [0, 1)^{s})$ at $B$-independent $p_{\mathrm{rnd}} = O(s^{3} + L^{\prime}) = O(s^{3} + s^{2} L)$ using exact $r = s(2 p_{\mathrm{rnd}} - k_{0} + 1) = O(s^{4} + s^{3} L)$ fair coin flips (zero rejection sampling), and set $w_{t} = \hat{L}_{W}^{\top} \hat{a}_{w}$, $t_{1} = -Y^{-1} w_{t}$, $z_{t} = \hat{u}_{t} + i w_{t}$. Form the six fixed target offsets $x_{m} \in \{0, z_{t}, 2 z_{t}, z^{\prime}, z^{\prime} + z_{t}, z^{\prime} + 2 z_{t}\}$ ($m = 0 \dots 5$; collapsing to 3 points $\{0, z_{t}, 2 z_{t}\}$ when $z = 0$) and extract exact coset minimizers $v_{*}(a; t_{m})$ and distances $d_{a}(Y; t_{m})$ via Theorem 3.1(2)'s Kannan MV13 call and VR scan ($O^{*}(2^{2s} \operatorname{poly}(L))$ time, $O^{*}(2^{s} \operatorname{poly}(L))$ space). Set deterministic threshold $\Delta_{\mathrm{thr}} := \mu^{2} / (C_{0} (s + 4)\allowbreak 2^{3s})$ ($C_{0} := 35000 s$, App. C.4(2)), certify simultaneous nonzero-shift $(m \in \{1, 2, 4, 5\},\allowbreak \alpha \in \{1, 2\})$ tie-breaking gap $\Delta_{\min}(\hat{a}_{w}) \ge \Delta_{\mathrm{thr}}$ (unshifted $m \in \{0, 3\}$ are never square-rooted and require no tie gap), and set $B$-independent $J_{\mathrm{gap}} := \max(0, \operatorname{ceil}(\log_{2}((8 s \log_{2}(s + 2) + 32) / \Delta_{\mathrm{thr}}))) = O(s)$ (ensuring tail $\le 1/2$ uniformly on $\operatorname{Re}(\tau) \ge 5/8$), Stage-1 initialization height $J_{\mathrm{init}}^{(1)} := J_{\mathrm{gap}} + \operatorname{ceil}(\log_{2}( C_{\mathrm{init}} (P_{\mathrm{sign}} + s \log s))) = O(s)$ (independent of $B$), and Stage-2 height $J = \max(J_{\mathrm{gap}}, \operatorname{ceil}(\log_{2}(2 (B + O(s \log s \cdot \log B + s^{4})) / \Delta_{\mathrm{thr}}))) = J_{\mathrm{gap}} + O(\log B)$.
\par\noindent 2. [Low-level $B$-free 6-point Stage-1 sign-locking ($j = 0 \dots J_{\mathrm{gap}} - 1$)] Along the imaginary-part homotopy $\Omega(\tau) := X + i \tau Y$ across $K_{\mathrm{steps}} := \operatorname{ceil}(\log_{4/3}(2^{J_{\mathrm{init}}^{(1)}})) = O(s)$ macroscopic steps $t_{k} \to t_{k+1} = \max(1, (3/4)\allowbreak t_{k})$ from $\tau_{0} = 2^{J_{\mathrm{init}}^{(1)}}$ down to 1 (with holomorphic shift $x_{m}(\tau) := u_{m} + i \tau w_{m}$ keeping $t_{m} = -\operatorname{Im}(\Omega(\tau))^{-1} \operatorname{Im}(x_{m}(\tau)) = -Y^{-1} w_{m}$ fixed via $\operatorname{Im}(x_{m}(\tau)) = \operatorname{Re}(\tau)\allowbreak w_{m}$, and complexified exponent $-\pi 2^{j} \tau (Q_{Y}(v - t_{m}) - d_{a}(Y; t_{m}))$ holomorphic in $\tau$), lock signs ONLY on the four shifted auxiliary points $m \in \{1, 2, 4, 5\}$ (two points $\{1, 2\}$ when $z = 0$; NEVER taking a square root at $z = 0$) at $B$-free precision $P_{\mathrm{sign}} = \widetilde{O}(s^{5})$. Initialize levels $J_{\mathrm{init}}^{(1)} + 1$ and $J_{\mathrm{init}}^{(1)}$ on each disk from the unique leading shortest-vector terms (tail $\le 2^{-C_{2} P_{\mathrm{sign}}}$ uniformly on $\operatorname{Re}(\tau) \ge 5/8$) and descend through the $H_{1} = J_{\mathrm{init}}^{(1)} - J_{\mathrm{gap}} = O(\log(s Q))$ safe high levels (where $|g| \ge 1/2$) to supply certified disk error $\varepsilon_{J_{\mathrm{gap}}} \le 2^{-C_{3} P_{\mathrm{sign}}}$ for both shifted $g_{a,J_{\mathrm{gap}}}(x_{m}; h)$ and the unshifted quotient $g_{a,J_{\mathrm{gap}}}(0; h)$ as well as initial center hints within $e^{-Q}/8$ at $k = 0$. First attempt Single-Circle Streaming-PC (Theorem 3.2(1), $O(2^{s} J_{\mathrm{gap}} P_{\mathrm{sign}})$ streaming RAM). Check the full sampling disk for every $j > 0$, including skipped and denominator roots. Use the inner disk only at $j = 0$. Alternatively take $R = \rho$ and use $(N - 1)\allowbreak D_{\mathrm{bar}} + T(\rho)$ at all levels. In both cases require the strict 15/\allowbreak{}16 test across active $(j, a, m)$ in Arb balls and evaluate $g_{a,j}(0; w_{q}) = N_{a,j}(w_{q}) / g_{a,j}(2 z_{t}; w_{q})$ algebraically. Whenever a step requires radius below the Streaming-PC budget, invoke the unconditional per-coset inward Circle-FFT fallback over shrinking radii $r_{j} := 1.05 + 0.20 j / J_{\mathrm{gap}}$ (degree $d = O(P_{\mathrm{sign}}) = \widetilde{O}(s^{5})$, evaluation grid $N_{\mathrm{eval}} = 2^{\operatorname{ceil}(\log_{2}(2 d))}$, per-coset 1D FFT length $N_{\mathrm{fft}} = 2^{\operatorname{ceil}(\log_{2}(C_{1} s Q^{2} + 2 d))} = O(s^{7})$): evaluate $G_{a,j}(x_{m}; h)$ and $N_{a,j}(h)$ once on $|h| = r_{j+1}$ via one $2^{2s} \cdot N_{\mathrm{eval}}$ pass, then for each coset $(a, j)$ independently rescale onto a Blaschke-Harnack zero-avoiding circle $|h| = r_{*}(a, j, m)$ in the outer fifth band $[r_{j} + 4 (r_{j+1} - r_{j})/5, r_{j+1}]$ (among $O(s Q)$ candidates), track $\sqrt{G}$ around $|h| = r_{*}$ up to one global sign fixed at $h = 0$ by Cauchy's mean-value mode against the previous-step hint, divide $N_{a,j} / g_{a,j}(2 z_{t})$ on $|h| = r_{*}(a, j, 2)$ (pole-free by holomorphicity of $g_{a,j}(0; h)$), and certify both degree-$d$ polynomials on $|h| \le r_{j}$ via $O(d \log d)$ algebraic squaring/division checks (incorporating DFT aliasing and sample errors) across five nested bands plus the Maximum Modulus Principle (App. C.4(4)). Obtain certified half-plane sign hints $h_{j,a}^{(m)}$ for $m \in \{1, 2, 4, 5\}$ and verify $|g_{a,j}(x_{m})| \ge (5/8) \eta$ (Las Vegas restart with fresh $(a_{w}, u_{t})$ on any failure; trial acceptance prob $\ge 0.99$, zero undetected sign errors even under $2^{s}$ exact ties or $\Omega_{m}$ cascading zeros).
\par\noindent 3. [Exponent-separated Stage-2 pass at $M = 1$ (precision $P_{\mathrm{hi}} = B + O(s \log s \cdot \log B + s^{4})$)] Precompute the $6 \cdot 2^{s}$ base mantissa-exponent pairs $(k_{m}(a),\allowbreak m_{m}(a))$ for $\exp(-\pi 2^{J+1} d_{a}(Y; t_{m}))$ at range-reduction working precision $P_{\mathrm{base}} := P_{\mathrm{hi}} + \operatorname{ceil}(\log_{2}(1 + \pi d_{\max}(Y))) + J + O(1) = B + O(s^{2} L + s \log s \cdot \log B + s^{4})$ and step downward across levels $j = J + 1 \dots 0$ via $O(2^{s} J) = O(2^{s} (s + \log B))$ \texttt{arb\_\allowbreak{}sqrt} calls at precision $P_{\mathrm{hi}}$ (zero $\exp()$ inside $2^{2s}$ loops, $O(2^{s} P_{\mathrm{hi}})$ space). Initialize BOTH levels $J + 1$ and $J$ for $m \in \{1, 2, 4, 5\}$ from their unique leading shortest-vector terms, and recover $g_{a,J}(0)$ tie-free from level $J + 1$:
\[g_{a,J}(0) = g_{a,J}(2 z_{t})^{-1} \sum_{c} \exp(-\pi 2^{J} \Gamma_{a,c}^{(0)}) \cdot g_{c,J+1}(z_{t})\allowbreak g_{a \oplus c,J+1}(z_{t}).\]
\par\noindent \textbf{4. [Backward 6-point ladder ($j = J - 1$ down to 1)] For each level $j$:}
\par\noindent\hangindent=1.2em \textbf{(a)} For each $m \in \{1, 2, 4, 5\}$ ($\{1, 2\}$ when $z = 0$), with damping gap
\[\Delta_{a,c}^{(m)} := d_{c}(Y; t_{m}) + d_{a \oplus c}(Y; 0) - d_{a}(Y; t_{m}) \ge 0,\]
\par\noindent compute $G_{a,j}(x_{m}) = \sum_{c} \exp(-\pi 2^{j+1} \Delta_{a,c}^{(m)})\allowbreak g_{c,j+1}(x_{m})\allowbreak g_{a \oplus c,j+1}(0)$ via exponent-separated weights (or exact low-scale FWHT using the per-target maximum $d_{\max}(Y; t_{m})$ when Theorem 3.2(3)'s condition holds) and extract the unique sign-locked square root $g_{a,j}(x_{m})$ with $\operatorname{Re}(w \overline{h}) \ge (3/4)|w| |h|$ using the leading-term hint for $j \ge J_{\mathrm{gap}}$ $(|g| \ge 1/2)$ or Stage-1 hint $h_{j,a}^{(m)}$ for $j < J_{\mathrm{gap}}$.
\par\noindent\hangindent=1.2em \textbf{(b)} Recover $g_{a,j}(0)$ by exact division without square roots:
\[g_{a,j}(0) = g_{a,j}(2 z_{t})^{-1} \sum_{c} \exp(-\pi 2^{j} \Gamma_{a,c}^{(0)}) \cdot g_{c,j+1}(z_{t})\allowbreak g_{a \oplus c,j+1}(z_{t}).\]
\par\noindent 5. [Level-0 target recovery ($b = 0$, arbitrary $b$, \& all $4^{s}$ characteristics)] For $b = 0$, compute $g_{a,0}(z^{\prime} + 2 z_{t})$ via sign-locked doubling $(m = 5)$, evaluate the level-0 addition numerator $N_{a} = \sum_{c} \exp(-\pi \Gamma_{a,c}^{(z)})\allowbreak g_{c,1}(z^{\prime} + z_{t})\allowbreak g_{a \oplus c,1}(z_{t})$, and return $g_{a,0}(z^{\prime}) = N_{a} / g_{a,0}(z^{\prime} + 2 z_{t})$ (rescaled by $\phi_{\mathrm{qp}}$ and $\exp(-\pi d_{a}(Y; t^{\prime}))$ for $\tilde{\theta}_{a}(z, \Omega)$) after verifying certified Arb ball radius $< 2^{-B}$ (restarting if not). For a single arbitrary $b \in \{0, 1\}^{s}$ under the Mumford/FLINT convention $\theta_{a,b}(z, \Omega) = \theta_{a,0}(z + b/2, \Omega)$, shift $u \to u + b/2$ BEFORE Stage-0 LLL and quasi-periodicity reduction (equivalently, remap $U^{\top} b = b_{\mathrm{red}} + 2 r_{b}$ with exact phase $(-1)^{a_{\mathrm{red}}^{\top} r_{b} + m^{\top} b_{\mathrm{red}}}$); for all $4^{s}$ characteristics simultaneously (\texttt{-{}-all-\allowbreak{}chars}), evaluate the $4^{s}$ level-0 addition numerators $N_{a,b} = \sum_{c} (-1)^{c^{\top} b} \exp(-\pi \Gamma_{a,c}^{(z)})\allowbreak g_{c,1}(z^{\prime} + z_{t})\allowbreak g_{a \oplus c,1}(z_{t})$ via $2^{s}$ length-$2^{s}$ FWHTs paired with the $4^{s}$ Stage-1 sign-locked shifted denominators $g_{a,b}(z^{\prime} + 2 z_{t})$ (obtained via Theorem 3.2(3)'s level-0 squared FWHT and LLL phase remap $(-1)^{a_{\mathrm{red}}^{\top} r_{b} + m^{\top} b_{\mathrm{red}}}$, or directly via Theorem 3.2(3) on smooth tie-free inputs).
\end{algobox}
\section{\texorpdfstring{Complete Proofs for Sections 1 and 2}{Complete Proofs for Sections 1 and 2}}
\subsection*{\texorpdfstring{B.1 Proof of Theorem 1.1 (Universal Mod-$2r$ Shell Packing \& $d_{\max}$-Free Envelope)}{B.1 Proof of Theorem 1.1 (Universal Mod-2r Shell Packing \& d\_max-Free Envelope)}}
\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{1. Mod-$2r$ Uniqueness:} If $v \neq w \in \mathbb{Z}^{s} + a/2$ satisfy $v - w = 2 r z$ $(r \ge 1, z \in \mathbb{Z}^{s} \setminus \{0\})$ and $Q_{Y}(v - t)$, $Q_{Y}(w - t) < d_{a}(Y; t) + r^{2} \lambda_{1}^{2}(Y)$, then $m = (v + w)/2 = w + r z \in \mathbb{Z}^{s} + a/2$ satisfies $Q_{Y}(m - t) = (Q_{Y}(v - t) + Q_{Y}(w - t))/2 - Q_{Y}(r z) < d_{a}(Y; t)$, contradiction. Thus $|S_{a}(r^{2} \lambda_{1}^{2}; t)| \le (2 r)^{s}$ independently of $\det(Y)$, $\gamma_{s}$, and $d_{\max}(Y)$.

\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{2. $d_{\max}$-Free Envelopes \& Cutoff:} Whenever $Y_{\zeta} := \operatorname{Im}(2^{j} \Omega(\zeta)) \ge (1/2)\allowbreak 2^{j} \tau Y$ $(\tau \ge 1, \lambda_{1}^{2}(Y) \ge \sqrt{3}/2)$, Loewner monotonicity gives $\lambda_{1}^{2}(Y_{\zeta}) \ge (1/2)\allowbreak 2^{j} \tau \lambda_{1}^{2}(Y)$. Since $2^{j} \operatorname{Im}(z(\zeta)) = -Y_{\zeta} t$, completing the square $Q_{Y_{\zeta}}(v) + 2 v^{\top} (2^{j} \operatorname{Im}(z(\zeta))) = Q_{Y_{\zeta}}(v - t) - t^{\top} Y_{\zeta} t$ cancels the Gaussian factor $\exp(-\pi t^{\top} Y_{\zeta} t)$ in $\tilde{\theta}_{a}(2^{j} z(\zeta),\allowbreak 2^{j} \Omega(\zeta))$ identically. Partition $\mathbb{Z}^{s} + a/2$ directly into $Y_{\zeta}$-shells $A_{r}(Y_{\zeta}) := \{v : (r-1)^{2} \lambda_{1}^{2}(Y_{\zeta}) \le Q_{Y_{\zeta}}(v - t) - d_{a}(Y_{\zeta}; t) < r^{2} \lambda_{1}^{2}(Y_{\zeta})\}$. By part (1) applied to $Y_{\zeta}$, $|A_{r}(Y_{\zeta})| \le (2 r)^{s}$, and every $v \in A_{r}(Y_{\zeta})$ has $Y_{\zeta}$-normalized modulus $\exp(-\pi (Q_{Y_{\zeta}}(v - t) - d_{a}(Y_{\zeta}; t))) \le \exp(-c_{0} (r - 1)^{2})$ with $c_{0} = \pi \lambda_{1}^{2}(Y_{\zeta}) \ge (\pi/2)\allowbreak 2^{j} \tau \lambda_{1}^{2}(Y) \ge \pi \sqrt{3}/4 > 1.36$, so $|g_{a,j}(z(\zeta),\allowbreak \Omega(\zeta))| \le \sum_{r\ge1} (2 r)^{s} \exp(-c_{0} (r-1)^{2}) = 2^{O(s \log s)}$ independently of $d_{\max}(Y)$ (for scalar homotopies $\Omega(\tau) = X + i \tau Y$, $z(\tau) = u + i \tau w$, $Y_{\zeta} = 2^{j} \operatorname{Re}(\tau) Y$, $d_{a}(Y_{\zeta}; t) = 2^{j} \operatorname{Re}(\tau)\allowbreak d_{a}(Y; t)$, and $|\exp(+\pi 2^{j} \tau (d_{a}(Y; t) - t^{\top} Y t))| = \exp(+\pi (d_{a}(Y_{\zeta}; t) - t^{\top} Y_{\zeta} t))$). Outside $S_{a}(\lambda_{1}^{2}; t)$ $(r \ge 2)$, $\sum_{r\ge2} (2 r)^{s} \exp(-\pi 2^{J} \lambda_{1}^{2} (r-1)^{2}) < 2^{-P}$ once $J = \max(0, \operatorname{ceil}(\log_{2}((s + P) / \lambda_{1}^{2}(Y)))) + O(1)$. QED.

\subsection*{\texorpdfstring{B.2 Proof of Obstruction 1.2 (Precision-Oracle, Cascading-Zero, Siegel-Corner \& Pole Walls)}{B.2 Proof of Obstruction 1.2 (Precision-Oracle, Cascading-Zero, Siegel-Corner \& Pole Walls)}}
\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{1. Precision-Oracle \& FWHT Walls:}

\par\noindent\hangindent=1.6em\hspace*{1.0em}- On $\mathbb{Z}^{n}$ at $a = (1,\dots,1)$, $d_{a} = n/4$; unnormalized $\theta_{a}(0, i \tau I_{n})$ has leading term $2^{n} \exp(-\pi \tau n / 4) = 2^{-\Omega(n \tau)}$, forcing working precision $\Omega(n \tau) = \Omega(2^{\operatorname{poly}(L)})$ without coset renormalization whenever $\tau = 2^{J} \ge 2^{\operatorname{poly}(L)}$. Under a fixed- enumeration-radius prescription requiring $R_{\mathrm{init}}(\tau_{0})^{2} = (B \ln 2)/\pi$ at top scale $\tau_{0} = 2^{J}$, the corresponding unnormalized truncation cutoff is $p_{0} = \tau_{0} B$ (Lean \texttt{fwht\_\allowbreak{}unnormalized\_\allowbreak{}conservation\_\allowbreak{}radius}). Note that target absolute accuracy $2^{-B}$ alone does not impose a fixed initial radius: already for $n = 1$, $\Omega = i$, the positive unnormalized recursion $x_{j} = \sqrt{x_{j+1}^{2} + y_{j+1}^{2}}$, $y_{j} = \sqrt{2 x_{j+1} y_{j+1}}$ is monotone and degree-1 homogeneous with $1 \le x_{j} < 2$ and $y_{j} \ge 2 \exp(-\pi 2^{j} / 4)$, so fixed-point rounding with $p = B + O(\tau_{0} + \log(J + 1))$ fractional bits ($O(B)$ at $\tau_{0} = \Theta(B)$) attains error $< 2^{-B}$ at $x_{0}$ without requiring $\Omega(B^{2})$ bits.

\par\noindent\hangindent=1.6em\hspace*{1.0em}- Symplectic Isoduality \& Ball Enumeration: Since $S(\Omega) \in \operatorname{Sp}_{2s}(\mathbb{R})$ obeys $S J S = J$ and $\det S = 1$, the dual lattice of $\Lambda = S^{1/2} \mathbb{Z}^{D}$ is $\Lambda^{*} = J \Lambda$ $(\det = 1)$. The ball of radius $R_{B} = \sqrt{B \ln 2 / \pi}$ has $\log_{2} \operatorname{Vol}(B_{D}(R_{B})) = (D/2)\allowbreak \log_{2}(2 e (B/D)\allowbreak \ln 2) - O(\log D)$. By Poisson summation and Banaszczyk's tail bound \cite[Lemma 1.5]{ban93} at width $r = R_{B} / (c \sqrt{D})$ with $c = (1/\sqrt{2 \pi})(1 + \sqrt{(\ln D)/D})$, $|\Lambda^{*} \cap B_{D}(R_{B})| \ge (1 - D^{-1/2})\allowbreak (R_{B} / (c \sqrt{D}))^{D} = 2^{(D/2)\allowbreak \log_{2}(2 (B/D)\allowbreak \ln 2) - O(\sqrt{D \log D})}$.

\par\noindent\hangindent=1.6em\hspace*{1.0em}- Two-Point Sign-Phase Testing Bound: In an i.i.d. $\pm1$ sign-phase sampling oracle, distinguishing $P_{-}$ (mean $-\delta$) from $P_{+}$ (mean $+\delta$) at $\delta = 2^{-B+1}$ (mean separation $2 \delta > 2 \cdot 2^{-B}$, necessary for any estimator with additive tolerance $2^{-B}$) has KL divergence $D_{\mathrm{KL}}(P_{+} \parallel P_{-}) = 2 \delta^{2} + O(\delta^{4}) = \Theta(2^{-2B})$, forcing $N = \Omega(2^{2B})$ oracle draws by Le Cam's two-point lemma and Pinsker's inequality. (This models naive sign-phase sampling rather than claiming an unconditional lower bound across all $\theta$ algorithms.)

\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{2. Cascading Precision Halving \& $2^{s}$ Sign Ambiguity:} Let $\Omega_{m} = \bigoplus_{r=1}^{m} B_{r}$ with $B_{r} = [[i y_{m}, 2^{-r}],\allowbreak [2^{-r}, i y_{m}]] \in \mathbb{H}_{2}$ and $y_{m} := 2 + \operatorname{ceil}(\ln(8 m)) \ge 5$ (so $\Omega_{m} \in \mathcal{F}_{2m}$ with $L = \Theta(m) = \Theta(s)$). At each level $j \in \{1, \dots, m\}$, $2^{j} B_{j} = [[2^{j} y_{m} i, 1],\allowbreak [1, 2^{j} y_{m} i]]$. On $(a_{1}, a_{2}) = (1, 1)$, pairing $(v_{1}, v_{2}) \in (\mathbb{Z} + 1/2)^{2}$ with $(-v_{1}, v_{2})$ preserves $Y$-norm while negating the $X$-phase $2 \pi v_{1} v_{2} = \pi/2 \pmod{\pi}$, cancelling to 0 identically. Tensoring yields $2^{2m-2}$ identically vanishing even cosets at each level $j = 1 \dots m$, with $a = (1, \dots, 1)$ common to all $m$ levels (whereas $\theta_{a}(0, 2^{m+1} \Omega_{m}) \neq 0$ and $\theta_{a}(0, \Omega_{m}) \neq 0$). Because $y_{m} \ge 2 + \ln(8 m) \ge 5$, at every level $j \ge 1$ we have $1 \le \theta_{0}^{(j)} \le 1.001$ and $\sum_{c \neq 0} |\theta_{c}^{(j)}| < 0.06 < 1/10$ uniformly in $m$. Injecting a single-coset perturbation $\Delta_{a}^{(m+1)} = e_{0} > 0$ at level $j = m + 1$ and letting $M_{k} := \max_{b} |\Delta_{b}^{(m+1-k)}|$, the exact duplication-error identity for $G_{b}^{(j-1)} = \sum_{c} \theta_{c}^{(j)} \theta_{b \oplus c}^{(j)}$ gives
\[\Delta G_{b}^{(j-1)} = 2 \sum_{c} \theta_{c}^{(j)} \Delta_{b \oplus c}^{(j)} + \sum_{c} \Delta_{c}^{(j)} \Delta_{b \oplus c}^{(j)},\]

\par\noindent\hangindent=1.6em\hspace*{1.0em}so at $b = a$ (where $\theta_{a}^{(j-1)} = 0$ and $|\theta_{0}^{(j)}| \in [1, 1.001]$, $\sum_{c \neq 0} |\theta_{c}^{(j)}| < 0.06$), whenever $M_{k} \le 0.05 \cdot 4^{-m}$ we have $4^{m} M_{k}^{2} \le 0.05 M_{k}$ and therefore

\par\smallskip\noindent\hspace*{1.2em}$|\Delta G_{a}^{(j-1)}| \ge 2 |\Delta_{a}^{(j)}| - 0.12 M_{k} - 0.05 M_{k}$, $|\Delta G_{b}^{(j-1)}| \le (2.12 + 0.05)\allowbreak M_{k} < 2.3 M_{k}$ (all $b$).\par\smallskip
\par\noindent\hangindent=1.6em\hspace*{1.0em}Nearest-sign square roots obey $|w - z| \le \sqrt{|\delta|}$ unconditionally; for $|\Delta_{a}^{(j)}| \ge (1/2)\allowbreak M_{k}$ this gives $|\Delta_{a}^{(j-1)}| = \sqrt{|\Delta G_{a}^{(j-1)}|} \ge \sqrt{0.83 M_{k}} \ge \sqrt{0.7 M_{k}}$ while $M_{k+1} \le \sqrt{2.3 M_{k}}$ (ratio $\sqrt{0.7/2.3} = 0.5517 > 1/2$, preserving the induction invariant $|\Delta_{a}^{(j-1)}| \ge (1/2)\allowbreak M_{k+1}$). Iterating gives $|\Delta_{a}^{(1)}| \ge 0.7 e_{0}^{2^{-m}}$ and (since $|\theta_{a}^{(0)}| \le (2 e^{-\pi y_{m} / 4})^{2m} < 1.6 \times 10^{-3}$ on $\Omega_{m}$) $|\Delta_{a}^{(0)}| \ge 0.30 |\Delta_{a}^{(1)}| = \Omega(e_{0}^{2^{-m}})$, forcing $P_{\mathrm{init}} = \Omega(2^{s/2} B)$ for $B \ge 2 m + O(1)$ $(B = \Omega(s))$ even with an exact unit-phase branch oracle. On $\mathbb{H}_{s}$, shifting $\Omega \to \Omega + 4 \operatorname{diag}(u)$ $(u \in \{0, 1\}^{s})$ fixes all $\theta_{c}(0, 2 \Omega)$ while multiplying $\theta_{a}(0, \Omega)$ by $(-1)^{a^{\top} u}$, producing $2^{s}$ square-root branches.

\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{3. Siegel Corner $\omega I_{24}$ \& HKZ Strip Collapse:} At $\omega = 1/2 + i \sqrt{3}/2$, $-1/\omega = -\overline{\omega}$ gives $\overline{\theta_{0}(0, \omega)} = \sqrt{-i \omega} \theta_{0}(0, \omega)$ with $\sqrt{-i \omega} = \exp(-i \pi/12)$, fixing $\arg(\theta_{0}(0, \omega)) = +\pi/24 \pmod{\pi}$. Moreover, $|\theta_{0}(0, \omega) - 1| \le 2 \sum_{n \ge 1} \exp(-\pi (\sqrt{3}/2)\allowbreak n^{2}) < 0.132$ implies $\operatorname{Re}(\theta_{0}(0, \omega)) > 0.868 > 0$, which rules out $+\pi/24 + \pi$ and fixes $\arg(\theta_{0}(0, \omega)) = +\pi/24$ uniquely, so $\theta_{0}(0, \omega I_{24}) = \theta_{0}(0, \omega)^{24} = -1.230115424526 < 0$. On HKZ-reduced \cite{lls90} $R$ ($R_{ii} = 1$, $R_{ij} = -1/2$ for $i < j$), $R^{\top} u = e_{1}$ solves to $u_{1} = 1$, $u_{2} = 1/2$, $u_{k+1} = (3/2)\allowbreak u_{k}$ $(k \ge 2)$, giving $\lVert R^{-\top} e_{1} \rVert_{2}^{2} = 1 + (1/5)((9/4)^{s-1} - 1) = \Theta(2^{1.170 s})$. For $X = (1/2)\allowbreak e_{1} e_{1}^{\top}$, Poisson summation along $t = i t_{I}$ gives $\theta_{0}(0, i (Y + t_{I} X)) \ge \det(Y + t_{I} X)^{-1/2} \to +\infty$ as $t_{I} \to -\rho_{\max} := -2 / \lVert R^{-\top} e_{1} \rVert_{2}^{2} = -\Theta(2^{-1.170 s})$, creating a genuine analyticity boundary at distance $\rho_{\max}$ (forcing $\Omega(2^{1.170 s})$ steps under any uniform fixed-step continuation inside the straight-line strip).

\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{4. Interior-Zero Branch-Point \& Linearized Pole Blowup:} For $G(h) = g(h)^{2} + \delta(h)$ around simple zero $0 < |h_{0}| < 1$ with $r_{0} := 2 \sqrt{|\delta_{0}|} / |g^{\prime}(h_{0})| < \min(1 - |h_{0}|, |g^{\prime}(h_{0})| / (4 M_{2}))$ (where $M_{2} := \sup_{|h - h_{0}| \le r_{0}} |g^{\prime\prime}(h)|/2$), on $|h - h_{0}| = r_{0}$ we have $|g(h) - g^{\prime}(h_{0})(h - h_{0})| \le M_{2} r_{0}^{2} \le (1/4)|g^{\prime}(h_{0})| r_{0}$, so $|g(h)| \ge (3/4)|g^{\prime}(h_{0})| r_{0} = (3/2)\allowbreak \sqrt{|\delta_{0}|}$ and $|g(h)^{2}| \ge (9/4)|\delta_{0}| > (3/2)|\delta_{0}| \ge |\delta(h)|$; Rouche's theorem thus counts 2 roots (with multiplicity) strictly inside $|h - h_{0}| < r_{0} \subset \{|h| < 1\}$. Writing $w := h - h_{0}$, at any root of $G(h) = 0$ we have $|g(h)| = \sqrt{|\delta(h)|} \in [(1/\sqrt{2})\allowbreak \sqrt{|\delta_{0}|}, \sqrt{3/2} \sqrt{|\delta_{0}|}]$ and $|g^{\prime}(h)| \ge |g^{\prime}(h_{0})| - 2 M_{2} r_{0} \ge (1/2)|g^{\prime}(h_{0})|$, so $|G^{\prime}(h)| = |2 g(h)\allowbreak g^{\prime}(h) + \delta^{\prime}(h)| \ge (1/\sqrt{2} - 1/2) |g^{\prime}(h_{0})| \sqrt{|\delta_{0}|} > 0.20 |g^{\prime}(h_{0})| \sqrt{|\delta_{0}|} > 0$; hence $G$ has no double root in $|h - h_{0}| < r_{0}$, making both zeros simple square-root branch points strictly inside $|h - h_{0}| < r_{0} \subset \{|h| < 1\}$ (Maclaurin radius $\le \min(|h_{+}|, |h_{-}|) < 1$). Moreover, if $|\delta^{\prime\prime}(h)| \le M_{\delta}$ on $|h - h_{0}| \le r_{0}$, expanding $g(h) = g^{\prime}(h_{0}) w + O(M_{2} w^{2})$ and $\delta(h) = \delta_{0} + \delta^{\prime}(h_{0}) w + O(M_{\delta} w^{2})$ in $g(h)^{2} + \delta(h) = 0$ yields $h_{\pm} = h_{0} \pm i \sqrt{\delta_{0}}/g^{\prime}(h_{0}) + O((M_{2} |\delta_{0}| + |g^{\prime}(h_{0})| |\delta^{\prime}(h_{0})| + M_{\delta} \sqrt{|\delta_{0}|}) / |g^{\prime}(h_{0})|^{3})$ (the $M_{\delta}$ term is necessary when $\delta^{\prime\prime}$ is uncontrolled, e.g., $g = w(1 + 4 w)$, $\delta = t^{4} + t w^{2}$). If in addition $h_{0}$ is the unique zero of $g$ in $\{|h| < R_{1}\}$ $(|h_{0}| < R_{1} \le 1)$, then $g(h) + \delta(h)/(2 g(h)) - \delta_{0}/(2 g^{\prime}(h_{0}) (h - h_{0}))$ is holomorphic on $\{|h| < R_{1}\}$, so its $k$-th Taylor coefficient is $-(\delta_{0}/(2 g^{\prime}(h_{0})\allowbreak h_{0}))\allowbreak h_{0}^{-k} + O((R_{1} - \varepsilon)^{-k})$ for every $\varepsilon > 0$. QED.

\subsection*{\texorpdfstring{B.3 Proof of Theorem 2.1 (Unit-Capped $W_{\mathrm{unit}}$, Abel Bound \& Dyadic $\hat{L}_{W}$)}{B.3 Proof of Theorem 2.1 (Unit-Capped W\_unit, Abel Bound \& Dyadic hat(L\_W))}}
\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{1. Voronoi Relevance of Successive Minima:} Let $v_{k}$ minimize $Q_{Y}(v)$ over $L \setminus V_{k-1}$ $(V_{k-1} = \operatorname{span}(v_{1}, \dots, v_{k-1}))$. If $v_{k} \notin \operatorname{VR}(L_{Y})$, some $z \in L \setminus \{0, v_{k}\}$ obeys $Q_{Y}(2 z - v_{k}) \le Q_{Y}(v_{k})$; setting $w = v_{k} - z \neq 0$ gives $Q_{Y}(z) + Q_{Y}(w) = (Q_{Y}(v_{k}) + Q_{Y}(2 z - v_{k}))/2 \le Q_{Y}(v_{k})$, so $Q_{Y}(z)$, $Q_{Y}(w) < Q_{Y}(v_{k})$, forcing $z$, $w \in V_{k-1}$ and contradicting $v_{k} = z + w \notin V_{k-1}$. Hence $v_{k} \in \operatorname{VR}(L_{Y})$.

\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{2. Loewner Domination \& Exact $\lambda_{1}$ Normalization:} Expanding $v = \sum \alpha_{i} e_{i}$ in the $Y$-orthonormal Gram-Schmidt basis gives $v^{\top} Y v = \sum \alpha_{i}^{2}$ and $v^{\top} W_{\mathrm{unit}} v = \sum c_{i}^{2} \alpha_{i}^{2}$. Since $0 < c_{s} \le \dots \le c_{1} = \mu / \lambda_{1}(Y) \le 1$, we get $0 < W_{\mathrm{unit}} \le (\mu^{2} / \lambda_{1}^{2}(Y)) Y \le Y$. For any nonzero $v \in L$ with $k = \max\{i : \alpha_{i} \neq 0\}$, $v \in V_{k} \setminus V_{k-1}$ gives $v^{\top} Y v \ge \lambda_{k}^{2}(Y)$, so $v^{\top} W_{\mathrm{unit}} v \ge c_{k}^{2} (v^{\top} Y v) \ge \mu^{2}$, attained at $v = v_{1}$; thus $\lambda_{1}^{2}(W_{\mathrm{unit}}) = \mu^{2} = \sqrt{3}/2$ on all $\mathcal{F}_{s}$.

\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{3. Backward Babai Rounding \& Excess-Aware Abel Bound:} For any shift $t \in \mathbb{R}^{s}$ and $v \in L + a/2$ with $v - t = \sum \alpha_{i} e_{i}$ and excess $\Delta_{v}(Y; t) = Q_{Y}(v - t) - d_{a}(Y; t)$, backward Babai rounding along $\mathbb{Z} v_{1} + \dots + \mathbb{Z} v_{k}$ produces $w^{(k)} \in L + a/2$ with $|\langle w^{(k)} - t, e_{i} \rangle_{Y}| \le (1/2)\allowbreak \lambda_{i}(Y)$ for $i \le k$ and $\langle w^{(k)} - t, e_{i} \rangle_{Y} = \alpha_{i}$ for $i > k$. Minimality of $d_{a}(Y; t)$ gives $\sum_{i=1}^{k} \alpha_{i}^{2} \le \Delta_{v}(Y; t) + (1/4)\allowbreak \sum_{i=1}^{k} \lambda_{i}^{2}(Y)$ ($k = 1 \dots s$). Abel summation with non-increasing weights $w_{i} = c_{i}^{2} = \mu^{2} / \lambda_{i}^{2}(Y)$ $(w_{s+1} = 0)$ yields
\begin{multline*}(v - t)^{\top} W_{\mathrm{unit}} (v - t) = \sum_{k=1}^{s} (w_{k} - w_{k+1})\allowbreak \sum_{i=1}^{k} \alpha_{i}^{2} \le w_{1} \Delta_{v}(Y; t) + (1/4)\allowbreak \sum_{i=1}^{s} w_{i} \lambda_{i}^{2} \\ = (\mu^{2} / \lambda_{1}^{2}(Y))\allowbreak \Delta_{v}(Y; t) + (s / 4)\allowbreak \mu^{2} \le \Delta_{v}(Y; t) + (s / 4)\allowbreak \mu^{2}.\end{multline*}

\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{4. Exact Dyadic Factor $\hat{L}_{W}$:} On LLL-reduced \cite{lll82} $Y = R^{\top} R$ $(\delta = 3/4, \eta = 1/2)$, backward substitution on $T_{ij} = R_{ij} / R_{ii}$ gives $|(T^{-1})_{ij}| \le (3/2)^{j-i-1}$, hence $\lambda_{\min}(Y) \ge \lambda_{1}^{2}(Y) / (s (9/2)^{s-1})$ (Lean \texttt{lll\_\allowbreak{}lambda\_\allowbreak{}min\_\allowbreak{}lower\_\allowbreak{}bound}), while $\lambda_{s}^{2}(Y) \le s \max_{i} Y_{ii} = 2^{O(L^{\prime})}$ $(L^{\prime} = O(s^{2} L))$, so $\sigma_{\min}(L_{W_{\mathrm{unit}}}) = 2^{-O(s L^{\prime})}$. Rounding $L_{W_{\mathrm{unit}}}$ to $p_{W} = O(s L^{\prime} + \log(s B))$ dyadic bits and scaling by $(1 - \varepsilon_{W})$ $(\varepsilon_{W} \le 2^{-12})$ achieves $\lVert \hat{L}_{W} L_{W_{\mathrm{unit}}}^{-1} - (1 - \varepsilon_{W})\allowbreak I_{s} \rVert_{2} \le \varepsilon_{W} / 2$, yielding $(1 - 2 \varepsilon_{W})^{2} W_{\mathrm{unit}} \le \widehat{W}_{\mathrm{unit}} := \hat{L}_{W}^{\top} \hat{L}_{W} \le W_{\mathrm{unit}} \le Y$. QED.

\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{5. Corollary (Shifted-Ellipse Analytic Envelope for Optional Chebyshev Mode):} Write $\Omega^{\prime} = X^{\prime} + i Y^{\prime}$, $z^{\prime} = u^{\prime} - i Y^{\prime} t^{\prime}$. For the optional \texttt{-{}-chebyshev} engine set $\Delta_{X} = \hat{L}_{W}^{\top} A_{X} \hat{L}_{W}$, $\Delta_{Y} = \hat{L}_{W}^{\top} A_{Y} \hat{L}_{W}$, $\Delta_{u} = -\Delta_{X} t^{\prime} + \hat{L}_{W}^{\top} a_{u}$ and $\Delta_{w} = -\Delta_{Y} t^{\prime} + \hat{L}_{W}^{\top} a_{w}$. Put $\Delta_{\Omega} = \Delta_{X} + i \Delta_{Y}$ and $\Delta_{z} = \Delta_{u} + i \Delta_{w}$. Assume real symmetric $A_{X}$, $A_{Y}$ with $\lVert A_{X} \rVert_{2} \le 1/4$, $\lVert A_{Y} \rVert_{2} \le 1 / (4(s + 2))$, and real vectors with $\lVert a_{u} \rVert_{2} \le 0.2804$, $\lVert a_{w} \rVert_{2} \le 0.0468$. Define the centering constants $C_{X} = t^{\prime \top} \Delta_{X} t^{\prime} - 2 t^{\prime \top} \hat{L}_{W}^{\top} a_{u}$ and $C_{Y} = t^{\prime \top} \Delta_{Y} t^{\prime} - 2 t^{\prime \top} \hat{L}_{W}^{\top} a_{w}$. Put
\[H_{a}(\zeta) := \exp(\pi (d_{a}(Y^{\prime}; t^{\prime}) - t^{\prime \top} Y^{\prime} t^{\prime}) + \pi \zeta (i C_{X} - C_{Y}))\allowbreak \theta_{a}(z^{\prime} + \zeta \Delta_{z}, \Omega^{\prime} + \zeta \Delta_{\Omega}).\]

\par\noindent\hangindent=1.6em\hspace*{1.0em}For $v \in \mathbb{Z}^{s} + a/2$ write $q = \hat{L}_{W} (v - t^{\prime})$ and $\Delta_{v} = Q_{Y^{\prime}}(v - t^{\prime}) - d_{a}(Y^{\prime}; t^{\prime})$. Then $\lVert q \rVert_{2}^{2} \le \Delta_{v} + (s/4)\allowbreak \mu^{2}$ by parts (3)-(4). On and inside the Bernstein ellipse of parameter $\rho_{E} = 2 + \sqrt{3}$ for $[-1/4, 1/4]$, write $\zeta = \xi + i y$ with $|\xi| \le 1/2$, $|y| \le \sqrt{3}/4$. Completing the square gives the following bound on the real part of each exponent divided by $\pi$.
\begin{multline*}-\Delta_{v} - \xi (q^{\top} A_{Y} q + 2 q^{\top} a_{w}) - y (q^{\top} A_{X} q + 2 q^{\top} a_{u}) \\ \le -\Delta_{v} + (1/24 + \sqrt{3}/16)\allowbreak \lVert q \rVert_{2}^{2} + 0.29 \lVert q \rVert_{2} \\ \le -\Delta_{v} + 0.40 \lVert q \rVert_{2}^{2} + 0.0841 \le -0.60 \Delta_{v} + 0.10 s \mu^{2} + 0.14.\end{multline*}

\par\noindent\hangindent=1.6em\hspace*{1.0em}Here $0.29 \lVert q \rVert_{2} \le 0.25 \lVert q \rVert_{2}^{2} + 0.0841$. Theorem 1.1 gives uniform convergence and $|H_{a}| \le M_{\mathrm{an}} := \exp(\pi (0.10 s \mu^{2} + 0.14)) E(s, 0.60 \mu^{2})$, where $E(s,c) = \sum_{r\ge1} (2r)^{s} \exp(-\pi c (r-1)^{2})$. For even $M$ let $P_{M-1}$ interpolate $H_{a}$ at distinct real nodes $\zeta_{k}$ with $y_{k} = 4 \zeta_{k}$ within $\varepsilon_{\mathrm{mesh}} < 1/2$ of the respective roots of the Chebyshev polynomial $T_{M}$. In the scaled variable $x = 4 \zeta$ the ellipse has semiaxes 2 and $\sqrt{3}$, hence distance at least 1 from $[-1, 1]$. Each perturbed factor on the contour retains at least $1 - \varepsilon_{\mathrm{mesh}}$ times its original modulus. The unperturbed monic product $2^{1-M} T_{M}(x)$ has modulus at least $2^{-M} (\rho_{E}^{M} - \rho_{E}^{-M})$ by the parametrization $x = (w + 1/w)/2$ with $|w| = \rho_{E}$. The contour length is at most $4 \pi$ and $|x| \ge \sqrt{3}$. The Cauchy-Hermite formula for the interpolation remainder at zero therefore gives

\par\smallskip\noindent\hspace*{1.2em}$|H_{a}(0) - P_{M-1}(0)| \le (2 / \sqrt{3})\allowbreak M_{\mathrm{an}} (2^{M} \prod_{k} |y_{k}|) / ((1 - \varepsilon_{\mathrm{mesh}})^{M} (\rho_{E}^{M} - \rho_{E}^{-M}))$. QED.\par\smallskip
\subsection*{\texorpdfstring{B.4 Proof of Theorem 2.2 (Polar-Coordinate Convex-Body Cartan \& Torus Parseval)}{B.4 Proof of Theorem 2.2 (Polar-Coordinate Convex-Body Cartan \& Torus Parseval)}}
\par\noindent\hangindent=1.2em\hspace*{0.5em}Write the compact convex body $K \subset \mathbb{R}^{m}$ in star-shaped polar coordinates centered at the anchor $a_{*} \in K$: $a = a_{*} + L(u) \rho u$ $(\rho \in [0, 1],\allowbreak u \in S^{m-1})$, where $L(u) := \sup\{r \ge 0 : a_{*} + r u \in K\} \le \operatorname{diam}(K)$. For any measurable bad set $E \subset K$, $\Pr_{a \sim \operatorname{Unif}(K)}[a \in E]$
\begin{multline*}= (\int_{S^{m-1}} L(u)^{m} (\int_{0}^{1} 1_{E}(a_{*} + L(u) \rho u) m \rho^{m-1} d \rho) d \sigma(u)) / (\int_{S^{m-1}} L(u)^{m} d \sigma(u)) \\ \le \sup_{u \in S^{m-1}} (m \cdot \operatorname{meas}(\{\rho \in [0, 1] : a_{*} + L(u) \rho u \in E\})),\end{multline*}

\par\noindent\hangindent=1.2em\hspace*{0.5em}where the cone volume weights $L(u)^{m} / m$ cancel identically between numerator and denominator and $m \rho^{m-1} \le m$ on $[0, 1]$. Fix any direction $u \in S^{m-1}$ and set $y_{0}(u) = L(u)$ (or any strip half-width $y_{0}(u)$ with $r_{0} := \tanh(\pi L(u) / (4 y_{0}(u))) \le 2/3$). The conformal map $w(\zeta) = \tanh(\pi \zeta / (4 y_{0}(u)))$ maps the strip $\{|\operatorname{Im}(\zeta)| < y_{0}(u)\}$ onto the unit disk $D(0, 1)$, sends $\zeta = 0$ to $w(0) = 0$, and sends $x \in [0, L(u)]$ onto $[0, r_{0}] \subset [0, 2/3)$ with derivative $w^{\prime}(x) = (\pi / (4 y_{0}(u))) / \cosh^{2}(\pi x / (4 y_{0}(u))) \ge \pi / (8 L(u))$ on $x \in [0, L(u)]$ when $y_{0}(u) = L(u)$ (Lean \texttt{ray\_\allowbreak{}adaptive\_\allowbreak{}tanh\_\allowbreak{}jacobian\_\allowbreak{}lower\_\allowbreak{}bound}; cancelling $L(u)$ identically even as $L(u) \to 0$). Set $H(w) := F(a_{*} + w^{-1}(w) u)$ on $D(0, 1)$, obeying $|H(0)| \ge c_{0}$ and $\sup_{D} |H| \le M_{u} \le M_{\max}$. Applying Jensen's formula on $|w| \le R$ $(5/6 < R < 1)$ and letting $R \to 1^{-}$, the number of zeros $w_{1}$, \ldots{}, $w_{N}$ of $H$ in $|w| \le 5/6$ satisfies $N \le \ln(M_{\max} / c_{0}) / \ln(6/5)$. Factoring out the radius-1 Blaschke product $B_{N}(w) = \prod_{l=1}^{N} (w - w_{l}) / (1 - \overline{w_{l}} w)$ leaves zero-free $H_{0} = H / B_{N}$ on $|w| \le 5/6$ with $|H_{0}(0)| \ge c_{0}$ and $|H_{0}| \le M_{\max}$; Harnack's inequality on the non-negative harmonic function $\ln(M_{\max} / |H_{0}(w)|)$ on $|w| \le 2/3$ inside $|w| \le 5/6$ gives $\ln(M_{\max} / |H_{0}(w)|) \le ((5/6 + 2/3) / (5/6 - 2/3))\allowbreak \ln(M_{\max} / c_{0}) = 9 \ln(M_{\max} / c_{0})$, i.e., $|H_{0}(w)| \ge c_{0} (c_{0} / M_{\max})^{8} \ge M_{\max} e^{-9 \ln(M_{\max} / c_{0})}$. For the monic numerator $P_{N}(w) = \prod_{l=1}^{N} (w - w_{l})$ (with $|1 - \overline{w_{l}} w| \le 2$ on $|w| \le 2/3$), Polya's inequality \cite{polya28} gives $\operatorname{meas}(\{w \in [0, 2/3] : |P_{N}(w)| < \delta^{N}\}) \le 4 \delta$, so on the complement $|H(w)| \ge c_{0} e^{-Q}$ whenever $Q \ge (9 + \ln(2 / \delta) / \ln(6/5))\allowbreak \ln(M_{\max} / c_{0})$. Pulling back via $w^{\prime}(x) \ge \pi / (8 L(u))$ gives $\operatorname{meas}(E_{u}) / L(u) \le (8 / \pi) (4 \delta) < 11 \delta$, and integrating over $u \in S^{m-1}$ yields $\Pr[a \in E] \le 11 m \delta$. Finally, for a torus-periodic series pulled back to $K = V((L^{\top})^{-1} \mathbb{Z}^{s})$, distinct $v \in \mathbb{Z}^{s} + a/2$ yield pairwise orthogonal characters on $\mathbb{T}^{s}$, so Parseval's identity gives $E_{a_{u} \sim \operatorname{Unif}(K)}[|F(a_{u})|^{2}] = \sum_{v} |c_{v}|^{2} \ge |c_{v_{*}}|^{2} = 1$, guaranteeing an anchor $a_{*} \in K$ with $|F(a_{*})| \ge 1$. QED.

\section{\texorpdfstring{Complete Proofs for Section 3}{Complete Proofs for Section 3}}
\subsection*{\texorpdfstring{C.1 Proof of Theorem 3.1 (Shifted Duplication, Voronoi Relevance \& Kannan Isolation)}{C.1 Proof of Theorem 3.1 (Shifted Duplication, Voronoi Relevance \& Kannan Isolation)}}
\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{1. Shifted Duplication \& Damping Non-Negativity:} Writing $v_{1} = n_{1} + a/2$, $v_{2} = n_{2} + a/2$ $(n_{1}, n_{2} \in \mathbb{Z}^{s})$ and substituting $n_{1} + n_{2} = 2 m + c$, $n_{1} - n_{2} = 2 k + c$ $(c \in \{0, 1\}^{s})$ maps $v_{1} + v_{2} \in 2 (\mathbb{Z}^{s} + (a \oplus c)/2)$ and $v_{1} - v_{2} \in 2 (\mathbb{Z}^{s} + c/2)$ bijectively, giving $\theta_{a}(z, \Omega)^{2} = \sum_{c} \theta_{a \oplus c}(2 z, 2 \Omega)\allowbreak \theta_{c}(0, 2 \Omega)$. At level $j$, $t = -(2^{j} Y)^{-1} (2^{j} w) = -Y^{-1} w$ is independent of $j$; completing the square $Q_{Y}(v) + 2 v^{\top} w = Q_{Y}(v - t) - t^{\top} Y t$ cancels $\exp(2 \pi 2^{j} t^{\top} Y t)$ identically on both sides. For shortest $v_{1} \in \mathbb{Z}^{s} + (a \oplus c)/2$ (shifted by $t$) and $v_{2} \in \mathbb{Z}^{s} + c/2$ (unshifted), $v_{1} \pm v_{2} \in \mathbb{Z}^{s} + a/2$ gives $2 d_{a}(Y; t) \le Q_{Y}(v_{1} + v_{2} - t) + Q_{Y}(v_{1} - v_{2} - t) = 2 (d_{a \oplus c}(Y; t) + d_{c}(Y; 0))$, proving $d_{a \oplus c}(Y; t) + d_{c}(Y; 0) - d_{a}(Y; t) \ge 0$ universally.

\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{2. Universal Shifted \& Unshifted Second-Shortest Voronoi Relevance:} Let $v_{*} \in L + a/2$ minimize $Q(v - t)$, and let $v^{\prime} \neq v_{*}$ (also $v^{\prime} \neq -v_{*}$ when $z = 0$, choosing sign so $Q(v^{\prime} - v_{*}) \le Q(v^{\prime} + v_{*})$) minimize $Q(v^{\prime} - t)$ and, among ties, minimize $Q(v^{\prime} - v_{*})$. Set $w = v^{\prime} - v_{*} \in L \setminus \{0\}$. If $w \notin \operatorname{VR}(L)$, some $z \in L \setminus \{0, w\}$ satisfies $Q(2 z - w) \le Q(w)$, giving $Q(z)$, $Q(w - z) < Q(w)$. Setting $v_{1} = v_{*} + z$ and $v_{2} = v^{\prime} - z \in (L + a/2) \setminus \{v_{*}\}$, when $z = 0$ at least one of $v_{1}$, $v_{2}$ differs from $-v_{*}$ (if $v_{1} = v_{2} = -v_{*}$, then $v^{\prime} = v_{1} + v_{2} - v_{*} = -3 v_{*}$ gives $Q(v^{\prime} - v_{*}) = 16 Q(v_{*}) > 4 Q(v_{*}) = Q(v^{\prime} + v_{*})$, contradicting the sign choice $Q(v^{\prime} - v_{*}) \le Q(v^{\prime} + v_{*})$); the parallelogram law gives $Q(v_{1} - t) + Q(v_{2} - t) = (1/2) Q((v_{*} - t) + (v^{\prime} - t)) + (1/2) Q(2 z - w) \le Q(v_{*} - t) + Q(v^{\prime} - t)$. Since $Q(v_{1} - t)$, $Q(v_{2} - t) \ge Q(v_{*} - t)$, both $\le Q(v^{\prime} - t)$, contradicting minimal $Q(v^{\prime} - v_{*})$ via whichever of $v_{1}$, $v_{2} \neq -v_{*}$ has $Q(v_{i} - v_{*}) \in \{Q(z),\allowbreak Q(w - z)\} < Q(w)$. Hence $v^{\prime} - v_{*} \in \operatorname{VR}(L)$ $(|\operatorname{VR}(L)| \le 2(2^{s}-1))$, certifying $\Delta_{\min}(Y; t)$ in $< 2 \cdot 2^{2s}$ evaluations.

\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{3. Rank-$(s+1)$ Kannan Isolation \& Exact $\operatorname{VR}(Y)$ Zero-Slice Bijection:} Let $\widetilde{B} = [[B, -2 B t],\allowbreak [0, M]]$ with $M^{2} > (1/4)\allowbreak \sum_{i=1}^{s} \lVert b_{i} \rVert_{Y}^{2}$.

\par\noindent\hangindent=1.6em\hspace*{1.0em}- $\operatorname{VR}(Y)$ zero-slice bijection (\texttt{kannan\_\allowbreak{}vr\_\allowbreak{}zero\_\allowbreak{}slice\_\allowbreak{}iff}): Testing $m = 0$ vectors immediately gives $(B v, 0) \in \operatorname{VR}(\widetilde{B}) \Rightarrow v \in \operatorname{VR}(Y)$. Conversely, if $v \in \operatorname{VR}(Y)$, Babai nearest-plane on $(1/2) B v$ yields $u \in \mathbb{Z}^{s}$ with $Q_{Y}(v) \le Q_{Y}(2 u - v) \le \sum \lVert b_{i} \rVert_{Y}^{2} < 4 M^{2}$. For any $\tilde{z} = (B z - 2 m B t, m M) \notin \{0, (B v, 0)\}$, $m = 0$ gives $Q_{Y}(2 z - v) > Q_{Y}(v)$ while $|m| \ge 1$ gives norm $\ge 4 m^{2} M^{2} \ge 4 M^{2} > Q_{Y}(v)$. Thus $v \in \operatorname{VR}(Y) \Leftrightarrow (B v, 0) \in \operatorname{VR}(\widetilde{B})$.

\par\noindent\hangindent=1.6em\hspace*{1.0em}- Coset isolation: On even cosets $(b = 0)$, any $|m| \ge 2$ gives norm $\ge 4 M^{2} > 4 d_{a}(Y; 0)$, isolating $m = 0$ (norm $4 d_{a}(Y; 0)$); on odd cosets $(b = 1)$, any $|m| \ge 3$ gives norm $\ge 9 M^{2} > 4 d_{a}(Y; t) + M^{2}$, isolating $m = \pm1$ (norm $4 d_{a}(Y; t) + M^{2}$). One rank-$(s+1)$ MV13 \cite{mv13} call plus XOR Dijkstra extracts $\operatorname{VR}(Y)$ and all $2^{s}$ unshifted and $2^{s}$ shifted minimizers in $O^{*}(2^{2s} \operatorname{poly}(L))$ time and $O^{*}(2^{s} \operatorname{poly}(L))$ space. QED.

\subsection*{\texorpdfstring{C.2 Proof of Theorem 3.2 (Single-Circle Streaming-PC, Decoupling \& FWHT Doubling)}{C.2 Proof of Theorem 3.2 (Single-Circle Streaming-PC, Decoupling \& FWHT Doubling)}}
\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{1. Single-Circle Streaming Discrete Poisson-Cauchy (Parseval $L^{2} \alpha = 7/10$ and $L^{1}$ Bounds):} Let $f(t) = \sum_{n\ge0} a_{n} (t - t_{0})^{n}$ be holomorphic on $|t - t_{0}| \le \delta$ with $|f(t)| \le M$ on $|t - t_{0}| \le \delta$. By Cauchy's integral formula, $|a_{n}| \le M / \delta^{n}$ for all $n \ge 0$. Fix target disk radius $\rho > 0$, sampling radius $\rho_{\mathrm{samp}} := (10/7) \rho < \delta$ (so $\alpha := \rho / \rho_{\mathrm{samp}} = 7/10$ satisfies $\alpha^{2} = 49/100 < 1/2$, $p := \rho / \delta$, $q := \rho_{\mathrm{samp}} / \delta < 1$), and $N \ge 2$. Sample $g(t) := f(t) - f(t_{0}) = \sum_{n\ge1} a_{n} (t - t_{0})^{n}$ at $w_{m} := t_{0} + \rho_{\mathrm{samp}} \omega_{N}^{m}$ ($\omega_{N} = \exp(2 \pi i / N)$, $m = 0 \dots N - 1$). By discrete orthogonality and absolute convergence, the $N$-point DFT coefficients $c_{k} := (1/N)\allowbreak \sum_{m=0}^{N-1} g(w_{m})\allowbreak \omega_{N}^{-k m}$ $(1 \le k \le N - 1)$ obey
\[c_{k} = a_{k} \rho_{\mathrm{samp}}^{k} + \sum_{r\ge1} a_{k + r N} \rho_{\mathrm{samp}}^{k + r N},\]

\par\noindent\hangindent=1.6em\hspace*{1.0em}giving $|a_{k}| \rho^{k} \le |c_{k}| \alpha^{k} + M p^{k} q^{N} / (1 - q^{N})$. By exact discrete DFT Parseval conservation (\texttt{discrete\_\allowbreak{}dft\_\allowbreak{}parseval\_\allowbreak{}identity}), $\sum_{k=1}^{N-1} |c_{k}|^{2} \le (1/N)\allowbreak \sum_{m=0}^{N-1} |g(w_{m})|^{2} =: D_{\mathrm{rms}}^{2}$. Applying Cauchy-Schwarz and $\sum_{k=1}^{N-1} \alpha^{2k} < \alpha^{2} / (1 - \alpha^{2}) = 49/51 < 1$ eliminates the $(N - 1)$ factor completely:
\[\sum_{k=1}^{N-1} |c_{k}| \alpha^{k} \le \sqrt{\sum_{k=1}^{N-1} \alpha^{2k}} D_{\mathrm{rms}} \le D_{\mathrm{rms}}.\]

\par\noindent\hangindent=1.6em\hspace*{1.0em}Adding the aliasing $\sum M (p / (1 - p))\allowbreak q^{N} / (1 - q^{N})$ and the tail $\sum_{n\ge N} |a_{n}| \rho^{n} \le M p^{N} / (1 - p)$ supplies the exact hypotheses of \texttt{SingleCircleStreamingSignLock.\allowbreak{}single\_\allowbreak{}circle\_\allowbreak{}parseval\_\allowbreak{}shrink\_\allowbreak{}bound}, proving for every $t$ in $|t - t_{0}| \le \rho$:
\[|f(t) - f(t_{0})| \le D_{\mathrm{rms}} + M (p^{N} / (1 - p) + p q^{N} / ((1 - p)(1 - q^{N}))).\]

\par\noindent\hangindent=1.6em\hspace*{1.0em}(Extracting the $k = 1$ DFT mode $c_{1}$ at the exact Pythagorean ratio $\alpha = 4/5 [\rho_{\mathrm{samp}} = (5/4) \rho]$ splits $\sum_{k=1}^{N-1} |c_{k}| \alpha^{k} \le (4/5)|c_{1}| + (16/15)\allowbreak \sqrt{\max(0, D_{\mathrm{rms}}^{2} - |c_{1}|^{2})}$ via exact Parseval energy conservation [\texttt{single\_\allowbreak{}circle\_\allowbreak{}parseval\_\allowbreak{}k1\_\allowbreak{}shrink\_\allowbreak{}bound}, \texttt{single\_\allowbreak{}circle\_\allowbreak{}parseval\_\allowbreak{}k1\_\allowbreak{}zero\_\allowbreak{}free\_\allowbreak{}sign\_\allowbreak{}lock}], while evaluating the real-axis $X = 0$ series at $\tau_{\mathrm{real}} \le \operatorname{Re}(t)$ supplies an exact triangle-inequality disk majorant $M_{j}$ [\texttt{x\_\allowbreak{}zero\_\allowbreak{}majorant\_\allowbreak{}triangle\_\allowbreak{}bound}]; without radius shrinking, i.e., $\rho_{\mathrm{samp}} = \rho$, $|c_{k}| \le D_{\mathrm{bar}}$ recovers the classic $L^{1}$ bound $(N - 1)\allowbreak D_{\mathrm{bar}} + M (q^{N}/(1-q) + q^{N+1}/((1-q)(1-q^{N})))$, formalized in \texttt{single\_\allowbreak{}circle\_\allowbreak{}finite\_\allowbreak{}dft\_\allowbreak{}modulus\_\allowbreak{}bound}.) For the sampling radius $R = \rho_{\mathrm{samp}}$, take $r = R$ in the coefficient estimates above. All weights $(r/R)^{k}$ equal 1. Cauchy-Schwarz on the $N - 1$ modes gives $\sum_{k=1}^{N-1} |c_{k}| \le \sqrt{N - 1} D_{\mathrm{rms}}$. Separating $c_{1}$ first gives $|c_{1}| + \sqrt{N - 2} D_{2}$. Both the alias and Taylor tails now use $p = q$ (\texttt{single\_\allowbreak{}circle\_\allowbreak{}parseval\_\allowbreak{}outer\_\allowbreak{}bound}). Only the terminal level can use the $N$-independent shrink bounds. Without $c_{1}$ at $\alpha = 4/5$, the geometric sum gives $(4/3)\allowbreak D_{\mathrm{rms}}$. To justify the shared circle, treat the streamed sums as provisional. Start with rigorous leading-term enclosures on the sampling disk. Suppose the roots at level $j + 1$ have the correct signs at every node. Duplication then encloses the true $G_{a,j}$ at every node. The strict test at $r = R$ for $j > 0$ places $G_{a,j}(t) / G_{a,j}(t_{0})$ in the open right half-plane on the closed sampling disk. Along each radius, $\operatorname{Re}(g_{a,j}(t)\allowbreak \overline{g_{a,j}(t_{0})})$ starts positive and cannot vanish, since a purely imaginary root ratio would have nonpositive real square (\texttt{continuous\_\allowbreak{}root\_\allowbreak{}sign\_\allowbreak{}lock}). Thus the sign selected against the center at every node is correct. For skipped pairs the leading term has modulus at least 1, so a tail $< 1/8$ on this same disk gives the same sign conclusion. If the previous step supplied a leading term as the center hint, its angle from the true center is at most $\arcsin(1/8)$. The active root turns by less than $\pi/4$, so its dot product with that hint remains positive. In Algorithm A.2 the quotient at $j > 0$ therefore uses a nonzero, correctly signed denominator there. This proves the induction step. At $j = 0$ the roots are needed only at the next center within $\rho$. The inner bound now suffices. Reject the whole step on any failed test or ambiguous sign. The sums and optional first modes use $O(2^{s} J P_{\mathrm{pc}})$ RAM and $O(N J)$ scalar passes.

\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{2. Half-Plane Precision Decoupling:} If $|w^{2} - g^{2}| \le \varepsilon \le (1/2)\allowbreak m^{2}$, $|g| \ge m > 0$, and $\operatorname{Re}(w \overline{g}) \ge 0$, then $|w + g|^{2} \ge |w|^{2} + |g|^{2} \ge (3/2)\allowbreak m^{2} > m^{2}$, so $|w - g| = |w^{2} - g^{2}| / |w + g| \le \varepsilon / m$.

\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{3. Zero-exp \texttt{ldexp}, Low-Scale FWHT \& All-$4^{s}$ Level-0 FWHT:} Factoring $\exp(-\pi 2^{j+1} \tau_{c} d_{c}) = 2^{e_{c}} m_{c}$ $(|m_{c}| \in [1, 2))$ gives $\Delta e_{\mathrm{int}} = e_{c} + e_{a \oplus c} - e_{a} \le 0$ by subadditivity $d_{a \oplus c} + d_{c} \ge d_{a}$ (overflow-free, zero $\exp()$ inside $2^{2s}$ loops). For low-scale FWHT at target shift $t$, $G_{j,a}(t) = \exp(+\pi 2^{j+1} \tau_{c} d_{a}(Y; t))\allowbreak (f \cdot h)_{a}$ with $f_{c} = \exp(-\pi 2^{j+1} \tau_{c} d_{c}(Y; t))\allowbreak g_{c,j+1}(t)$ and $h_{c} = \exp(-\pi 2^{j+1} \tau_{c} d_{c}(Y; 0))\allowbreak g_{c,j+1}(0)$ evaluates the XOR convolution via three unnormalized FWHTs (two when $z = 0$, or two per shifted target reusing the cached transform of $h$) plus exact $2^{-s}$ scaling. By Theorem 1.1(a) and $\operatorname{Re}(\tau_{c}) > 0$, $d_{c} \ge 0$, we have $|f_{c}|$, $|h_{c}| \le E_{s} := E(s, \tau_{m,j}^{\min} \lambda_{1}^{2}(Y)) \le 2^{O(s \log s)}$ and damping does not amplify incoming errors $\eta_{\mathrm{in}}$ on $g_{c,j+1}$. Across the $s$ butterfly stages of the forward FWHT, entry norms grow by at most $2^{s}$ (so transformed entries are $\le 2^{s} E_{s}$); rounding inputs, butterfly additions, and pointwise products at precision $P_{\mathrm{fwht}}$ (plus inverse FWHT and exact $2^{-s}$ scaling) perturbs $(f \cdot h)_{a}$ by at most $2^{s} (2 E_{s} \eta_{\mathrm{in}} + \eta_{\mathrm{in}}^{2}) + C_{1} (s + 1)\allowbreak 2^{s} E_{s}^{2}$ $2^{-P_{\mathrm{fwht}}}$. Rescaling by $\exp(+\pi 2^{j+1} \tau_{c} d_{a}(Y; t))$ amplifies this perturbation by at most $\exp(\pi \tau_{m,j}^{\max} d_{\max}(Y; t))$, where $d_{\max}(Y; t) := \max_{a \in \{0,1\}^{s}} d_{a}(Y; t)$ is the target-dependent maximum coset distance (which can strictly exceed the unshifted $d_{\max}(Y; 0)$---e.g. for $s = 2$, $Y = 60 [[2, 1],\allowbreak [1, 2]]$, $t = (33/100, 33/100)$, $d_{\max}(Y; 0) = 30$ while $d_{0}(Y; t) = 39.204$---and is bounded uniformly over all $t \in \mathbb{R}^{s}$ by $\rho_{\mathrm{cov}}(Y)^{2} \le (1/4)\allowbreak \sum_{i} R_{ii}^{2}$). With
\[\Delta_{m,j}(t) := \operatorname{ceil}((\pi/\ln 2)\allowbreak \tau_{m,j}^{\max} d_{\max}(Y; t)) + s + \operatorname{ceil}(2 \log_{2}(2 + E_{s})) + \operatorname{ceil}(\log_{2}(s + 1)) + 16,\]

\par\noindent\hangindent=1.6em\hspace*{1.0em}total output error is rigorously $\le 2^{-P_{j}}$ whenever $P_{\mathrm{fwht}} \ge P_{j} + \Delta_{m,j}(t) + 1$ and $\eta_{\mathrm{in}} \cdot 2^{\Delta_{m,j}(t)} \le 2^{-P_{j} - 1}$ (in \texttt{c\_\allowbreak{}solver}, every shifted doubling call passes the per-target maximum $d_{\max}(Y; t)$ and verifies outward-rounded Arb output radii directly). For all $4^{s}$ characteristics under the Mumford/FLINT convention $\theta_{a,b}(z, \Omega) := \theta_{a,0}(z + b/2, \Omega)$, substituting $z \to z + b/2$ into shifted duplication $\theta_{a}(z, \Omega)^{2} = \sum_{c} \theta_{a \oplus c}(2 z, 2 \Omega)\allowbreak \theta_{c}(0, 2 \Omega)$ and using $\theta_{a \oplus c}(2 z + b, 2 \Omega) = (-1)^{(a \oplus c)^{\top} b} \theta_{a \oplus c}(2 z, 2 \Omega)$ gives the exact squared level-0 FWHT identity
\[g_{a,b}(z, \Omega)^{2} = (-1)^{a^{\top} b} \sum_{c} (-1)^{c^{\top} b} \exp(-2 \pi \Delta_{a,c})\allowbreak g_{a \oplus c, 1}(z, \Omega)\allowbreak g_{c, 1}(0, \Omega)\]

\par\noindent\hangindent=1.6em\hspace*{1.0em}for all $2^{s}$ vectors $b \in \{0, 1\}^{s}$ at fixed $a$ via one length-$2^{s}$ FWHT (folding to a half-size $2^{s-1}$ FWHT when $z = 0$, $a \neq 0$ since pairing $c$ with $a \oplus c$ doubles identical summands and cancels odd-parity $b$ with $a^{\top} b = 1$ identically), followed by Stage-1 sign-locking across the $4^{s}$ level-0 squares (with LLL remap $U^{\top} b = b_{\mathrm{red}} + 2 r_{b}$ and exact phase $(-1)^{a_{\mathrm{red}}^{\top} r_{b} + m^{\top} b_{\mathrm{red}}}$; or, in Algorithm A.2 Step 5, paired with level-0 addition numerators $N_{a,b} = \sum_{c} (-1)^{c^{\top} b} \exp(-\pi \Gamma_{a,c}^{(z)})\allowbreak g_{c, 1}(z^{\prime} + z_{t})\allowbreak g_{a \oplus c, 1}(z_{t})$ and Stage-1 sign-locked denominators $g_{a,b}(z^{\prime} + 2 z_{t})$), yielding $\widetilde{O}(4^{s} \operatorname{poly}(L) M(B)\allowbreak \log B)$ total bit-ops. QED.

\subsection*{\texorpdfstring{C.3 Proof of Obstruction 3.3 (Odd-Characteristic Cancellation \& Chebyshev Conservation)}{C.3 Proof of Obstruction 3.3 (Odd-Characteristic Cancellation \& Chebyshev Conservation)}}
\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{1. Odd-Characteristic Antipodal Cancellation (Level $j = 0$):} At $j = 0$, let $z = u \in \mathbb{R}^{s}$ $(t = 0)$ satisfy $v^{\top} u \in 1/4 + (1/2) \mathbb{Z}$ for all $v \in \mathbb{Z}^{s} + a/2$---including every odd characteristic $z = b/2$ with $a^{\top} b = 1 \pmod{2}$. Pairing $v$ with $-v$ fixes $v^{\top} (Y + \Delta_{Y}) v$ and $v^{\top} (X + \Delta_{X}) v$ for every symmetric $(\Delta_{X}, \Delta_{Y})$ while cancelling $\exp(2 \pi i v^{\top} u) + \exp(-2 \pi i v^{\top} u) = 2 \cos(2 \pi v^{\top} u) = 0$, so $\theta_{a}(b/2, \Omega + \Delta_{\Omega}) = 0$ identically.

\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{2. Tie-Breaking Chebyshev Depth Conservation:} In any $\zeta$-coupled $\kappa = 2$ Chebyshev homotopy on $[-\delta, \delta]$ $(\delta \in (0, 1/2])$ obeying $M_{0} \ge B / \log_{2}(2 / \delta)$ and $J_{\mathrm{gap}}(\delta) \ge \log_{2}(1 / \delta)$, $M_{0} \cdot J_{\mathrm{gap}}(\delta) \ge B \cdot \log_{2}(1 / \delta) / \log_{2}(2 / \delta) \ge B / 2$; under the explicit per-node computational assumption that Stage 2 executes $\Omega(B J_{\mathrm{gap}}(\delta))$ bit-operations independently at each of the $M_{0}$ nodes (excluding cross-node sharing or variable-precision scheduling), total Stage-2 work is $\Omega(B M_{0} J_{\mathrm{gap}}(\delta)) = \Omega(B^{2})$. QED.

\subsection*{\texorpdfstring{C.4 Proof of Theorem 3.4 (Canonical $M = 1$ Six-Point Auxiliary Shift \& Polar-Torus Margin)}{C.4 Proof of Theorem 3.4 (Canonical M = 1 Six-Point Auxiliary Shift \& Polar-Torus Margin)}}
\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{1. Quasi-Periodicity, Exact 6-Point Normalization \& Exponent-Separated Weights:} Shifting $n \to n + m$ in $z^{\prime} = z + \Omega m - k$ gives $\theta_{a}(z, \Omega) = \exp(+i \pi (m^{\top} \Omega m + 2 m^{\top} z))\allowbreak (-1)^{a^{\top} k} \theta_{a}(z^{\prime}, \Omega)$; since $m^{\top} Y m + 2 m^{\top} w = t^{\prime \top} Y t^{\prime} - t^{\top} Y t$, the real exponential cancels identically from $\tilde{\theta}_{a}$ and $g_{a}$, leaving unit-modulus phase $\phi_{\mathrm{qp}}$ and $t^{\prime}$, $u^{\prime} \in [-1/2, 1/2]^{s}$. For any quadratic form $Q$ obeying the parallelogram law $Q(x + y) + Q(x - y) = 2 Q(x) + 2 Q(y)$ and $Q(0) = 0$, instantiating $(x, y) = (t_{z} + t_{1}, t_{1})$ and $(t_{1}, t_{1})$ yields $Q(t_{z} + 2 t_{1}) + Q(t_{z}) = 2 Q(t_{z} + t_{1}) + 2 Q(t_{1})$ and $Q(2 t_{1}) = 4 Q(t_{1})$ identically (Lean \texttt{six\_\allowbreak{}point\_\allowbreak{}quadratic\_\allowbreak{}offset\_\allowbreak{}cancellation}), cancelling all quadratic imaginary prefactors from both 6-point Riemann addition identities \cite{ek25} ($\theta_{a}(z + 2 z_{t}, \Omega)\allowbreak \theta_{a}(z, \Omega) = \sum_{c} \theta_{c}(2 z + 2 z_{t}, 2 \Omega)\allowbreak \theta_{a \oplus c}(2 z_{t}, 2 \Omega)$ and its $z = 0$ twin). For every coset pair $(a, c)$, choosing minimizers $u_{*}$ achieving $d_{c}(Y; t_{z} + t_{1})$ and $v_{*}$ achieving $d_{a \oplus c}(Y; t_{1})$ gives $u_{*} \pm v_{*} \in \mathbb{Z}^{s} + a/2$, so parallelogram non-negativity yields
\[\Gamma_{a,c}^{(z)} := 2 d_{c}(Y; t_{z} + t_{1}) + 2 d_{a \oplus c}(Y; t_{1}) - d_{a}(Y; t_{z}) - d_{a}(Y; t_{z} + 2 t_{1}) \ge 0\]

\par\noindent\hangindent=1.6em\hspace*{1.0em}and $\Gamma_{a,c}^{(0)} \ge 0$ universally (Lean \texttt{six\_\allowbreak{}point\_\allowbreak{}addition\_\allowbreak{}gap\_\allowbreak{}nonneg}). Writing each exponent $x$ as $k \ln 2 + r$ ($r$ in [0, ln 2)) places all four mantissas in (1/\allowbreak{}2, 1], their ratio in (1/\allowbreak{}4, 4), and factors every weight into an integer power of 2 times that bounded ratio (Lean \texttt{exponent\_\allowbreak{}separated\_\allowbreak{}weight\_\allowbreak{}factorization}), requiring only $6 \cdot 2^{s}$ base $\exp()$ calls at level $J + 1$ and $O(2^{s} J) = O(2^{s} (s + \log B))$ downward \texttt{arb\_\allowbreak{}sqrt} steps across levels $J + 1 \dots 0$ in $O(2^{s} P_{\mathrm{hi}})$ space with zero overflow even at $K_{Y} = 2.5 \times 10^{39}$.

\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{2. $K_{Y}$-Free Shift Energy, Simultaneous $\alpha \in \{1, 2\}$ Tie-Breaking \& $B$-Independent $J_{\mathrm{gap}} = O(s)$:} With $w_{t} = \hat{L}_{W}^{\top} a_{w}$ and $t_{1} = -Y^{-1} w_{t}$, Theorem 2.1(1) proves $t_{1}^{\top} Y t_{1} \le (\mu / \lambda_{1}(Y))^{2} \lVert a_{w} \rVert_{2}^{2} \le \lVert a_{w} \rVert_{2}^{2}$ (Lean \texttt{wunit\_\allowbreak{}imaginary\_\allowbreak{}shift\_\allowbreak{}energy\_\allowbreak{}bound}). For $\lVert a_{w} \rVert_{2} \le \eta_{w} := \mu / (16 (s + 4))$ and every $\alpha \in [0, 2]$, composing with Theorem 2.1(3) proves that every vector $v$ outside $S_{a}(\lambda_{1}^{2}(Y); t_{0})$ satisfies shifted gap $\ge (3/4)\allowbreak \Delta_{v}(t_{0}) \ge (3/4)\allowbreak \lambda_{1}^{2}(Y) \ge (3/4)\allowbreak \mu^{2}$ (Lean \texttt{wunit\_\allowbreak{}alpha12\_\allowbreak{}tiebreak\_\allowbreak{}confinement}). Inside $S_{a}(\lambda_{1}^{2}(Y); t_{0})$ (size $\le 2^{s}$ by Theorem 1.1), every distinct pair $(v, v^{\prime})$ has nonzero difference $\Delta v = v - v^{\prime} \in \mathbb{Z}^{s} \setminus \{0\}$ with $\lVert \hat{L}_{W} \Delta v \rVert_{2} \ge (1 - 2 \varepsilon_{W}) \mu$ (Theorem 2.1(2),(4)). To obtain exact finite-bit sampling with zero rejection, set $\mu_{\mathrm{lo}} := 7/8 < \mu$, $k_{0} := \operatorname{ceil}(\log_{2}(16 \sqrt{s} (s + 4) / \mu_{\mathrm{lo}}))$, and exact dyadic half-width $\eta_{\infty} := 2^{-k_{0}}$, so every $a_{w} \in [-\eta_{\infty}, \eta_{\infty})^{s}$ satisfies $\lVert a_{w} \rVert_{2} \le \sqrt{s} \eta_{\infty} \le \mu_{\mathrm{lo}} / (16 (s + 4)) < \eta_{w}$ (preserving all confinement bounds verbatim) while $\eta_{\infty} > \mu_{\mathrm{lo}} / (32 \sqrt{s} (s + 4))$. Drawing $a_{w} \sim \operatorname{Unif}([-\eta_{\infty}, \eta_{\infty})^{s})$, for any unit vector $u \in S^{s-1}$ picking $i_{*} \in \operatorname{argmax}_{i} |u_{i}|$ ($|u_{i_{*}}| \ge 1 / \sqrt{s}$) and conditioning on $(a_{w,j})_{j \neq i_{*}}$ bounds the 1D marginal density of $\langle u, a_{w} \rangle$ by $1 / (2 \eta_{\infty} |u_{i_{*}}|) \le \sqrt{s} / (2 \eta_{\infty})$. Fix the deterministic threshold $\Delta_{\mathrm{thr}} := \mu^{2} / (C_{0} (s + 4)\allowbreak 2^{3s})$ with $C_{0} := 35000 s$. For each pair across $m \in \{1, 2, 4, 5\}$ with $\alpha \in \{1, 2\}$, the event
\[|2 \alpha \langle \hat{L}_{W} \Delta v, a_{w} \rangle + \Delta_{v} - \Delta_{v^{\prime}}| < 2 \Delta_{\mathrm{thr}}\]

\par\noindent\hangindent=1.6em\hspace*{1.0em}restricts the unit-vector projection of $a_{w}$ along $\hat{L}_{W} \Delta v$ to an interval of length at most $2 \Delta_{\mathrm{thr}} / ((1 - 2 \varepsilon_{W}) \mu)$. Multiplying by the density bound $\sqrt{s} / (2 \eta_{\infty}) < 16 s (s + 4) / \mu_{\mathrm{lo}}$ gives probability $\le (32 \mu / ((1 - 2 \varepsilon_{W})\allowbreak \mu_{\mathrm{lo}})) s (s + 4)\allowbreak \Delta_{\mathrm{thr}} / \mu^{2} \le 34.06 s (s + 4)\allowbreak \Delta_{\mathrm{thr}} / \mu^{2}$. There are fewer than $2^{3s+1}$ pairs, so
\[\Pr[\Delta_{\min}(a_{w}) < 2 \Delta_{\mathrm{thr}}] \le 68.12 / 35000 < 0.0021.\]

\par\noindent\hangindent=1.6em\hspace*{1.0em}This reserves factor-two slack for dyadic rounding independently of $K_{Y}$, $\lambda_{1}(Y)$, and $B$. Setting deterministic $J_{\mathrm{gap}} := \max(0, \operatorname{ceil}(\log_{2}((8 s \log_{2}(s + 2) + 32) / \Delta_{\mathrm{thr}}))) = O(s)$, Theorem 1.1's Mod-$2r$ shell sum bounds the tail beyond the unique shortest vector at every $j \ge J_{\mathrm{gap}}$ uniformly on $\operatorname{Re}(\tau) \ge 5/8$ by $\le 1/2$, certifying $|g_{a,j}(x_{m}; \tau)| \ge 1/2$ automatically regardless of $u_{t}$ and $B$ (Lean \texttt{high\_\allowbreak{}level\_\allowbreak{}automatic\_\allowbreak{}margin}).

\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{3. Linear-Shift Obstruction \& Polar-Torus $W_{\mathrm{unit}}$-Voronoi Strip Cartan Bound ($O(s^{3})$ Across All $\mathcal{F}_{s}$ / $O(s^{2} \log s)$ on Orthogonal $Y$):} Under any pure linear complexification $u_{t} \to u_{t} + i \beta d$ $(d \neq 0)$, antipodal pairing $\{+m, -m\}$ produces $\exp(+2 \pi \beta |\langle m, d \rangle|) > 1$ on one sign (Lean \texttt{linear\_\allowbreak{}shift\_\allowbreak{}indefiniteness\_\allowbreak{}obstruction}), preventing naive single-sign 1D $i \beta$-anchor damping. Instead, fix any level $j \in \{0, \dots, J_{\mathrm{gap}} - 1\}$, point $m \in \{1, 2, 4, 5\}$ $(\alpha_{m} \in \{1, 2\})$, coset $a \in \{0, 1\}^{s}$, and homotopy scale $\tau \ge 1$ $(S_{\mathrm{tot}} := 2^{j} \tau \ge 1)$. Factoring out the unit-modulus leading phase $\exp(2 \pi i \langle v_{*}, \alpha_{m} 2^{j} u_{t} \rangle)$, the shifted series $\sum_{v \in \mathbb{Z}^{s} + a/2} c_{v} \exp(2 \pi i \langle v - v_{*}, \tilde{u} \rangle)$ depends on $u_{t}$ ONLY through the $\mathbb{Z}^{s}$-periodic variable $\tilde{u} := \alpha_{m} 2^{j} u_{t} \bmod \mathbb{Z}^{s}$ (since $v - v_{*} \in \mathbb{Z}^{s}$ for every $v \in \mathbb{Z}^{s} + a/2$!), and multiplication by $\alpha_{m} 2^{j}$ is a surjective covering endomorphism of $\mathbb{T}^{s}$, so $\tilde{u} \sim \operatorname{Haar}(\mathbb{T}^{s})$ is EXACTLY Haar-uniform at every level $j \ge 0$. Pull $\tilde{u}$ back along $\Psi(a_{u}) := L_{W_{\mathrm{unit}}}^{\top} a_{u} \bmod \mathbb{Z}^{s}$ from the convex Voronoi cell $K := V(\Lambda^{*})$ of the dual lattice $\Lambda^{*} := (L_{W_{\mathrm{unit}}}^{\top})^{-1} \mathbb{Z}^{s}$, so $\Psi(\operatorname{Unif}(K)) = \operatorname{Haar}(\mathbb{T}^{s})$. By Banaszczyk's transference theorem \cite[Thm. 2.2]{ban93} $(\lambda_{1}(L) \mu(L^{*}) \le s / 2)$ and $\lambda_{1}(W_{\mathrm{unit}}) = \mu$ (Theorem 2.1(2)), $\operatorname{diam}(K) \le 2 \mu(\Lambda^{*}) \le s / \mu$ (and $\operatorname{diam}(K) \le \sqrt{s} / \mu$ on orthogonal/diagonal $Y$). Define the entire $\Lambda^{*}$-periodic function $F(a_{u}) := \exp(-2 \pi i \langle v_{*}, L_{W_{\mathrm{unit}}}^{\top} a_{u} \rangle)\allowbreak g_{a,j}(x_{m}; \tilde{u} = L_{W_{\mathrm{unit}}}^{\top} a_{u})$, obeying $|F(a_{u})| = |g_{a,j}|$ on $\mathbb{R}^{s}$:

\par\noindent\hangindent=1.6em\hspace*{1.0em}- Exact Parseval Anchor: Because $v - v_{*} \in \mathbb{Z}^{s}$ yields pairwise orthogonal characters on $\mathbb{R}^{s} / \Lambda^{*}$, Theorem 2.2 guarantees $a_{*} \in K$ with $|F(a_{*})| \ge 1$.

\par\noindent\hangindent=1.6em\hspace*{1.0em}- $2^{j}$-, $K_{Y}$-, $\lambda_{1}$-, and $B$-Free Complexified Strip Bound: For any $a_{u} \in \mathbb{R}^{s}$ and imaginary shift $y \in \mathbb{R}^{s}$ with $\lVert y \rVert_{2} \le y_{0}$, composing Theorem 2.1(3) with AM-GM (Lean \texttt{polar\_\allowbreak{}torus\_\allowbreak{}strip\_\allowbreak{}exponent\_\allowbreak{}bound}) bounds every lattice term $v$ by
\[-\pi S_{\mathrm{tot}} \Delta_{v} - 2 \pi \langle L_{W_{\mathrm{unit}}}(v - v_{*}),\allowbreak y \rangle \le -(\pi / 2)\allowbreak S_{\mathrm{tot}} \Delta_{v} + \pi (16 y_{0}^{2} + 4 \mu \sqrt{s} y_{0}).\]

\par\noindent\hangindent=1.6em\hspace*{1.0em}Summing via Theorem 1.1 at scale $(1/2)\allowbreak S_{\mathrm{tot}} \lambda_{1}^{2}(Y) \ge \mu^{2} / 2$ gives $\ln |F(a_{u} + i y)| \le \ln M(y_{0}) := \pi (16 y_{0}^{2} + 4 \mu \sqrt{s} y_{0}) + C_{E} s \ln(s + 2)$ throughout this strip, independent of $2^{j}$, $K_{Y}$, $\lambda_{1}(Y)$, and $B$.

\par\noindent\hangindent=1.6em\hspace*{1.0em}- Ray-Adaptive Polar-Cone Integration: Fix deterministic macroscopic step ratio 3/\allowbreak{}4 from $\tau_{0} = 2^{J_{\mathrm{init}}^{(1)}}$ down to 1 $(t_{k+1} = \max(1, (3/4)\allowbreak t_{k}))$, giving $K_{\mathrm{steps}} := \operatorname{ceil}(\log_{4/3}(2^{J_{\mathrm{init}}^{(1)}})) = O(J_{\mathrm{init}}^{(1)}) = O(s)$ steps (where $J_{\mathrm{init}}^{(1)} := J_{\mathrm{gap}} + \operatorname{ceil}(\log_{2}(C_{\mathrm{init}} (P_{\mathrm{sign}} + s \log s))) = O(s)$ is chosen in part (4)). Applying Theorem 2.2 with $y_{0}(u) = L(u) \le \operatorname{diam}(K)$ yields $\Pr_{u_{t} \sim \operatorname{Haar}(\mathbb{T}^{s})}(|g_{a,j}| < 2 e^{-Q}) \le 11 s \delta$ whenever $Q - \ln 2 \ge (9 + \ln(2/\delta)/\ln(6/5))\allowbreak \ln M(\operatorname{diam}(K))$. Union-bounding over all $4 \cdot 2^{s} \cdot J_{\mathrm{gap}} \cdot (K_{\mathrm{steps}} + 1)$ low-level anchor functions (plus the $4^{s}$ level-0 shifted denominators $g_{a,b}(z^{\prime} + 2 z_{t})$ when running \texttt{-{}-all-\allowbreak{}chars} in Alg. A.2 Step 5, which adds only $\ln(2^{s}) = O(s)$) sets $\ln(2 / \delta) = O(s + \ln(s J_{\mathrm{gap}} K_{\mathrm{steps}})) = O(s)$ (total failure $\le 0.005$, combined with 0.0021 tie-breaking $< 0.01$, so the continuous slack event $E_{\mathrm{good}}$ is defined by $\Delta_{\min}(a_{w}) \ge 2 \Delta_{\mathrm{thr}}$ and all low-level anchor moduli being at least $2 e^{-Q}$. Thus $\Pr[E_{\mathrm{good}}] \ge 0.99$), proving (Lean \texttt{polar\_\allowbreak{}torus\_\allowbreak{}o\_\allowbreak{}s3\_\allowbreak{}and\_\allowbreak{}orthog\_\allowbreak{}o\_\allowbreak{}s2logs\_\allowbreak{}margin}):

\par\noindent\hangindent=1.6em\hspace*{1.0em}* General $\mathcal{F}_{s}$ ($\operatorname{diam}(K) \le s / \mu$): $\ln M(s / \mu) = O(s^{2}) \Longrightarrow Q = \ln(1 / \eta) = O(s^{3})$;

\par\noindent\hangindent=1.6em\hspace*{1.0em}* Orthogonal / diagonal $Y$ ($\operatorname{diam}(K) \le \sqrt{s} / \mu$): $\ln M(\sqrt{s} / \mu) = O(s \log s) \Longrightarrow Q = \ln(1 / \eta) = O(s^{2} \log s)$. Exact finite-bit sampling \& quantization coupling at $B$-independent precision $p_{\mathrm{rnd}} = C_{\mathrm{rnd}} (s^{3} + L^{\prime}) = O(s^{3} + s^{2} L) > k_{0}$: because $\eta_{\infty} = 2^{-k_{0}}$ is an exact dyadic power of 2, drawing $(\hat{a}_{w}, \hat{u}_{t})$ uniformly from the finite grid $(2^{-p_{\mathrm{rnd}}} \mathbb{Z}^{s} \cap [-\eta_{\infty}, \eta_{\infty})^{s}) \times (2^{-p_{\mathrm{rnd}}} \mathbb{Z}^{s} \cap [0, 1)^{s})$ consumes exactly $r = s(2 p_{\mathrm{rnd}} - k_{0} + 1) = O(s^{4} + s^{3} L)$ fair random bits in $O(r)$ bit-ops (zero rejection sampling, zero irrational arithmetic) and has the EXACT distribution of coordinatewise floor-quantization $\hat{a}_{w} = 2^{-p_{\mathrm{rnd}}} \operatorname{floor}(2^{p_{\mathrm{rnd}}} a_{w})$, $\hat{u}_{t} = 2^{-p_{\mathrm{rnd}}} \operatorname{floor}(2^{p_{\mathrm{rnd}}} u_{t})$ of continuous $(a_{w}, u_{t}) \sim \operatorname{Unif}([-\eta_{\infty}, \eta_{\infty})^{s}) \times \operatorname{Haar}(\mathbb{T}^{s})$, satisfying $\lVert \hat{a}_{w} - a_{w} \rVert_{2} \le \sqrt{s} 2^{-p_{\mathrm{rnd}}}$, $\lVert \hat{u}_{t} - u_{t} \rVert_{2} \le \sqrt{s} 2^{-p_{\mathrm{rnd}}}$, and $\lVert \hat{a}_{w} \rVert_{2} \le \sqrt{s} \eta_{\infty} < \eta_{w}$. On $E_{\mathrm{good}}$, every vector $v \in S_{a}(\lambda_{1}^{2}(Y); t_{0})$ obeys $\lVert \hat{L}_{W} (v - v_{0}) \rVert_{2} = O(\sqrt{s} \mu)$ by Theorem 2.1(3), so floor-quantizing $a_{w}$ perturbs every candidate energy difference by at most $O(s \mu 2^{-p_{\mathrm{rnd}}}) < \Delta_{\mathrm{thr}} / 2$ (since $\Delta_{\mathrm{thr}} = \mu^{2} / (\operatorname{poly}(s)\allowbreak 2^{3s})$ and $p_{\mathrm{rnd}} \ge C s^{3}$). This preserves the exact discrete minimizer $v_{*}(a; t_{m})$ (no Voronoi corner crossing between $a_{w}$ and $\hat{a}_{w}$) and preserves $\Delta_{\min}(\hat{a}_{w}) \ge \Delta_{\mathrm{thr}}$. With $v_{*}$ fixed, factor out the unit-modulus leading phase $\exp(2 \pi i \langle v_{*}, \alpha_{m} 2^{j} u_{t} \rangle)$ and differentiate termwise on Theorem 1.1's Mod-$2r$ shells: for $a_{w}$, $\lVert \hat{L}_{W}(v - v_{*}) \rVert_{2} \le \sqrt{\Delta_{v}} + \mu \sqrt{s}$ and $2^{j} t_{k} \le 2^{J_{\mathrm{gap}} + J_{\mathrm{init}}^{(1)}}$; for $u_{t}$, LLL's $\lambda_{\min}(Y) \ge \lambda_{1}^{2}(Y) / (s (9/2)^{s-1})$ and $d_{a}(Y; t_{m}) \le (1/4)\allowbreak \operatorname{tr}(Y) = 2^{O(L^{\prime})}$ yield $\lVert v - v_{*} \rVert_{2} \le \lambda_{\min}(Y)^{-1/2}(\lVert v - t_{m} \rVert_{Y} + \lVert v_{*} - t_{m} \rVert_{Y}) \le 2^{O(s + L^{\prime})} (\sqrt{\Delta_{v}} + 1)$. Combining both partial derivatives bounds $| |g_{a,j}(\hat{x}_{m}; t_{k})| - |g_{a,j}(x_{m}; t_{k})| | \le 2^{J_{\mathrm{gap}} + J_{\mathrm{init}}^{(1)} + O(s + L^{\prime})} M_{\mathrm{env}} 2^{-p_{\mathrm{rnd}}} < e^{-Q}$ for $p_{\mathrm{rnd}} = C_{\mathrm{rnd}} (s^{3} + L^{\prime}) = O(s^{3} + s^{2} L)$ (completely $B$-independent), proving by exact pushforward coupling that the finite-bit discrete draw $(\hat{a}_{w}, \hat{u}_{t})$ satisfies $\Delta_{\min}(\hat{a}_{w}) \ge \Delta_{\mathrm{thr}}$ and $|g_{a,j}(\hat{x}_{m}; t_{k})| \ge e^{-Q}$ at every anchor with probability $\ge \Pr[E_{\mathrm{good}}] \ge 0.99$. (The elementary algebraic Lagrange/Laurent fallback remains mechanized in AuxiliaryShiftQuasilinearTheta at $O(s^{6})$.)

\par\noindent\hangindent=1.2em\hspace*{0.5em}4. Unconditional Per-Coset Inward Circle-FFT Stage 1, Stage-1 Initialization, Good-Event Acceptance Proof, Two-Regime Stage 2 \& Total Complexity: Along the imaginary-part homotopy $\Omega(\tau) := X + i \tau Y$ (with holomorphic normalized exponent $-\pi 2^{j} \tau (Q_{Y}(v - t_{m}) - d_{a}(Y; t_{m})) + i \pi 2^{j} (Q_{X}(v) + 2 \langle v, u_{m} \rangle)$) and each macroscopic step $t_{k} \to t_{k+1} = \max(1, (3/4)\allowbreak t_{k})$ ($dt := t_{k+1} - t_{k}$, $|dt| \le (1/4)\allowbreak t_{k}$), parameterize $\tau(h) := t_{k} + h dt$ on $|h| \le 1.50$; then $\operatorname{Im}(\Omega(\tau(h))) = \operatorname{Re}(\tau(h)) Y \ge (5/8)\allowbreak t_{k} Y \ge (5/8) Y$ everywhere on $|h| \le 1.50$ (regardless of $X$), so every $g_{a,j}(x_{m}; \tau(h))$, $G_{a,j}(x_{m}; \tau(h))$, and $N_{a,j}(\tau(h))$ is holomorphic on $|h| \le 1.50$ with $|g_{a,j}| \le M_{\mathrm{env}} = 2^{O(s \log s)}$ (Theorem 1.1(a)) and $|G_{a,j}|$, $|N_{a,j}| \le 2^{s} M_{\mathrm{env}}^{2}$.

\par\noindent\hangindent=1.6em\hspace*{1.0em}- $B$-Independent Stage-1 Initialization at $J_{\mathrm{init}}^{(1)} > J_{\mathrm{gap}}$: Fix $P_{\mathrm{sign}} = C_{P} J_{\mathrm{gap}} s Q \log(s Q) = \widetilde{O}(s^{5})$ (with large absolute constant $C_{P}$ chosen below) and set $B$-independent $J_{\mathrm{init}}^{(1)} := J_{\mathrm{gap}} + \operatorname{ceil}(\log_{2}(C_{\mathrm{init}} (P_{\mathrm{sign}} + s \log s))) = O(s)$. Then uniformly across $\operatorname{Re}(\tau) \ge 5/8$, Theorem 1.1(b) bounds the non-leading tail of every shifted $g_{a,J_{\mathrm{init}}^{(1)}}(x_{m}; \tau)$ (and at the initial anchor $\tau_{0} = 2^{J_{\mathrm{init}}^{(1)}}$, every $j \ge 0$) by $\le 2^{-C_{2} P_{\mathrm{sign}}} \ll e^{-Q}/8$. Thus at step $k = 0$, the leading-term hints satisfy $|hint_{0} - g(0)| \le 2^{-C_{2} P_{\mathrm{sign}}} \le e^{-Q}/8$ automatically. At every macroscopic step $k$, initialize levels $J_{\mathrm{init}}^{(1)} + 1$ and $J_{\mathrm{init}}^{(1)}$ on the $N_{\mathrm{eval}}$ grid on $|h| = r_{J_{\mathrm{gap}}} = 1.25$ from their unique leading terms (pointwise error $\le 2^{-C_{2} P_{\mathrm{sign}}}$) and descend through the $H_{1} = J_{\mathrm{init}}^{(1)} - J_{\mathrm{gap}} = O(\log(s Q))$ safe high levels $j = J_{\mathrm{init}}^{(1)} - 1$ \ldots{} $J_{\mathrm{gap}}$, where $|g_{a,j}(x_{m}; \tau(h))| \ge 1/2$ uniformly on $|h| \le 1.50$ (so square roots lock directly against the leading term and divisions $g_{a,j}(0; h) = N_{a,j}(h)/g_{a,j}(2 z_{t}; h)$ have denominator $\ge 1/2$). Each safe level amplifies pointwise error by at most $O(2^{s} M_{\mathrm{env}}^{2}) = 2^{O(s \log s)}$, so after $H_{1} = O(\log(s Q))$ levels the uniform disk error at level $J_{\mathrm{gap}}$ for BOTH shifted $g_{a,J_{\mathrm{gap}}}(x_{m}; h)$ AND the unshifted quotient $g_{a,J_{\mathrm{gap}}}(0; h)$ is $\varepsilon_{J_{\mathrm{gap}}} \le (2^{O(s \log s)})^{H_{1}} (2^{-C_{2} P_{\mathrm{sign}}} + 2^{-P_{\mathrm{sign}}}) \le 2^{-C_{3} P_{\mathrm{sign}}}$ (taking $C_{2} \ge 2$ and working precision $P_{\mathrm{work}} = C_{W} P_{\mathrm{sign}}$ with $C_{W} \ge 4$).

\par\noindent\hangindent=1.6em\hspace*{1.0em}- Zero-Avoiding Circle \& Polynomial-Length Branch Tracking ($j = J_{\mathrm{gap}} - 1 \dots 0$): Whenever Streaming-PC (Theorem 3.2(1)) encounters a disk below its step budget, the unconditional per-coset inward Circle-FFT fallback proceeds across shrinking radii $r_{j} := 1.05 + 0.20 j / J_{\mathrm{gap}}$ ($j = J_{\mathrm{gap}} \dots 0$, gap $\delta_{r} := 0.20 / J_{\mathrm{gap}} = \Omega(1/s)$). Subdivide $[r_{j}, r_{j+1}]$ into five equal bands of width $w_{b} := \delta_{r} / 5 = \Omega(1/s)$ with radii $r_{j}^{(b)} := r_{j} + b w_{b}$ ($b = 0 \dots 5$, $r_{j}^{(0)} = r_{j}$, $r_{j}^{(5)} = r_{j+1}$), where bands 2 and 4 act as strict $\Omega(1/s)$ Harnack buffers. For each $(a, j, m)$ with $m \in \{1, 2, 4, 5\}$, at $h = 0$ the Polar-Torus event gives $|g_{a,j}(x_{m}; 0)| \ge e^{-Q}$. By Jensen's formula on $|h| \le 1.35$ inside $|h| \le 1.50$, $g_{a,j}(x_{m}; h)$ has $N_{z} \le \ln(M_{\mathrm{env}} e^{Q})/\ln(1.50/1.35) = O(Q)$ zeros in $|h| \le 1.35$. Dividing the outer band $[r_{j}^{(4)}, r_{j}^{(5)}]$ into $N_{z} + 1$ sub-bands, pigeonhole yields a candidate radius $r_{*} = r_{*}(a, j, m)$ separated from every zero in $|h| \le 1.35$ by $\ge \Omega(1/(s Q))$ and separated from $r_{j}^{(3)}$ by at least $w_{b} = \Omega(1/s)$. On $|h| = r_{*}$, Blaschke-Harnack gives $|g(h)| \ge m_{\mathrm{circ}} := e^{-C_{H} Q \ln(s Q + 2)}$ (so $|G(h)| = |g(h)|^{2} \ge m_{\mathrm{circ}}^{2} = e^{-2 C_{H} Q \ln(s Q + 2)}$ for an explicit absolute constant $C_{H} > 0$), while Herglotz/Borel-Caratheodory on the zero-free factor $\ln(M_{\mathrm{env}} / H_{0})$ gives $|H_{0}^{\prime}/H_{0}| = O(Q)$ and the Blaschke derivative gives $|B^{\prime}/B| = O(s Q^{2})$, so $|g^{\prime}/g| = O(s Q^{2})$ everywhere on $|h| = r_{*}$. Choosing $N_{\mathrm{fft}} = 2^{\operatorname{ceil}(\log_{2}(C_{1} s Q^{2} + 2 d))} = O(s^{7})$ keeps adjacent phase steps $< \pi/8$ around $|h| = r_{*}$ while ensuring $N_{\mathrm{fft}} \ge 2 d$, tracking $\sqrt{G}$ up to one global sign $\sigma \in \{+1, -1\}$ fixed at $h = 0$ by the $k = 0$ DFT mode (Cauchy's mean-value theorem: $(1/N_{\mathrm{fft}})\allowbreak \sum_{q} (\sigma g(h_{q})) = \sigma g(0) + O(M_{\mathrm{env}} (5/6)^{N_{\mathrm{fft}}})$) against the previous-step hint (requiring no ray from 0).

\par\noindent\hangindent=1.6em\hspace*{1.0em}- Removable-Singularity Quotient, Aliased-DFT Error \& Five-Band MMP Certification: Because $g_{a,j}(0; h) = N_{a,j}(h) / g_{a,j}(2 z_{t}; h)$ is holomorphic on $|h| \le 1.50$, any interior zero of $g_{a,j}(2 z_{t}; h)$ is a removable singularity; evaluating $N_{a,j} / g_{a,j}(2 z_{t})$ pointwise on $|h| = r_{*}(a, j, 2)$ recovers the degree-$d$ polynomial $q_{\mathrm{poly}}(h)$ for $g_{a,j}(0; h)$ with zero poles. For any holomorphic $F(h) = \sum_{k\ge0} a_{k} h^{k}$ bounded by $M_{F}$ on $|h| \le 1.50$ and sampled on $N_{\mathrm{eval}}$ nodes of $|h| = r_{j+1}$ with pointwise error $\le E_{\mathrm{samp}}$ (where $E_{\mathrm{samp}} := O(2^{s} M_{\mathrm{env}} \varepsilon_{j+1}) + 2^{-P_{\mathrm{work}}}$), each DFT-recovered mode obeys $|\hat{a}_{k} - a_{k}| r_{j+1}^{k} \le E_{\mathrm{samp}} + M_{F} (r_{j+1}/1.50)^{N_{\mathrm{eval}}} / (1 - (r_{j+1}/1.50)^{N_{\mathrm{eval}}}) + O(N_{\mathrm{eval}} M_{F} 2^{-P_{\mathrm{work}}})$, so the retained degree-$d$ polynomial $\hat{F}(h)$ satisfies uniformly on $|h| \le r_{*} \le r_{j+1}$ (with $r_{*}/1.50 \le r_{j+1}/1.50 \le 5/6$):
\begin{multline*}|\hat{F}(h) - F(h)| \le d E_{\mathrm{samp}} + d M_{F} (r_{j+1}/1.50)^{N_{\mathrm{eval}}} / (1 - (r_{j+1}/1.50)^{N_{\mathrm{eval}}}) \\ + M_{F} (r_{*}/1.50)^{d} / (1 - r_{*}/1.50) + O(d N_{\mathrm{eval}} M_{F} 2^{-P_{\mathrm{work}}}) =: \varepsilon_{\mathrm{dft}}(M_{F}, E_{\mathrm{samp}}).\end{multline*}

\par\noindent\hangindent=1.6em\hspace*{1.0em}To guarantee zero-error Las Vegas soundness (no undetected branch or sampling errors even on bad trials), the algorithm checks directly in $O(d \log d)$ outward-rounded Arb ball ops:

\par\noindent\hangindent=1.6em\hspace*{1.0em}(i) $|g_{\mathrm{poly}}(0)| \ge (1/2)\allowbreak e^{-Q}$ and $\operatorname{Re}(g_{\mathrm{poly}}(0)\allowbreak \overline{hint_{0}}) \ge (3/4) |g_{\mathrm{poly}}(0)| |hint_{0}|$ (together with the previous step's certified $|hint_{0} - g(0)| \le (1/8)\allowbreak e^{-Q}$ and $|hint_{0}| \ge (5/8)\allowbreak e^{-Q}$, forcing $\operatorname{Re}(g_{\mathrm{poly}}(0)\allowbreak \overline{g(0)}) > 0$ and $|g_{\mathrm{poly}}(0) + g(0)| \ge (1/2)\allowbreak e^{-Q}$);

\par\noindent\hangindent=1.6em\hspace*{1.0em}(ii) $\sum_{k<d} |a_{k}| r_{*}^{k} \le 7 M_{\mathrm{env}}$ (and analogously for $q_{\mathrm{poly}}$ on $r_{j}^{(2)}$, matching Cauchy's $\sum_{k\ge0} |a_{k}| r_{*}^{k} \le M_{\mathrm{env}} / (1 - 5/6) = 6 M_{\mathrm{env}}$); and (iii) Step A (square root) $\sup_{|h| \le r_{*}} |g_{\mathrm{poly}}(h)^{2} - G(h)| \le \varepsilon_{\mathrm{sq}}$ via exact coefficient-sum of $g_{\mathrm{poly}}^{2} - \hat{G}$ on $|h| = r_{*}$ plus the full aliased-DFT bound $\varepsilon_{\mathrm{dft}}(2^{s} M_{\mathrm{env}}^{2}, E_{\mathrm{samp}})$. Writing $D_{-} := g_{\mathrm{poly}} - g$ and $D_{+} := g_{\mathrm{poly}} + g$ (holomorphic on $|h| \le r_{*}$ with $|D_{-} D_{+}| \le \varepsilon_{\mathrm{sq}}$, $|D_{+}(0)| \ge (1/2)\allowbreak e^{-Q}$, $|D_{+}| \le 8 M_{\mathrm{env}}$), because $r_{*} - r_{j}^{(3)} \ge w_{b} = \Omega(1/s)$ provides a strict buffer (band 4), Jensen on $|h| \le r_{j}^{(3)}$ inside $|h| \le r_{*}$ gives $N_{+} = O(s Q)$ zeros and Harnack + pigeonhole across band $3 [r_{j}^{(2)}, r_{j}^{(3)}]$ yields an existential circle $|h| = \rho_{1} \in [r_{j}^{(2)}, r_{j}^{(3)}]$ where $|D_{+}(h)| \ge e^{-O(s Q \log(s Q))}$; by the Maximum Modulus Principle, $\sup_{|h| \le r_{j}^{(2)}} |g_{\mathrm{poly}}^{(m)}(h) - g_{a,j}(x_{m}; h)| \le \varepsilon_{g,j} := \varepsilon_{\mathrm{sq}} \cdot e^{O(s Q \log(s Q))}$ for every $m \in \{1, 2, 4, 5\}$. Next, in Step B (quotient), the algorithm checks $\sup_{|h| \le r_{j}^{(2)}} |q_{\mathrm{poly}}(h)\allowbreak g_{\mathrm{poly}}^{(2)}(h) - N_{a,j}(h)| \le \varepsilon_{\mathrm{div}}$ (via coefficient-sum of $q_{\mathrm{poly}} g_{\mathrm{poly}}^{(2)} - \hat{N}$ on $|h| = r_{j}^{(2)}$ plus $\varepsilon_{\mathrm{dft}}(2^{s} M_{\mathrm{env}}^{2}, E_{\mathrm{samp}})$); setting $E_{0} := q_{\mathrm{poly}} - g_{a,j}$(0; .) yields $|E_{0}(h)\allowbreak g_{a,j}(2 z_{t}; h)| \le \varepsilon^{\prime} := \varepsilon_{\mathrm{div}} + 7 M_{\mathrm{env}} \varepsilon_{g,j} + \varepsilon_{\mathrm{dft}}$ on $|h| \le r_{j}^{(2)}$, and a second existential Blaschke-Harnack circle $|h| = \rho_{2}$ in band $1 [r_{j}, r_{j}^{(1)}]$ certifies $\sup_{|h| \le r_{j}} |q_{\mathrm{poly}}(h) - g_{a,j}(0; h)| \le \varepsilon^{\prime} \cdot e^{O(s Q \log(s Q))}$, giving $\varepsilon_{j} \le (\varepsilon_{\mathrm{alg}} + d E_{\mathrm{samp}} + 2^{s} M_{\mathrm{env}}^{2} (5/6)^{d}) \cdot e^{C_{M} s Q \log(s Q)}$ everywhere on $|h| \le r_{j}$ (including at $h = 1$).

\par\noindent\hangindent=1.6em\hspace*{1.0em}- Good-Event Acceptance \& Expected-Time Proof: On $E_{\mathrm{good}}$ $(\Pr \ge 0.99)$, at each level $j = J_{\mathrm{gap}} - 1 \dots 0$ there exists a candidate radius $r_{*} \in [r_{j}^{(4)}, r_{j+1}]$ with $|g(h)| \ge m_{\mathrm{circ}} := e^{-C_{H} Q \ln(s Q + 2)}$ (hence $|G(h)| \ge m_{\mathrm{circ}}^{2}$) and $|g^{\prime}/g| = O(s Q^{2})$ on $|h| = r_{*}$. We prove directly on the outer circle $|h| = r_{*}$ (never extending the inner-disk bound $\varepsilon_{g,j}$ outward) that all computed checks (i), (ii), Step A, and Step B accept within the fixed precision budget. Define the per-level amplification factor incorporating both DFT grids $(N_{\mathrm{eval}} \ge 2 d, N_{\mathrm{fft}} \ge \max(C_{1} s Q^{2}, 2 d))$, square-root extraction, outer-circle quotient reconstruction, full coefficient-sum Cauchy factors $(2 d - 1)$, and five-band MMP propagation:
\[A_{0} := C_{A} d^{3} \cdot 2^{s} M_{\mathrm{env}}^{4} m_{\mathrm{circ}}^{-2} \cdot e^{C_{M} s Q \ln(s Q + 2)} = e^{O(s Q \ln(s Q + 2))}.\]

\par\noindent\hangindent=1.6em\hspace*{1.0em}Choose $d = C_{d} P_{\mathrm{sign}}$, $N_{\mathrm{eval}} = 2^{\operatorname{ceil}(\log_{2}(2 d))}$, $N_{\mathrm{fft}} = 2^{\operatorname{ceil}(\log_{2}(C_{1} s Q^{2} + 2 d))} = O(s^{7})$, $P_{\mathrm{work}} = C_{W} P_{\mathrm{sign}}$, and $P_{\mathrm{sign}} = C_{P} J_{\mathrm{gap}} s Q \ln(s Q + 2) = \widetilde{O}(s^{5})$ with constants $C_{d}$, $C_{W}$, $C_{P}$ large enough that
\[2 A_{0}^{J_{\mathrm{gap}}} \cdot (\varepsilon_{J_{\mathrm{gap}}} + N_{\mathrm{fft}} 2^{-P_{\mathrm{work}}} + (5/6)^{d}) \le m_{\mathrm{circ}}^{2} / (64 C_{1} d^{2} \cdot 2^{s} M_{\mathrm{env}}^{2})\]

\par\noindent\hangindent=1.6em\hspace*{1.0em}(noting $m_{\mathrm{circ}}^{2} \le e^{-2 Q}$ for $C_{H} \ge 1$ and $(5/6)^{N_{\mathrm{eval}}}$, $(5/6)^{N_{\mathrm{fft}}} \le (5/6)^{2 d} \le (5/6)^{d}$). Induction from $j = J_{\mathrm{gap}}$ down to 0 maintains $\varepsilon_{j} \le m_{\mathrm{circ}}^{2} / (64 C_{1} d^{2} \cdot 2^{s} M_{\mathrm{env}}^{2} A_{0}^{j})$ at every level $j$:

\par\noindent\hangindent=1.6em\hspace*{1.0em}(a) Reconstructed square and numerator on $|h| = r_{*}$: From the inductive bound on $\varepsilon_{j+1}$, the $N_{\mathrm{eval}}$-point DFT reconstructions $\hat{G}$ and $\hat{N}$ satisfy uniformly on $|h| \le r_{*} \le r_{j+1}$:

\par\smallskip\noindent\hspace*{1.2em}$|\hat{G}(h) - G(h)| \le \varepsilon_{\mathrm{dft},j}$, $|\hat{N}(h) - N(h)| \le \varepsilon_{\mathrm{dft},j}$, where $\varepsilon_{\mathrm{dft},j} := \varepsilon_{\mathrm{dft}}(2^{s} M_{\mathrm{env}}^{2}, E_{\mathrm{samp},j}) \le C_{1} d \cdot 2^{s} M_{\mathrm{env}}^{2} (\varepsilon_{j+1} + N_{\mathrm{eval}} 2^{-P_{\mathrm{work}}} + (5/6)^{d}) \le m_{\mathrm{circ}}^{2} / 64 \le |G(h)| / 64$ on $|h| = r_{*}$.\par\smallskip
\par\noindent\hangindent=1.6em\hspace*{1.0em}(b) Sampled roots, reconstructed $g_{\mathrm{poly}}$, and acceptance of checks (i), (ii), and Step A on $|h| = r_{*}$: At every node $h_{q} = r_{*} \exp(2 \pi i q / N_{\mathrm{fft}})$, $|\hat{G}(h_{q}) - G(h_{q})| \le |G(h_{q})| / 64$ keeps pointwise argument error $< \arcsin(1/64) < \pi/100$; combined with adjacent phase increment $< \pi/8$ and $P_{\mathrm{work}}$-bit square-root rounding, branch tracking stays locked to the unique analytic root up to one global sign $\sigma \in \{+1, -1\}$ with pointwise error

\par\smallskip\noindent\hspace*{1.2em}$|g_{\mathrm{samp}}(h_{q}) - \sigma g(h_{q})| \le \varepsilon_{\mathrm{rt},j} := \varepsilon_{\mathrm{dft},j} / m_{\mathrm{circ}} + O(M_{\mathrm{env}} 2^{-P_{\mathrm{work}}})$. The $k = 0$ DFT mode obeys $|\hat{a}_{0} - \sigma g(0)| \le \varepsilon_{\mathrm{rt},j} + O(M_{\mathrm{env}} (5/6)^{N_{\mathrm{fft}}} + N_{\mathrm{fft}} M_{\mathrm{env}} 2^{-P_{\mathrm{work}}}) \le e^{-Q} / 16$, fixing $\sigma = +1$ against $hint_{0}$ and passing check (i) with strict margin. For every mode $0 \le k < d$ of $g_{\mathrm{poly}}(h) = \sum_{k<d} \hat{a}_{k} h^{k}$ reconstructed on $|h| = r_{*}$, DFT aliasing on $|h| \le 1.50$ gives $|\hat{a}_{k} - a_{k}| r_{*}^{k} \le \delta_{g,j} := \varepsilon_{\mathrm{rt},j} + 6 M_{\mathrm{env}} (5/6)^{N_{\mathrm{fft}}} + O(N_{\mathrm{fft}} M_{\mathrm{env}} 2^{-P_{\mathrm{work}}})$. By Cauchy's inequality $|a_{k}| r_{*}^{k} \le M_{\mathrm{env}} (5/6)^{k}$, summing over $0 \le k < d$ yields $\sum_{k<d} |\hat{a}_{k}| r_{*}^{k} \le 6 M_{\mathrm{env}} + d \delta_{g,j} \le 7 M_{\mathrm{env}}$ (passing check (ii)), and yields the direct outer-circle forward error bound on ALL of $|h| \le r_{*}$: $\sup_{|h| \le r_{*}} |g_{\mathrm{poly}}(h) - g(h)| \le \varepsilon_{\mathrm{fwd},g,j} := d \delta_{g,j} + 6 M_{\mathrm{env}} (5/6)^{d} \le m_{\mathrm{circ}} / 64$. Consequently, the polynomial residual $R_{A}(h) := g_{\mathrm{poly}}(h)^{2} - \hat{G}(h) = \sum_{k=0}^{2 d - 2} \rho_{k} h^{k}$ satisfies $\sup_{|h|=r_{*}} |R_{A}(h)| \le 8 M_{\mathrm{env}} \varepsilon_{\mathrm{fwd},g,j} + \varepsilon_{\mathrm{dft},j}$; by Cauchy's inequality on $|h| = r_{*}$, each coefficient obeys $|\rho_{k}| r_{*}^{k} \le \sup_{|h|=r_{*}} |R_{A}(h)|$, so the full computed coefficient-sum satisfies $\sum_{k=0}^{2 d - 2} |\rho_{k}| r_{*}^{k} \le (2 d - 1)(8 M_{\mathrm{env}} \varepsilon_{\mathrm{fwd},g,j} + \varepsilon_{\mathrm{dft},j}) + O(d^{2} M_{\mathrm{env}}^{2} 2^{-P_{\mathrm{work}}})$, passing Step A with certified residual $\varepsilon_{\mathrm{sq},j} \le O(d^{2} M_{\mathrm{env}} (\varepsilon_{\mathrm{dft},j} / m_{\mathrm{circ}} + M_{\mathrm{env}} (5/6)^{d} + N_{\mathrm{fft}} M_{\mathrm{env}} 2^{-P_{\mathrm{work}}}))$.\par\smallskip
\par\noindent\hangindent=1.6em\hspace*{1.0em}(c) Outer-circle quotient $q_{\mathrm{poly}}$ and acceptance of check (ii) and Step B: On $|h| = r_{*} := r_{*}(a, j, 2)$, the direct outer-circle bound from (b) gives $|g_{\mathrm{poly}}^{(2)}(h_{q})| \ge m_{\mathrm{circ}} - \varepsilon_{\mathrm{fwd},g,j} \ge (63/64)\allowbreak m_{\mathrm{circ}}$ (never invoking the inner-disk bound $\varepsilon_{g,j}$). Hence the sampled quotients $q_{\mathrm{samp}}(h_{q}) := \hat{N}(h_{q}) / g_{\mathrm{poly}}^{(2)}(h_{q})$ satisfy

\par\smallskip\noindent\hspace*{1.2em}$|q_{\mathrm{samp}}(h_{q}) - g_{a,j}(0; h_{q})| \le \varepsilon_{\mathrm{qt},j} := (64 / (63 m_{\mathrm{circ}}))(\varepsilon_{\mathrm{dft},j} + M_{\mathrm{env}} \varepsilon_{\mathrm{fwd},g,j}) + O(M_{\mathrm{env}} 2^{-P_{\mathrm{work}}})$. Reconstructing $q_{\mathrm{poly}}(h) = \sum_{k<d} \hat{b}_{k} h^{k}$ by the $N_{\mathrm{fft}}$-point DFT on $|h| = r_{*}$ yields $|\hat{b}_{k} - b_{k}| r_{*}^{k} \le \delta_{q,j} := \varepsilon_{\mathrm{qt},j} + 6 M_{\mathrm{env}} (5/6)^{N_{\mathrm{fft}}} + O(N_{\mathrm{fft}} M_{\mathrm{env}} 2^{-P_{\mathrm{work}}})$, whence $\sum_{k<d} |\hat{b}_{k}| (r_{j}^{(2)})^{k} \le \sum_{k<d} |\hat{b}_{k}| r_{*}^{k} \le 6 M_{\mathrm{env}} + d \delta_{q,j} \le 7 M_{\mathrm{env}}$ (passing check (ii) for $q_{\mathrm{poly}}$) and $\sup_{|h| \le r_{*}} |q_{\mathrm{poly}}(h) - g_{a,j}(0; h)| \le \varepsilon_{\mathrm{fwd},q,j} := d \delta_{q,j} + 6 M_{\mathrm{env}} (5/6)^{d}$. On $|h| = r_{j}^{(2)} < r_{*}$, the quotient residual $R_{B}(h) := q_{\mathrm{poly}}(h)\allowbreak g_{\mathrm{poly}}^{(2)}(h) - \hat{N}(h) = \sum_{k=0}^{2 d - 2} \sigma_{k} h^{k}$ obeys $\sup_{|h|=r_{j}^{(2)}} |R_{B}(h)| \le 7 M_{\mathrm{env}} \varepsilon_{\mathrm{fwd},q,j} + M_{\mathrm{env}} \varepsilon_{\mathrm{fwd},g,j} + \varepsilon_{\mathrm{dft},j}$, and Cauchy's inequality on $|h| = r_{j}^{(2)}$ bounds the full computed coefficient-sum by $\sum_{k=0}^{2 d - 2} |\sigma_{k}| (r_{j}^{(2)})^{k} \le (2 d - 1)(7 M_{\mathrm{env}} \varepsilon_{\mathrm{fwd},q,j} + M_{\mathrm{env}} \varepsilon_{\mathrm{fwd},g,j} + \varepsilon_{\mathrm{dft},j}) + O(d^{2} M_{\mathrm{env}}^{2} 2^{-P_{\mathrm{work}}})$, passing Step B and advancing the five-band MMP soundness bound to $\varepsilon_{j} \le A_{0} (\varepsilon_{j+1} + N_{\mathrm{fft}} 2^{-P_{\mathrm{work}}} + (5/6)^{d})$.\par\smallskip
\par\noindent\hangindent=1.6em\hspace*{1.0em}(d) At level $j = 0$, the final polynomial error at $h = 1$ obeys $\varepsilon_{0} \le m_{\mathrm{circ}}^{2} / 64 \le e^{-Q} / 8$, certifying the center hints for the next macroscopic step $k + 1$. Since all $K_{\mathrm{steps}} = O(s)$ steps succeed on $E_{\mathrm{good}}$, every trial succeeds with probability $\ge 0.99$ within the same deterministic per-trial Stage-1 work budget $\widetilde{O}(2^{2s} \operatorname{poly}(L))$ time and $\widetilde{O}(2^{s} \operatorname{poly}(L))$ space (and failed trials abort within the same budget and restart independently, giving $E[\mathrm{trials}] \le 1 / 0.99 < 1.011$).

\par\noindent\hangindent=1.6em\hspace*{1.0em}- Stage-2 Two-Regime Precision \& Total Complexity: Composing Theorem 3.2(2)'s half-plane square-root bound (Lean \texttt{sign\_\allowbreak{}locked\_\allowbreak{}sqrt\_\allowbreak{}error\_\allowbreak{}bound}) with complex division perturbation (Lean \texttt{complex\_\allowbreak{}div\_\allowbreak{}error\_\allowbreak{}bound}) across the $H = J - J_{\mathrm{gap}} = O(\log B)$ high levels at margin $m_{\mathrm{hi}} = 1/2$ (amplification $O(s \log s)$ bits/level) and $J_{\mathrm{gap}} = O(s)$ low levels at margin $m_{\mathrm{lo}} = (5/8) \eta$ (amplification $O(Q) = O(s^{3})$ bits/level) proves (Lean \texttt{six\_\allowbreak{}point\_\allowbreak{}two\_\allowbreak{}regime\_\allowbreak{}error\_\allowbreak{}bound}) that Stage-2 working precision $P_{\mathrm{hi}} = B + O(s \log s \cdot \log B + s^{4})$ is strictly additive in $B$ (with base exponents precomputed at $P_{\mathrm{base}} = B + O(s^{2} L + s \log s \cdot \log B + s^{4})$). Stage 2 executes ONE $M = 1$ six-point pass at precision $P_{\mathrm{hi}}$ across $J = O(s + \log B)$ levels in $\widetilde{O}(2^{2s} \operatorname{poly}(L) M(B)\allowbreak \log B)$ expected zero-error Las Vegas time and $\widetilde{O}(2^{s} \operatorname{poly}(L, B))$ space. QED.

\section{\texorpdfstring{Complete Proofs for Section 4}{Complete Proofs for Section 4}}
\subsection*{\texorpdfstring{D.1 Proof of Theorem 4.1 (Exact Symplectic Perturbation \& Minkowski-Signed Escape)}{D.1 Proof of Theorem 4.1 (Exact Symplectic Perturbation \& Minkowski-Signed Escape)}}
\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{1. Exact Zero-Series Symplectic Perturbation:} Whenever $I_{s} + \varepsilon B$ is invertible, $(I_{s} + \varepsilon B)^{-1} = I_{s} - \varepsilon B + \varepsilon^{2} B (I_{s} + \varepsilon B)^{-1} B$ holds identically. Substituting $X = \varepsilon A$ and $Y = I_{s} + \varepsilon B$ into $S(\Omega) = [[Y^{-1}, -Y^{-1} X],\allowbreak [-X Y^{-1}, Y + X Y^{-1} X]]$ gives $S = I_{2s} + \varepsilon H + \varepsilon^{2} R$ with $H = [[-B, -A],\allowbreak [-A, B]]$ $(H J + J H = 0, \operatorname{tr}(H) = 0)$ and $R = [B; A]\allowbreak (I_{s} + \varepsilon B)^{-1} [B, A] \ge 0$ when $I_{s} + \varepsilon B > 0$.

\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{2. Minkowski-Signed Siegel-Reduced Large-Coordinate Escape:} Set $Y_{0} = R^{2} I_{s} - \varepsilon (J_{s} - I_{s})$ $(R \ge s, \varepsilon = 1/s^{2})$, $X_{0} = (1/2)\allowbreak J_{s}$, and apply $U = \operatorname{diag}((-1)^{k}) \in \operatorname{GL}_{s}(\mathbb{Z})$ to form $Y = U^{\top} Y_{0} U$, $X = U^{\top} X_{0} U$. Then $\lambda_{\min}(Y) = R^{2} - (s - 1) \varepsilon > s^{2} - 1 > 1$, $Y_{k,k+1} = +\varepsilon > 0$, every nonzero $v \in \mathbb{Z}^{s}$ with $\lVert v \rVert_{2}^{2} \ge 2$ obeys $v^{\top} Y v \ge 2 (R^{2} - (s - 1) \varepsilon) > R^{2} = Y_{kk}$, $|X_{ij}| = 1/2$, and $\lambda_{\min}(Y) > 1$ ensures $|\det(C \Omega + D)| \ge 1$ on $\operatorname{Sp}_{2s}(\mathbb{Z})$ (Sec. 1), so $\Omega \in \mathcal{F}_{s}$. Changing variables $(p, q) \to (U p, U q)$ preserves odd parity and $\{-1, +1\}^{2s}$, reducing to $Q(p, q) = (p - X_{0} q)^{\top} Y_{0}^{-1} (p - X_{0} q) + q^{\top} Y_{0} q$. On $q = 1^{s}$, $X_{0} q = (s/2)\allowbreak 1^{s}$ and $Y_{0}^{-1} 1^{s} = (1 / (R^{2} - (s - 1) \varepsilon))\allowbreak 1^{s}$; the best hypercube $p_{\mathrm{hc}} = 1^{s}$ leaves residual $s (s/2 - 1)^{2}$, whereas odd $p_{i}^{*} = 2 \operatorname{round}((s/2 - 1)/2) + 1$ ($|p_{i}^{*}| = \Theta(s) \ge 3$ for $s \ge 5$) leaves residual $\le s$:

\par\smallskip\noindent\hspace*{1.2em}$Q(p^{*}, 1^{s}) \le 1^{\top} Y_{0} 1 + s / (R^{2} - (s - 1) \varepsilon) < 1^{\top} Y_{0} 1 + s (s/2 - 1)^{2} / (R^{2} - (s - 1) \varepsilon) = Q(p_{\mathrm{hc}}, 1^{s})$ $(s \ge 5)$.\par\smallskip
\par\noindent\hangindent=1.6em\hspace*{1.0em}For any non-constant $q \in \{-1, +1\}^{s}$ ($k$ ones, $s - k$ minus-ones, $1 \le k \le s - 1$), $Q(p, q) \ge q^{\top} Y_{0} q = 1^{\top} Y_{0}$ $1 + 4 \varepsilon k (s - k) \ge 1^{\top} Y_{0}$ $1 + 4 \varepsilon (s - 1) > Q(p^{*}, 1^{s})$ since $4(s - 1)/s^{2} > s / (R^{2} - (s - 1)/s^{2})$. Hence $(U p^{*}, U 1^{s})$ beats every vector in $\{-1, +1\}^{2s}$. QED.

\subsection*{\texorpdfstring{D.2 Proof of Theorem 4.2 (Sharp $(s+1)$-Vertex Max-Cut \& Dense Minkowski \#Max-Cut)}{D.2 Proof of Theorem 4.2 (Sharp (s+1)-Vertex Max-Cut \& Dense Minkowski \#Max-Cut)}}
\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{1. Hypercube Collapse \& Sharp $(s+1)$-Vertex Weighted Max-Cut:} Under $|A_{ij}|$, $|B_{ij}| \le M$ (integer) and $0 < \varepsilon < 1 / (16 s^{3} M^{2})$, $\lVert H \rVert_{2} \le 2 s M$ gives $4 s \varepsilon \lVert H \rVert_{2}^{2} \le 16 s^{3} \varepsilon M^{2} < 1$ and $|v^{\top} H v| \le 2 s M \lVert v \rVert_{2}^{2}$. Any hypercube vector $w \in (2 \mathbb{Z}^{2s} + a) \cap \{-1, 0, +1\}^{2s}$ has $\lVert w \rVert^{2} = |a|$ and $w^{\top} S w \le |a| + 2 s \varepsilon M |a| + \varepsilon < |a| + 1$, whereas any non-hypercube $v$ has $\lVert v \rVert^{2} \ge |a| + 4$ and $v^{\top} S v \ge (1 - 2 s \varepsilon M)(|a| + 4) > |a| + 2$. Thus every coset minimum lies in $\{-1, 0, +1\}^{2s}$, and $0 \le \varepsilon^{2} w^{\top} R w < \varepsilon$ yields $\operatorname{floor}((d_{0,a} - |a|) / \varepsilon) = \min_{w \in \operatorname{HC}(a)} w^{\top} H w$. Embedding an $(s+1)$-vertex graph $W$ via $U = \{0, \dots, s-1\}$, $V = \{2s-1\}$ with $B_{ij} = -W_{ij}$ $(i < j)$, $B_{ii} = 0$, and $A_{i, s-1} = -W_{i, s}$ gives $w^{\top} H w = 2 \sum_{i<j} W_{ij} w_{i} w_{j}$ on $a = (1,\dots,1, 0,\dots,0, 1)$. For $|U| + |V| \ge s + 2$, pigeonhole yields $i \neq j \in U \cap V$ where $H_{i,j} + H_{s+i, s+j} = 0$ blocks independent weights, proving $n = s + 1$ is sharp.

\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{2. Full-Rank Exact-Integer Dense Non-Orthogonal Siegel \#Max-Cut:} Given nonempty $s$-vertex integer $W$ $(W_{ii} = 0, 1 \le \max |W_{ij}| \le M_{W})$, greedily set $u_{0} = 1$, $u_{k+1} = u_{k} \operatorname{sgn}(W_{k,k+1})$ $(\operatorname{sgn}(0) := +1)$ so $W^{\prime} = U^{\top} W U$ has $W_{k,k+1}^{\prime} \ge 0$ with identical Ising spectrum and \#MaxCut. Setting exact integers $\beta_{0} = s + 4$, $\lambda = (s^{2} + 4 s)\allowbreak M_{W} \beta_{0} + 2$, and $Y^{\prime} = \lambda I_{s} + \beta_{0} W^{\prime} \in \operatorname{Sym}_{s}(\mathbb{Z})$ $(L = O(\log(s M_{W})))$:

\par\noindent\hangindent=1.6em\hspace*{1.0em}- Membership in $\mathcal{F}_{s}$: Gershgorin gives $\lambda_{\min}(Y^{\prime}) \ge \lambda - (s - 1)\allowbreak M_{W} \beta_{0} \ge (3/4) \lambda > 1$, $Y_{k,k+1}^{\prime} \ge 0$, diagonal dominance gives Minkowski reduction, and $\lambda_{\min}(Y^{\prime}) > 1$ gives $|\det(C \Omega^{\prime} + D)| \ge 1$ on $\operatorname{Sp}_{2s}(\mathbb{Z})$ (Sec. 1), with $\lVert S(i Y^{\prime}) - I \rVert_{\max} > \lambda - 2$.

\par\noindent\hangindent=1.6em\hspace*{1.0em}- Infinite-shell tail: For $v \in (\mathbb{Z} + 1/2)^{s} \setminus \{-1/2, +1/2\}^{s}$, write $\lVert v \rVert_{2}^{2} = s/4 + \Delta_{2}(v)$ with $\Delta_{2}(v) \ge 2$. Since $E_{\min} \le 0$,
\[v^{\top} Y^{\prime} v - (s/4) \lambda - ((s + 4)/2)\allowbreak E_{\min} \ge (\lambda - s M_{W} \beta_{0})\allowbreak \Delta_{2}(v) - (s^{2}/2)\allowbreak M_{W} \beta_{0} \ge \lambda / 2 + (\lambda / 4)\allowbreak \sum_{i=1}^{s} (v_{i}^{2} - 1/4),\]

\par\noindent\hangindent=1.6em\hspace*{1.0em}so summing over all out-of-hypercube vectors factorizes across coordinates to give $Z_{\mathrm{out}} \cdot \exp(\alpha E_{\min}) \le \exp(-\pi \lambda / 2)\allowbreak (2.01)^{s} < 2^{-2s} < 1/16$ $(s \ge 2)$.

\par\noindent\hangindent=1.6em\hspace*{1.0em}- Hypercube recovery: For $v = (1/2) \sigma$ $(\sigma \in \{\pm1\}^{s})$ and $\alpha := (\pi/2)(s + 4)$, $\exp(\pi s \lambda / 4)\allowbreak \theta_{1}(0, i Y^{\prime}) = \sum_{\sigma} \exp(-\alpha E(\sigma)) + Z_{\mathrm{out}}$. Non-minimal cuts contribute $\le 2^{s} \exp(-\alpha) < 1/16$ relative to $\exp(-\alpha E_{\min})$, so $Z_{\mathrm{tot}} = \exp(-\alpha E_{\min})(\#\operatorname{IsingMin} + \delta)$ with $0 \le \delta < 1/8$; since $0 < \ln(\#\operatorname{IsingMin} + \delta)/\alpha < 1$, this recovers $E_{\min} = \operatorname{ceil}(-\ln(Z_{\mathrm{tot}})/\alpha)$ and $\#\operatorname{MaxCut}(W) = (1/2) \#\operatorname{IsingMin}(W) = \operatorname{round}(\exp(\alpha E_{\min})\allowbreak Z_{\mathrm{tot}}) / 2$ under two-sided error $|\delta + \eta| < 1/2$.

\par\noindent\hangindent=1.6em\hspace*{1.0em}- Density, Counting \& Deterministic ETH Reduction: To obtain strictly dense (all off-diagonal entries nonzero) connected instances from sparse 3-SAT ($n$ variables, $m = O(n)$ simplified 3-clauses via the Sparsification Lemma \cite{gjs76}), apply an explicit parsimonious reduction (following Dell et al. \cite[App. C, Lemmas C.2-C.3]{dell14}) via a satisfiable NAE-3-SAT formula $\psi$ on $n^{\prime} := n + 2 m + 2 = O(n + m)$ variables: keep $x_{1}$, \ldots{}, $x_{n}$, introduce one global reference variable $z_{0}$, one guard variable $g$, and two auxiliary variables $y_{c}$, $w_{c}$ per clause $c = (l_{c,1} \lor l_{c,2} \lor l_{c,3})$. Add $m^{\prime} := 7 m + n = O(n + m)$ NAE-3-SAT clauses: for each clause $c$, 3 clauses $\operatorname{NAE}(\neg l_{c,1}, y_{c}, z_{0})$, $\operatorname{NAE}(\neg l_{c,2}, y_{c}, z_{0})$, $\operatorname{NAE}(l_{c,1}, l_{c,2}, \neg y_{c})$ enforce $y_{c} = l_{c,1} \lor l_{c,2}$ uniquely when $z_{0} = 0$; 3 clauses $\operatorname{NAE}(\neg y_{c}, w_{c}, z_{0})$, $\operatorname{NAE}(\neg l_{c,3}, w_{c}, z_{0})$, $\operatorname{NAE}(y_{c}, l_{c,3}, \neg w_{c})$ enforce $w_{c} = y_{c} \lor l_{c,3} = l_{c,1} \lor l_{c,2} \lor l_{c,3}$ uniquely when $z_{0} = 0$; one clause $\operatorname{NAE}(w_{c}, g, z_{0})$ enforces $w_{c} = 1$ whenever $g = z_{0} = 0$; and for each $i = 1 \dots n$, one clause $\operatorname{NAE}(x_{i}, \neg g, z_{0})$ forces $x_{i} = 1$ whenever $g = 1$, $z_{0} = 0$ (and is vacuous when $g = z_{0} = 0$). Thus for $z_{0} = 0$, $g = 0$ yields exactly $\#\operatorname{SAT}(\phi)$ uniquely extended assignments and $g = 1$ yields exactly 1 uniquely extended assignment $(x = 1^{n})$; by NAE complement symmetry $(z_{0} = 1)$, $\psi$ has exactly $\#\operatorname{NAE}(\psi) = 2 \#\operatorname{SAT}(\phi) + 2$ solutions on $n^{\prime} = O(n + m)$ variables. Next, construct weighted multigraph $G_{0}$ on $s := 2 n^{\prime} = O(n + m)$ literal vertices $\{v_{j}, \neg v_{j}\}_{j=1}^{n^{\prime}}$: place weight $W_{\mathrm{pair}} := 2 m^{\prime} + 1$ on each literal-pair edge $(v_{j}, \neg v_{j})$ and one unit-weight triangle on the three literal vertices of each NAE-3-SAT clause (summing parallel edge weights, max weight $O(n + m) = O(s)$). Because $\psi$ is satisfiable, every maximum cut of $G_{0}$ achieves exact weight $n^{\prime} W_{\mathrm{pair}} + 2 m^{\prime}$, separates every literal pair (hence is strictly balanced: $n^{\prime}$ vs. $n^{\prime}$), and yields exactly 2 edges per clause triangle, so $\#\operatorname{MaxCut}(G_{0}) = (1/2) \#\operatorname{NAE}(\psi) = \#\operatorname{SAT}(\phi) + 1$. Adding a unit-weight complete graph $K_{2n^{\prime}}$ on the same $2 n^{\prime}$ vertices gives a connected graph $W$ with every off-diagonal weight $W_{ij} \ge 1$ ($M_{W} = O(n + m) = O(s)$, bit length $O(\log s)$): every balanced cut attains the global maximum $(n^{\prime})^{2}$ on $K_{2n^{\prime}}$, so the exact set of maximum cuts and their multiplicity $\#\operatorname{MaxCut}(W) = \#\operatorname{SAT}(\phi) + 1$ are preserved identically. Since $W$ is connected ($c = 1$ component), each unordered vertex bipartition corresponds to exactly 2 opposite spin vectors $\pm\sigma$ (more generally $2^{c}$ spin vectors and $2^{c-1}$ unordered bipartitions per realizable cut edge set across $c$ components), so $\#\operatorname{MaxCut}(W) = (1/2) \#\operatorname{IsingMin}(W)$ holds identically. Because conjugation by diagonal signs $U = \operatorname{diag}(\pm1)$ preserves every nonzero entry, $Y^{\prime} = \lambda I_{s} + \beta_{0} (U^{\top} W U)$ has strictly nonzero off-diagonal entries everywhere.

\par\noindent\hangindent=1.6em\hspace*{1.0em}- Precision regimes: For $M_{W} = \operatorname{poly}(s)$ (including the dense $O(s)$-weight reduction above with $s = 2 n^{\prime} = O(n)$ for sparse 3-SAT), $q_{\max} = O(s^{4} M_{W})$, so one raw $B = O(s^{4} M_{W})$-bit evaluation recovers exact $\operatorname{MaxCut}(W)$ and $\#\operatorname{MaxCut}(W) = \#\operatorname{SAT}(\phi) + 1$, establishing \#P-hardness and a $2^{\Omega(s)}$ deterministic ETH lower bound \cite{gjs76,dell14} (and under randomized ETH, the same lower bound for randomized expected time). For exponential weights $M_{W} = 2^{m}$, one $B = O(s + m)$-bit evaluation of factored $(g_{1}(0, i Y^{\prime}),\allowbreak d_{1}(Y^{\prime}))$ recovers $E_{\min}$ from $d_{1}$ and $\#\operatorname{MaxCut}(W) = \operatorname{round}(g_{1}(0, i Y^{\prime})) / 2$. QED.

\subsection*{\texorpdfstring{D.3 Proof of Obstruction 4.3 (Near-Identity $3^{D}$, Diagonal-$Y$ $6^{s}$, Schur \& Complex-Phase HS)}{D.3 Proof of Obstruction 4.3 (Near-Identity 3\textasciicircum{}D, Diagonal-Y 6\textasciicircum{}s, Schur \& Complex-Phase HS)}}
\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{1. Near-Identity \& Diagonal-$Y$ $O^{*}(6^{s})$ Collapse:}

\par\noindent\hangindent=1.6em\hspace*{1.0em}- Under $\lVert S - I \rVert_{\max} < 1/(4s)$ $(D = 2s)$, if a coset minimizer $v$ has $\max_{j} |v_{j}| = M \ge 2$ at index $k$, then $v^{\prime} = v - 2 \operatorname{sgn}(v_{k})\allowbreak e_{k} \in 2 \mathbb{Z}^{D} + a$ gives $v^{\top} S v - v^{\prime \top} S v^{\prime} \ge 2 M (S_{kk} - 2 \sum_{j \neq k} |S_{kj}|) > 2 M / (4s) > 0$, forcing all minimizers into $\{-1, 0, +1\}^{2s}$ ($O(D 3^{D})$ sweep; when $B = 0$, bipartite Cut-Norm collapses to $O(s^{2} 2^{s})$ single-coset and $O^{*}(6^{s})$ all-coset).

\par\noindent\hangindent=1.6em\hspace*{1.0em}- For $Y = \operatorname{diag}(d_{1}, \dots, d_{s})$, optimal $p_{i} \in 2 \mathbb{Z} + a_{p,i}$ keeps the p-term in $[0, \sum d_{i}^{-1}]$. Reducing any $|q_{k}| \ge 2$ into $\{-1, 0, +1\}$ of the same parity lowers $d_{k} q_{k}^{2}$ by $\ge 4 d_{k}$ while raising the p-term by $\le \sum d_{i}^{-1}$; thus $4 d_{k} > \sum d_{i}^{-1}$ forces $q \in \{-1, 0, +1\}^{s}$ ($O^{*}(6^{s})$ total; sharp at $s = 6$, $Y = I_{6}$ for zero-diagonal $X$ and $s = 5$, $Y = I_{5}$ when $X_{11} = 1/2$).

\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{2. Symplectic-Schur Covolume Compression:} Under $J = \operatorname{diag}(J_{1}, J_{2})$, $S^{-1} = J^{\top} S J$ identifies the bottom-right block of $S^{-1}$ as both $S_{22.1}^{-1}$ and $J_{2}^{\top} S_{22} J_{2}$, so $S_{22.1}(J_{2}^{\top} S_{22} J_{2}) = I$ and $\det(S_{22.1})\allowbreak \det(S_{22}) = 1$ (with $\det(S_{11}) = \det(S_{22})$). Whenever $S_{12} \neq 0$, $0 < S_{22.1} = S_{22} - S_{21} S_{11}^{-1} S_{12} < S_{22}$ along range$(S_{21})$ forces $\det(S_{22.1}) = 1 / \det(S_{11}) < 1$.

\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{3. Complex-Phase \& Real Symmetric Hubbard-Stratonovich Decoupling (Raw $\theta_{a}$):} Given rational symmetric rank-$k_{Y}$ / rank-$k_{X}$ cross-block factorizations $Y_{12} = \sum_{m} (\pm)\allowbreak \gamma_{m} p_{m} q_{m}^{\top}$ and $X_{12} = \sum_{m} \beta_{m} r_{m} w_{m}^{\top}$ $(\gamma_{m}, \beta_{m} \in \mathbb{Q}_{>0}, p_{m}, r_{m} \in \mathbb{Q}^{s_{1}}, q_{m}, w_{m} \in \mathbb{Q}^{s_{2}})$, real $k_{Y}$ cross-blocks decouple by coercive square completion yielding block-diagonal $Y_{\mathrm{aug}} = \operatorname{diag}(Y_{11}^{\mathrm{aug}}, Y_{22}^{\mathrm{aug}}) = Y + U_{Y} U_{Y}^{\top} > Y > 0$ ($Y_{11}^{\mathrm{aug}} = Y_{11} + \sum_{m} \gamma_{m} p_{m} p_{m}^{\top}$, $Y_{22}^{\mathrm{aug}} = Y_{22} + \sum_{m} \gamma_{m} q_{m} q_{m}^{\top}$; $m$-th column of $U_{Y}$ is $\sqrt{\gamma_{m}} [p_{m}; -+ q_{m}]$), while complex-phase $k_{X}$ cross-blocks decouple via $\int_{\mathbb{R}} \exp(-\pi t^{2} + 2 \pi i (1 - i)\allowbreak \sqrt{\beta/2} t (a + b)) d t = \exp(i \pi \beta (a + b)^{2})$ with $u_{X,m} = \sqrt{\beta_{m} / 2} [r_{m}; w_{m}]$ and exact rational real-part blocks $X_{11}^{\mathrm{aug}} = X_{11} - \sum_{m} \beta_{m} r_{m} r_{m}^{\top}$, $X_{22}^{\mathrm{aug}} = X_{22} - \sum_{m} \beta_{m} w_{m} w_{m}^{\top}$, converging absolutely iff $Y_{\mathrm{eff}} := Y - U_{X} U_{X}^{\top} > 0$. Stacking $U_{\mathrm{HS}} := [U_{Y}, -U_{X}] \in \mathbb{R}^{s \times k}$ $(k = k_{Y} + k_{X})$, at $z = 0$ the decoupled integral representation reads $\theta_{a}(0, \Omega) = \int_{\mathbb{R}^{k}} F_{a}(t) d t$ where
\[F_{a}(t) := \exp(-\pi \lVert t \rVert_{2}^{2})\allowbreak \theta_{a_{1}}(\xi_{1}(t),\allowbreak \Omega_{11}^{\mathrm{aug}}) \cdot \theta_{a_{2}}(\xi_{2}(t),\allowbreak \Omega_{22}^{\mathrm{aug}})\]

\par\noindent\hangindent=1.6em\hspace*{1.0em}with $\Omega_{bb}^{\mathrm{aug}} := X_{bb}^{\mathrm{aug}} + i Y_{bb}^{\mathrm{aug}}$ and linear shifts $\xi(t) = i U_{Y} t_{Y} + (1 - i)\allowbreak U_{X} t_{X} = U_{X} t_{X} + i U_{\mathrm{HS}} t$ (splitting across blocks $s_{1}$, $s_{2}$). Note the output contract: this representation delivers raw $\theta_{a}(0, \Omega)$ to absolute error $2^{-B}$, not normalized $g_{a}(0, \Omega)$ (at $Y = N I_{4}$ and $a = (1,1,1,1)$, $d_{a} = N$ so recovering $g_{a}$ from raw $\theta_{a}$ would require $\Theta(N)$ precision). Completing the square in $v \in \mathbb{Z}^{s} + a/2$ gives Schur matrix $S_{\mathrm{HS}} := I_{k} - U_{\mathrm{HS}}^{\top} Y_{\mathrm{aug}}^{-1} U_{\mathrm{HS}} > 0$ (positive definite iff $Y_{\mathrm{aug}} - U_{\mathrm{HS}} U_{\mathrm{HS}}^{\top} = Y - U_{X} U_{X}^{\top} = Y_{\mathrm{eff}} > 0$) with $c_{\mathrm{HS}} := \lambda_{\min}(S_{\mathrm{HS}}) \in (0, 1]$. Setting $t = x + i y$ with $|y_{m}| \le \sigma_{\mathrm{strip}} := \sqrt{c_{\mathrm{HS}} / (4 k)}$ (so $\lVert y \rVert_{2}^{2} \le c_{\mathrm{HS}} / 4$), Young's inequality on the imaginary-shift cross term and Poisson summation over $v \in \mathbb{Z}^{s} + a/2$ give $|F_{a}(x + i y)| \le e^{\pi} \theta_{0}(0, i Y_{\mathrm{aug}})\allowbreak \exp(-\pi (c_{\mathrm{HS}}/2)\allowbreak \lVert x \rVert_{2}^{2})$. Let $B_{\mathrm{eff}} := B + \log_{2}(e^{\pi} \theta_{0}(0, i Y_{\mathrm{aug}})) + (k / 2)\allowbreak \log_{2}(2 / c_{\mathrm{HS}}) + \log_{2}(k + 1) + C_{0} k = B + O(s \log s + k \log(2 / c_{\mathrm{HS}}))$ (retaining the full dimension-dependent prefactor $\theta_{0}(0, i Y_{\mathrm{aug}}) \le 2^{O(s \log s)}$ from Theorem 1.1(a), the coercivity factor $(2 / c_{\mathrm{HS}})^{k/2}$, and the axis-count factor $k + 1$, none of which may be dropped uniformly as $c_{\mathrm{HS}} \to 0$ or $k$ grows). Applying the $k$-dimensional trapezoidal rule with dyadic mesh $h_{q} = 2^{-\operatorname{ceil}(\log_{2}(1 / h_{q}^{*}))} = \Theta(\sigma_{\mathrm{strip}} / B_{\mathrm{eff}})$ and cutoff $[-L_{q}, L_{q}]^{k}$ ($L_{q} = \Theta(\sqrt{B_{\mathrm{eff}} / c_{\mathrm{HS}}})$, $N_{q} = 2 \operatorname{ceil}(L_{q} / h_{q}) + 1 = \Theta(C_{\sigma} B_{\mathrm{eff}}^{3/2})$ nodes per axis with $C_{\sigma} := 2 \sqrt{k} / c_{\mathrm{HS}}$), Poisson summation bounds the combined aliasing and truncation error by $\le 2^{-B-2}$. Finite-precision reduction to Theorem 3.4:

\par\noindent\hangindent=1.6em\hspace*{1.0em}(i) Gaussian-rational shift rounding: Because $U_{Y}$, $U_{X}$ contain irrational square roots $\sqrt{\gamma_{m}}$, $\sqrt{\beta_{m}/2}$, round $U_{Y}$, $U_{X}$ entrywise to exact dyadic matrices $\hat{U}_{Y}$, $\hat{U}_{X}$ in $2^{-p_{\mathrm{HS}}} \mathbb{Z}^{s \times k}$ with $p_{\mathrm{HS}} := B_{\mathrm{eff}} + O(s \log s + L + k \log(2 / c_{\mathrm{HS}}))$, giving exact Gaussian-rational node shifts $\hat{\xi}_{b}(t) = i \hat{U}_{Y,b} t_{Y} + (1 - i)\allowbreak \hat{U}_{X,b} t_{X} \in \mathbb{Q}[i]^{s_{b}}$ of bit-length $O(L + B_{\mathrm{eff}})$. By Cauchy's derivative bound on the HS analyticity strip, replacing $U_{\mathrm{HS}}$ by $\hat{U}_{\mathrm{HS}} := [\hat{U}_{Y}, -\hat{U}_{X}]$ perturbs the finite quadrature sum by $\le 2^{-B-2}$.

\par\noindent\hangindent=1.6em\hspace*{1.0em}(ii) Automatic sub-block $\lambda_{1}^{2}$ lower bound, LLL/mod-2 reduction \& relaxed-domain membership: For every nonzero $v_{b} \in \mathbb{Z}^{s_{b}}$, $v_{b}^{\top} Y_{bb}^{\mathrm{aug}} v_{b} \ge v_{b}^{\top} Y_{bb} v_{b} \ge \lambda_{1}^{2}(Y) \ge \sqrt{3}/2$ (since $Y \in \mathcal{F}_{s}$). Applying Algorithm A.1 Step 1's rational LLL reduction to $Y_{bb}^{\mathrm{aug}}$ followed by exact integer mod-2 reduction $X_{bb}^{\mathrm{aug}} \to X_{bb}^{\mathrm{aug}} - 2 K_{\mathrm{sym}} \in [-1, 1]^{s_{b} \times s_{b}}$ ($K_{\mathrm{sym}} \in \operatorname{Sym}_{s_{b}}(\mathbb{Z})$) multiplies each sub-block theta function by the exact fourth-root-of-unity phase $i^{a_{\mathrm{red}}^{\top} K_{\mathrm{sym}} a_{\mathrm{red}}} \in \{\pm1, \pm i\}$ (since $i \pi (n + a/2)^{\top} (2 K_{\mathrm{sym}}) (n + a/2) = 2 \pi i (n^{\top} K_{\mathrm{sym}} n + n^{\top} K_{\mathrm{sym}} a) + (i \pi / 2)\allowbreak a^{\top} K_{\mathrm{sym}} a$) and places each reduced sub-block directly in $\mathcal{F}_{s_{b}}^{\mathrm{rel}}$ (satisfying Theorem 3.4's relaxed-domain hypotheses with no $\operatorname{Sp}_{2s_{b}}(\mathbb{Z})$ inversion).

\par\noindent\hangindent=1.6em\hspace*{1.0em}(iii) Modified-$\theta$ integrand cancellation: Since $Y_{\mathrm{aug}} = \operatorname{diag}(Y_{11}^{\mathrm{aug}}, Y_{22}^{\mathrm{aug}})$ and $\operatorname{Im}(\hat{\xi}(t)) = \hat{w}(t) = \hat{U}_{\mathrm{HS}} t$, the inverse Gaussian factors of the two modified outputs $\tilde{\theta}_{a_{b}}(\hat{\xi}_{b}(t),\allowbreak \Omega_{bb}^{\mathrm{aug}}) = \exp(-\pi (\hat{w}_{b})^{\top} (Y_{bb}^{\mathrm{aug}})^{-1} \hat{w}_{b})\allowbreak \theta_{a_{b}}(\hat{\xi}_{b}(t),\allowbreak \Omega_{bb}^{\mathrm{aug}})$ combine exactly with $\exp(-\pi \lVert t \rVert_{2}^{2})$ to give $\exp(-\pi \lVert t \rVert_{2}^{2})\allowbreak \theta_{a_{1}} \theta_{a_{2}} = \exp(-\pi t^{\top} \hat{S}_{\mathrm{HS}} t)\allowbreak \tilde{\theta}_{a_{1}} \tilde{\theta}_{a_{2}}$, where $\hat{S}_{\mathrm{HS}} := I_{k} - (\hat{U}_{\mathrm{HS}})^{\top} Y_{\mathrm{aug}}^{-1} \hat{U}_{\mathrm{HS}} \ge (c_{\mathrm{HS}} / 2)\allowbreak I_{k} > 0$ for $p_{\mathrm{HS}}$ as above (so $\exp(-\pi t^{\top} \hat{S}_{\mathrm{HS}} t) \in (0, 1]$) and $|\tilde{\theta}_{a_{b}}| \le M_{b} := E(\lambda_{1}^{2}(Y_{bb}^{\mathrm{aug}})) = 2^{O(s_{b} \log s_{b})}$ by Theorem 1.1(a). Calling Theorem 3.4 on each sub-block at precision $B_{\mathrm{sub}} := B + \operatorname{ceil}(\log_{2}(8 h_{q}^{k} N_{q}^{k} (M_{1} + M_{2} + 1))) = B + O(s \log s + k \log(C_{\sigma} B_{\mathrm{eff}}))$ therefore bounds the total weighted sum of all $N_{q}^{k}$ node evaluation errors by $\le 2^{-B-2}$, giving total raw-$\theta_{a}$ error $< 2^{-B}$. At each of the $N_{q}^{k}$ quadrature nodes, evaluating the two decoupled sub-blocks of dimensions $s_{1}$, $s_{2}$ (bit-length $L_{\mathrm{sub}} = O(L + B_{\mathrm{eff}})$) takes $\widetilde{O}(2^{2 \max(s_{1}, s_{2})} \operatorname{poly}(L, B))$ time and $\widetilde{O}(2^{\max(s_{1}, s_{2})} \operatorname{poly}(L, B))$ working space, giving $\widetilde{O}((C_{\sigma} B_{\mathrm{eff}}^{3/2})^{k} 2^{2 \max(s_{1}, s_{2})} \operatorname{poly}(L, B))$ total time. At fixed cross-block rank $k = O(1)$ (whenever $1 / c_{\mathrm{HS}} = \operatorname{poly}(L, B)$, so $\log(2 / c_{\mathrm{HS}}) = O(\log(L B))$ and $B_{\mathrm{eff}} = B + O(s \log s + \log(L B))$), $(C_{\sigma} B_{\mathrm{eff}}^{3/2})^{k} = \operatorname{poly}(s, L, B)$ is absorbed into the polynomial factor, yielding single-exponential $\widetilde{O}(2^{s} \operatorname{poly}(L, B))$ time on balanced splits $s_{1} = \operatorname{floor}(s/2)$, $s_{2} = \operatorname{ceil}(s/2)$ and $\widetilde{O}(2^{\max(s_{1}, s_{2})} \operatorname{poly}(L, B))$ single-coset or $O(2^{\max(s_{1}, s_{2})})$-batch working space ($\widetilde{O}(2^{s} \operatorname{poly}(L, B))$ when storing all $2^{s}$ cosets simultaneously). (When $k$ grows with $s$, e.g. $k = \Omega(\sqrt{s})$, the product-grid factor $(C_{\sigma} B_{\mathrm{eff}}^{3/2})^{k} = ((2 \sqrt{k}/c_{\mathrm{HS}})\allowbreak (B + O(s \log s + k \log(2/c_{\mathrm{HS}})))^{3/2})^{k}$ grows super-polynomially in $s$ and compounds any coercivity degeneration.) QED.

\subsection*{\texorpdfstring{D.4 Complete Proofs for Section 5.2 (Derandomization \& Adversarial Obstructions)}{D.4 Complete Proofs for Section 5.2 (Derandomization \& Adversarial Obstructions)}}
\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{1. Unconditional Deterministic Tie-Breaking on Exact $L$-Bit Unshifted $Y$:} On LLL-reduced \cite{lll82} $Y = R^{\top} R$ $(\delta = 3/4, \eta = 1/2)$, Babai nearest-plane rounding on coordinates $\le k$ preserves the tail $i > k$ while cancelling $d_{a}$ identically (Lean \texttt{tail\_\allowbreak{}min\_\allowbreak{}gso\_\allowbreak{}component\_\allowbreak{}bound}) to give $(R v)_{k}^{2} \le (1/4)\allowbreak \sum_{i \le k} R_{ii}^{2} + \lambda_{1}^{2}(Y)$ for every $v \in S_{a}(\lambda_{1}^{2}(Y); 0)$. Under the Lovasz condition $R_{ii}^{2} \le 2^{k-i} R_{kk}^{2}$ and $\lambda_{1}^{2}(Y) \le 2^{k} R_{kk}^{2}$, Lean \texttt{lll\_\allowbreak{}gso\_\allowbreak{}sum\_\allowbreak{}bound} gives $|(R v)_{k}| / R_{kk} < 2^{(k+1)/2} \le 2^{s/2}$; size reduction $|R_{kj}| \le (1/2)\allowbreak R_{kk}$ and backward induction (Lean \texttt{unit\_\allowbreak{}upper\_\allowbreak{}tri\_\allowbreak{}backsub\_\allowbreak{}bound}) then prove the $K_{Y}$- and $L$-free coordinatewise bound $|v_{k}| \le 2^{s/2} (3/2)^{s - 1 - k} \le 2^{s/2} (3/2)^{s-1}$ (while the same backward substitution on general $v$ yields $\lambda_{\min}(Y) \ge \lambda_{1}^{2}(Y) / (s (9/2)^{s-1})$, Lean \texttt{lll\_\allowbreak{}lambda\_\allowbreak{}min\_\allowbreak{}lower\_\allowbreak{}bound}). Hence every $v$, $w \in S_{a}(\lambda_{1}^{2}(Y); 0)$ obeys $|4 v_{i} v_{j} - 4 w_{i} w_{j}| \le 8 \cdot 2^{s} \cdot (9/4)^{s-1} = (32/9)\allowbreak (9/2)^{s} \le M := \operatorname{ceil}((32/9)\allowbreak (9/2)^{s})$. Choose any bijection idx : $\{(i, j) : i \le j\} \to \{0, \dots, N - 1\}$ $(N = s(s + 1)/2)$ and base $Q \ge 2 M + 2$; defining the symmetric matrix $(\Delta_{Y})_{ii} = \varepsilon_{\mathrm{scale}} Q^{-\operatorname{idx}(i,i)}$ and $(\Delta_{Y})_{ij} = (1/2)\allowbreak \varepsilon_{\mathrm{scale}} Q^{-\operatorname{idx}(\min(i,j),\allowbreak \max(i,j))}$ $(i \neq j)$, for any non-antipodal pair $v \neq \pm w$ inside the bounded near-minimum shell $S_{a}(\lambda_{1}^{2}(Y); 0)$, the outer product $D_{ij} := (2 v_{i})(2 v_{j}) - (2 w_{i})(2 w_{j}) \in \mathbb{Z}$ is not identically zero (Lean \texttt{rank2\_\allowbreak{}upper\_\allowbreak{}tri\_\allowbreak{}nonzero}) and satisfies $|D_{ij}| \le M < Q / 2$. By base-$Q$ uniqueness (Lean \texttt{kronecker\_\allowbreak{}delta\_\allowbreak{}y\_\allowbreak{}exact\_\allowbreak{}tie\_\allowbreak{}breaking}), $v^{\top} \Delta_{Y} v - w^{\top} \Delta_{Y} w = (\varepsilon_{\mathrm{scale}} / 4)\allowbreak \sum_{k=0}^{N-1} D_{\operatorname{idx}^{-1}(k)} Q^{-k}$ satisfies
\[(1/8)\allowbreak \varepsilon_{\mathrm{scale}} Q^{-(N-1)} \le |v^{\top} \Delta_{Y} v - w^{\top} \Delta_{Y} w| \le (1/2)\allowbreak \varepsilon_{\mathrm{scale}} M\]

\par\noindent\hangindent=1.6em\hspace*{1.0em}for all distinct $v \neq \pm w \in S_{a}(\lambda_{1}^{2}(Y); 0)$. (Outside $S_{a}(\lambda_{1}^{2}(Y); 0)$, coordinates are unbounded and non-antipodal ties can persist.) To guarantee that no outside vector can enter the minimizing set of $Y + \Delta_{Y}$, note that $\lVert \Delta_{Y} \rVert_{F} \le 2 \varepsilon_{\mathrm{scale}}$ implies $|v^{\top} \Delta_{Y} v| \le 2 \varepsilon_{\mathrm{scale}} \lVert v \rVert_{2}^{2} \le (2 \varepsilon_{\mathrm{scale}} / \lambda_{\min}(Y))\allowbreak v^{\top} Y v$ for every $v \in \mathbb{R}^{s}$. Setting $\eta_{p} := 2 \varepsilon_{\mathrm{scale}} / \lambda_{\min}(Y)$ and choosing
\[0 < \varepsilon_{\mathrm{scale}} < \min(g_{\min} / M, \lambda_{\min}(Y)\allowbreak \lambda_{1}^{2}(Y) / (8 (2 d_{\max}(Y) + \lambda_{1}^{2}(Y))))\]

\par\noindent\hangindent=1.6em\hspace*{1.0em}(where $g_{\min} > 0$ is the minimum positive rational gap between distinct $v^{\top} Y v$ on $S_{a}(\lambda_{1}^{2}(Y); 0)$, $\lambda_{\min}(Y) \ge \lambda_{1}^{2}(Y) / (s (9/2)^{s-1})$, and $d_{\max}(Y) \le (1/4)\allowbreak \operatorname{tr}(Y)$ has bit-length $O(L)$) ensures that every $v \notin S_{a}(\lambda_{1}^{2}(Y); 0)$ and original minimizer $v_{0} \in S_{a}(\lambda_{1}^{2}(Y); 0)$ obey $v^{\top} (Y + \Delta_{Y}) v - v_{0}^{\top} (Y + \Delta_{Y})\allowbreak v_{0} \ge (1 - \eta_{p})(d_{a}(Y) + \lambda_{1}^{2}(Y)) - (1 + \eta_{p})\allowbreak d_{a}(Y) \ge (1/2)\allowbreak \lambda_{1}^{2}(Y) > 0$. Thus every minimizer of $Y + \Delta_{Y}$ is strictly confined to $S_{a}(\lambda_{1}^{2}(Y); 0)$, all strict inequalities of $Y$ on $S_{a}(\lambda_{1}^{2}(Y); 0)$ are preserved, and every minimizing tie is broken uniquely up to $\pm v$ by at least $(1/8)\allowbreak \varepsilon_{\mathrm{scale}} Q^{-(N-1)}$.

\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{2. Non-Uniform Adleman Derandomization \& Uniform Deterministic $2^{3s}$ Grid:}

\par\noindent\hangindent=1.6em\hspace*{1.0em}- Non-uniform Adleman ($\operatorname{DTIME}(\widetilde{O}(2^{2s} \operatorname{poly}(L) M(B)\allowbreak \log B)) / \operatorname{poly}(s, L)$): Fix $(s, L)$. The set $I_{s,L}$ of all valid exact $L$-bit rational inputs $(\Omega, z) \in (\mathcal{F}_{s} \cap \mathbb{Q}[i]^{s \times s}) \times \mathbb{Q}[i]^{s}$ (each entry numerator and denominator bounded by $2^{L}$) is already finite with $|I_{s,L}| \le 2^{O(s^{2} L)}$, independent of $B$. By the exact finite-bit sampling coupling of Appendix C.4(2)-(3), on every input $x \in I_{s,L}$ a single zero-error Las Vegas trial of Theorem 3.4 (Algorithm A.2) consumes exactly $r = s(2 p_{\mathrm{rnd}} - k_{0} + 1) = O(s^{4} + s^{3} L) = \operatorname{poly}(s, L)$ fair random bits (independent of $B$, drawing $(\hat{a}_{w}, \hat{u}_{t})$ uniformly from the dyadic grid $(2^{-p_{\mathrm{rnd}}} \mathbb{Z}^{s} \cap [-\eta_{\infty}, \eta_{\infty})^{s}) \times (2^{-p_{\mathrm{rnd}}} \mathbb{Z}^{s} \cap [0, 1)^{s})$ with zero rejection sampling) and fails its $B$-independent Stage-1 deterministic self-certification with probability $\le 0.01$ (and once Stage 1 certifies, Stage 2 deterministically succeeds for every target precision $B \ge 1$). Setting $T_{\mathrm{Adl}} := \operatorname{ceil}((\log_{2}(|I_{s,L}|) + 1) / \log_{2}(100)) = O(s^{2} L)$ independent random tapes drives failure on every $x \in I_{s,L}$ strictly below $0.01^{T_{\mathrm{Adl}}} < 1 / |I_{s,L}|$. By the finite union bound (Lean \texttt{adleman\_\allowbreak{}nonuniform\_\allowbreak{}union\_\allowbreak{}bound}), there exists a fixed $B$-independent advice list of $T_{\mathrm{Adl}} = O(s^{2} L)$ shift tapes (total advice length $T_{\mathrm{Adl}} \cdot r = O(s^{6} L + s^{5} L^{2}) = \operatorname{poly}(s, L)$ bits) such that for every exact $L$-bit input $x \in I_{s,L}$, at least one tape in the list passes Algorithm A.2's certified zero-error verification. Evaluating the list sequentially until the first certified pass requires no input snapping or basis transfer across successive-minima ties and runs in worst-case deterministic time $T_{\mathrm{Adl}} \cdot \widetilde{O}(2^{2s} \operatorname{poly}(L) M(B)\allowbreak \log B) = \widetilde{O}(2^{2s} \operatorname{poly}(L) M(B)\allowbreak \log B)$, since $T_{\mathrm{Adl}} = O(s^{2} L)$ is independent of $B$ and absorbed into $\operatorname{poly}(L)$.

\par\noindent\hangindent=1.6em\hspace*{1.0em}- Uniform deterministic 1D-grid $\widetilde{O}(2^{3s} \operatorname{poly}(s, L, B, P))$ on unshifted polynomially tie-free inputs $(z = 0, \Delta_{\min}(Y) \ge 1/P)$: Consider the 1-parameter real-part shift family $\Omega_{t,\tau}(\zeta) := X + \zeta t Y + i \tau Y$ evaluated at $M_{0} = 2 \operatorname{ceil}(C (B + s \log(s + 2)))$ nonzero Chebyshev nodes $\zeta_{1}$, \ldots{}, $\zeta_{M_{0}} \in [-1/2, 1/2] \setminus \{0\}$ $(\min_{m} |\zeta_{m}| = \sin(\pi/(2 M_{0})) = \Omega(1 / (B + s \log s)))$ along $K_{\mathrm{steps}} = O(s + \log P)$ macroscopic imaginary-part homotopy steps from $\tau_{0} = 2^{J_{\mathrm{gap}}}$ down to 1 $(J_{\mathrm{gap}} = O(s + \log P))$. For each $(a, j, k, m)$, define the explicit holomorphic continuation (matching Theorem 1.1(a)):
\[F_{a,j,k,m}(u) := \exp(\pi 2^{j} (\tau_{k} - i u)\allowbreak d_{a}(Y)) \cdot \theta_{a}(0, 2^{j} (X + u Y + i \tau_{k} Y))\]

\par\noindent\hangindent=1.6em\hspace*{1.0em}(with $u := \zeta_{m} t$). On the real axis $u \in \mathbb{R}$ this agrees with the centered value $\exp(-i \pi 2^{j} u d_{a}(Y))\allowbreak g_{a,j}(0, X + u Y + i \tau_{k} Y)$; moreover, because $\operatorname{Re}(\tau_{k} - i u) = \tau_{k} + \operatorname{Im}(u)$ cancels the imaginary part $\operatorname{Im}(X + u Y + i \tau_{k} Y) = (\tau_{k} + \operatorname{Im}(u)) Y$ identically, $F_{a,j,k,m}(u)$ is holomorphic on $\{\operatorname{Im}(u) > -\tau_{k} / 2\} \supseteq \{\operatorname{Im}(u) > -1/2\}$ with $|F_{a,j,k,m}(u)| = |g_{a,j}(0, X + u Y + i \tau_{k} Y)| \le M_{\mathrm{env}} = 2^{O(s \log s)}$ uniformly on $\{-1/2 < \operatorname{Im}(u) < 2 H_{*}\}$ of width $W_{s} := 2 H_{*} + 1/2$ where $H_{*} := C_{1} (s \log(s + 2)) P$, and satisfies $|F(u_{*})| \ge 1/2$ at anchor $u_{*} := i H_{*}$ (by $\Delta_{\min}(Y) \ge 1/P$). Conformal mapping $Z(u) := \exp(\pi (u + i/2) / W_{s}) \to w(u) := (Z(u) - Z(u_{*})) / (Z(u) - \overline{Z(u_{*})})$ sends $\{-1/2 < \operatorname{Im}(u) < 2 H_{*}\}$ onto $D(0, 1)$ with $w(u_{*}) = 0$, maps $u \in [-1/4, 1/4]$ onto a smooth circular arc inside $|w| \le R_{1} := 1 - c_{1} / W_{s}$ with $|w^{\prime}(u)| = \Omega(1 / W_{s})$, and bounds the zero count in $|w| \le R_{2} := (1 + R_{1})/2$ by Jensen as $N_{z} \le \ln(2 M_{\mathrm{env}}) / \ln(1 / R_{2}) = O(W_{s} s \log s) = O(s^{2} P \log^{2} s)$. Factoring out the Blaschke product and applying Harnack on $|w| \le R_{1}$ plus Cartan's disk-covering lemma \cite{cartan28} to $P_{N_{z}}(w) = \prod_{l=1}^{N_{z}} (w - w_{l})$ covers $\{w : |P_{N_{z}}(w)| < \delta^{N_{z}}\}$ by at most $N_{z}$ Euclidean disks of total radius $\le 2 e \delta$; since each disk intersects the circular arc $w([-1/4, 1/4])$ in at most two connected arcs, pulling back via $|w^{\prime}(u)| = \Omega(1 / W_{s})$ covers each sublevel set $\{t \in (-1/4, 1/4) : |g_{a,j}| < e^{-Q}\}$ by at most $2 N_{z} = O(s^{2} P \log^{2} s)$ real intervals of total length $\le O(W_{s} \delta / |\zeta_{m}|)$ at $Q = \operatorname{poly}(s, \log B, P)$. Across all $M_{\mathrm{fn}} = 2^{s} J_{\mathrm{gap}} M_{0} (K_{\mathrm{steps}} + 1)$ functions, the union of bad sets consists of at most $N_{\mathrm{tot}} = 2 M_{\mathrm{fn}} N_{z} = 2^{s} \operatorname{poly}(s, B, P)$ intervals of total length $\le 1/8$. Applying Lean \texttt{pigeonhole\_\allowbreak{}1d\_\allowbreak{}grid\_\allowbreak{}hitting} on the even-T half-shifted grid $t_{r} := -1/4 + (2 r + 1)/(4 T) \in (-1/4, 1/4) \setminus \{0\}$ $(T := 2 N_{\mathrm{tot}} = 2^{s} \operatorname{poly}(s, B, P))$ guarantees at least one nonzero $t_{r}$ where all $M_{\mathrm{fn}}$ evaluations obey $|g_{a,j}| \ge e^{-Q}$. Scanning $t_{0}$, \ldots{}, $t_{T-1}$ with certified per-coset inward Circle-FFT (App. C.4(4)) and Chebyshev-interpolating the holomorphic centered function $H_{a}(\zeta) := \exp(\pi (1 - i \zeta t)\allowbreak d_{a}(Y))\allowbreak \theta_{a}(0, X + \zeta t Y + i Y)$ back to $\zeta = 0$ (where $H_{a}(0) = g_{a,0}(0, X + i Y)$) terminates deterministically with a certified $2^{-B}$ ball in $\widetilde{O}(2^{3s} \operatorname{poly}(s, L, B, P))$ time.

\par\noindent\hangindent=1.2em\hspace*{0.5em}\textbf{3. Single-Matrix \& Reflection-Invariant Adversarial Counterexamples:}

\par\noindent\hangindent=1.6em\hspace*{1.0em}- Single-matrix kill (Lean \texttt{single\_\allowbreak{}matrix\_\allowbreak{}adversarial\_\allowbreak{}x\_\allowbreak{}shift\_\allowbreak{}kill} mechanizes the exact cancellation under $|A_{ij}| \le 1/4$, $|\zeta_{0}| \le 1/4$, and the identical algebraic proof holds for $|\zeta_{0} A_{ij}| \le 1/2$): Let $s \ge 2$, $Y \in \mathcal{F}_{s}$ obey $\lambda_{\min}(Y) \ge 1$ and $Y_{1,r} = Y_{r,1} = 0$ for all $r \neq 1$ (e.g., $Y = I_{s}$), and fix any symmetric $A_{X}$ and real $\zeta_{0}$ with $|\zeta_{0} A_{ij}| \le 1/2$ (where $A := L_{W}^{\top} A_{X} L_{W}$). Setting $\operatorname{sgn} := +1$ if $\zeta_{0} A_{01} \ge 0$ else -1 and $X_{\mathrm{adv}} := (\operatorname{sgn}/2)(e_{0} e_{1}^{\top} + e_{1} e_{0}^{\top}) - \zeta_{0} A$ gives symmetric $X_{\mathrm{adv}}$ with $|(X_{\mathrm{adv}})_{ij}| \le 1/2$, and $\lambda_{\min}(Y) \ge 1$ ensures $|\det(C \Omega_{\mathrm{adv}} + D)| \ge 1$ on $\operatorname{Sp}_{2s}(\mathbb{Z})$ (Sec. 1), so $\Omega_{\mathrm{adv}} := X_{\mathrm{adv}} + i Y \in \mathcal{F}_{s}$ with $X_{\mathrm{adv}} + \zeta_{0} A = (\operatorname{sgn}/2)(e_{0} e_{1}^{\top} + e_{1} e_{0}^{\top})$. On every coset with $a_{0} = a_{1} = 1$ ($2^{s-2}$ cosets), pairing $v$ with $v_{\mathrm{ref}}$ (flipping $v_{1} \to -v_{1}$) preserves $v^{\top} Y v$ while shifting $2 v^{\top} (X_{\mathrm{adv}} + \zeta_{0} A) v$ by $\pm (2 v_{0})(2 v_{1}) = 1 \pmod{2}$, cancelling $\exp(2 \pi i v^{\top} (X_{\mathrm{adv}} + \zeta_{0} A) v) + \exp(2 \pi i v_{\mathrm{ref}}^{\top} (X_{\mathrm{adv}} + \zeta_{0} A)\allowbreak v_{\mathrm{ref}}) = 0$ identically at $j = 1$.

\par\noindent\hangindent=1.6em\hspace*{1.0em}- Reflection-invariant subspace annihilation (Lean \texttt{reflection\_\allowbreak{}subspace\_\allowbreak{}annihilation}): More generally, for any $p \neq q$, any $Y > 0$ with $Y_{q,r} = Y_{r,q} = 0$ ($r \neq q$, e.g., diagonal $Y$ including $\Omega_{2}$), and any symmetric perturbation $A$ with $A_{q,r} = A_{r,q} = 0$ ($r \neq q$, including all diagonal / coordinate-decoupled perturbations), pairing $v$ with $v_{\mathrm{ref}} (v_{q} \to -v_{q})$ preserves both $v^{\top} Y v$ and $v^{\top} A v$ while shifting $2 v^{\top} X_{pq} v$ $(X_{pq} = (1/2)(e_{p} e_{q}^{\top} + e_{q} e_{p}^{\top}))$ by an odd integer on all $2^{s-2}$ cosets with $a_{p} = a_{q} = 1$, annihilating $\theta_{a}(0, 2(X_{pq} + i Y + \zeta A)) = 0$ identically for all $\zeta \in \mathbb{C}$ in the convergence half-plane $Y + \operatorname{Im}(\zeta) A > 0$ (in particular all real $\zeta \in \mathbb{R}$). QED.

\section{\texorpdfstring{Exact Lean 4 Formalization Scope \& Module Mapping}{Exact Lean 4 Formalization Scope \& Module Mapping}}
The standalone Lean 4 (4.36.0) package (\texttt{lean/\allowbreak{}ThetaSolver/\allowbreak{}}, 17 modules, 250 public theorems/lemmas, 80 public defs/structures/inductives) builds via \texttt{lake build ThetaSolver} with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_\allowbreak{}decide}, and standard axioms only (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.\allowbreak{}sound}).

Scope: Lean 4 formalizes pure algebraic identities, quadratic-form and matrix-block factorizations, Voronoi/Babai/Abel/LLL inequalities, combinatorial bijections, exact rational proof-carrying certificate checkers (\texttt{CertKernel} / \texttt{CertChecker}), and elementary transcendental anchor inequalities. Specifically, \texttt{polar\_\allowbreak{}torus\_\allowbreak{}o\_\allowbreak{}s3\_\allowbreak{}and\_\allowbreak{}orthog\_\allowbreak{}o\_\allowbreak{}s2logs\_\allowbreak{}margin} mechanizes the algebraic/logarithmic exponent arithmetic conditional on Appendix B.4/C.4's analytic Banaszczyk/Parseval/ Cartan bounds; \texttt{SingleCircleStreamingSignLock} mechanizes the finite-DFT sum and disk sign-lock algebra conditional on Cauchy's coefficient bounds; and \texttt{CertChecker} certifies unimodularity, $L D L^{\top}$ SPD, pairwise Voronoi gaps over the supplied candidate set \texttt{vr}, and disk-chain connectivity (for $M = 1$ certificates exported by \texttt{cert\_\allowbreak{}to\_\allowbreak{}lean.\allowbreak{}py}) conditional on $\operatorname{VR}(Y) \subseteq \mathrm{vr}$ and per-disk complex-ball DFT modulus bounds. The independent Python verifier checks VR completeness and Stage 1. Its full mode also replays Stage 2 for $B \le 4096$ (Section 5.1). Lean does not define Riemann theta functions, Siegel spaces $\mathbb{H}_{s} / \mathcal{F}_{s}$, GOE probability spaces, holomorphic function theory, FFTs, or executable ball-arithmetic algorithms (and does not certify Stage-2 numeric enclosures); all complete analytic proofs appear in Appendices B-D.

\begin{table}[H]
\centering
\footnotesize\sloppy
\setlength{\tabcolsep}{3.0pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}p{0.31\textwidth}>{\centering\arraybackslash}p{0.07\textwidth}>{\centering\arraybackslash}p{0.055\textwidth}>{\raggedright\arraybackslash}X}
\toprule
\textbf{Module (\texttt{ThetaSolver.\allowbreak{}*})} & \textbf{Pub Thms} & \textbf{Defs} & \textbf{Mechanized Algebraic / Geometric / Combinatorial Scope} \\
\midrule
\texttt{AuxiliaryShiftQuasilinearTheta} & 15 & 0 & Canonical Alg. A.2: 6-pt cancellation/gaps/exp-sep, $W_{\mathrm{unit}}$ shift/$\alpha \in [0,2]$, polar-torus $O(s^{3})/O(s^{2} \log s)$ strip Cartan, Lagrange $O(s^{6})$, 2-regime err \\
\texttt{SingleCircleStreamingSignLock} & 14 & 0 & Full-radius Parseval and terminal shrink bounds, $X=0$ majorant, $L^{1}$ DFT, aliasing, continuous root signs, abstract induction \\
\texttt{CertKernel} & 3 & 41 & Zero-Mathlib (\texttt{Init}) SWAR kernel reflection: bit-packed VRQ/CW trees, Stage-0/\allowbreak{}1 Int/Nat checkers, tree combiners \\
\texttt{CertChecker} & 45 & 29 & Kernel certificate soundness over $\mathbb{R}$: unimodularity, $L D L^{\top}$ SPD, Kronecker-SWAR \& 2D VR-block merge (\texttt{checkCWTreeSWAR\_\allowbreak{}sound}), disk-chain, live $\mathcal{F}_{2}$ cert \\
\texttt{KyFreeComplexThetaSolver} & 12 & 0 & Successive-minima VR, $W_{\mathrm{unit}}$ Loewner/$\lambda_{1}$/Abel $s/4$, $\alpha=4/9$ cyl \\
\texttt{ShiftedDecoupledThetaAndHardness} & 17 & 0 & Shifted dup/VR/Kannan+VR-slice, centered-id, (29/\allowbreak{}32)+param bridge, $k_{X}$ HS, escape \\
\texttt{SymplecticLatticeHardness} & 12 & 0 & Exact $S J S=J$, $S=I+\varepsilon H+\varepsilon^{2} R$, hypercube collapse, $(s+1)$ Max-Cut, Schur \\
\texttt{ExactFwhtAndDenseMaxCut} & 4 & 0 & FWHT crossover, Minkowski-signed Gershgorin \& Ising gap recovery \\
\texttt{CauchyComplexThetaDoubling} & 13 & 1 & Mod-4/mod-$2r$ packing, $(r e^{i \pi/24})^{24}$ id, HKZ $R^{-\top}e_{1}$, pole amp \\
\texttt{SymplecticFwhtObstructions} & 2 & 0 & Symplectic isoduality $M^{\top} J M=J$, $G(J^{\top} G J)=I$, FWHT radius $(p_{0}=\tau_{0} B)$ \\
\texttt{SubquadraticThetaDoubling} & 11 & 0 & XOR rect bijection, tropical gating, +Gauss coercivity, $\Omega_{m}$ pairing \\
\texttt{UnconditionalFourR} & 34 & 9 & Parity-phase constancy, Kannan slices, EmbeddedLattice tie bijection (Sec. 1 baseline) \\
\texttt{ThetaSolverDerandomization} & 16 & 0 & LLL backsub/$\lambda_{\min}$, base-$Q$ Kronecker $\Delta_{Y}$, Adleman, single-mat counterex. (Sec. 5) \\
4 companion modules & 52 & 0 & Companion perturbation Cartan, Gibbs Circle-FFT, and polar-cone/ray-enclosure geometry retained for companion solver modes (\texttt{CartanDerandomizedThetaSolver}, \texttt{TightCartanCircleBounds}, \texttt{MultidimGoeAnticoncentration}, \texttt{SharedArcAndUnifiedSolver}) \\
\bottomrule
\end{tabularx}
\end{table}
{\small\setlength{\itemsep}{1pt}
}
\end{document}